\documentclass[11pt,a4paper]{article}

\usepackage{authblk}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{bm}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{makeidx}
\usepackage{hyperref}
\hypersetup{hidelinks}

\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\co}{\mathsf{co}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\RP}{\mathsf{RP}}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}

\makeindex

\title{A Survey of the Skolem and Positivity Problems\\ for Linear
  Recurrence Sequences}

\author[1,2]{Piotr~Bacik}
\author[2]{Toghrul~Karimov}
\author[3,2]{Florian~Luca}
\author[1]{Joris~Nieuwveld}
\author[2]{Jo\"el~Ouaknine}
\author[4]{David~Purser}
\author[1]{James~Worrell}

\affil[1]{Department of Computer Science, Oxford University, UK}
\affil[2]{Max Planck Institute for Software Systems, Saarland Informatics Campus, Germany}
\affil[3]{Mathematics Division, Stellenbosch University, South Africa}
\affil[4]{School of Computer Science and Informatics, University of Liverpool, UK}

\date{\today}

\begin{document}

\maketitle

\begin{abstract}
  The Skolem Problem asks to determine whether a given linear
  recurrence sequence (LRS) over the integers contains a zero, while
  the Positivity Problem asks whether all of its terms are
  non-negative.  We survey what was known at the end of November 2026
  about these two problems and their natural variants, including
  the Bi-Skolem and Ultimate Positivity Problems.
  We describe decidability results for low-order sequences, as
  well as conditional decidability results predicated on classical
  number-theoretic conjectures (most notably the Exponential
  Local-Global Principle, the $p$-adic Schanuel Conjecture, and
  Cram\'er-type heuristics on prime gaps).  We pay particular
  attention to recent developments, including complexity advances
  placing the Skolem Problem at low orders in randomized polynomial time, the
  construction of Universal Skolem Sets of density one, algorithmic
  developments around the \textsc{skolem} tool, and Diophantine
  hardness barriers for the Positivity Problem beyond order~$5$.
  We also exhibit a simple integer LRS of order~$10$ that is
  ultimately positive but for which we do not know whether even
  a single term is negative. We give a \emph{tour d'horizon} of related
  problems and applications, including the Skolem Problem in positive
  characteristic, continuous-time analogues, robust and pseudo-variants,
  the role of Skolem and Positivity as benchmarks for hardness in the algorithmic
  verification of loop termination and probabilistic systems, and a
  list of the main questions that were still open at the time.

  In the final section we describe the breakthroughs of December 2026.
  The Skolem Problem is now decidable for integer LRS of every
  order. We can even compute the entire zero set, and for each
  fixed order we can do so in deterministic polynomial time.
  The proof of the $p$-adic Schanuel Conjecture also settles the
  $p$-adic Skolem Problem. Positivity is now decidable for simple
  LRS of every order, that is, for LRS whose characteristic
  polynomial has no repeated roots. This includes our order-$10$
  example, although the bound on how many terms to check is far
  too large to use in practice. With repeated roots, Positivity
  remains open even at order~$6$.
\end{abstract}

\section{Introduction}
\label{ch3:sec:intro}

\noindent\textbf{Note added in December 2026.}
Sections~\ref{ch3:sec:intro}--\ref{ch3:sec:related}
describe the state of the subject at the end of November 2026.
In December 2026, two of the main questions in this survey were answered.
The Skolem Problem is decidable for \emph{all} LRS, and the
Positivity Problem is decidable for \emph{simple} LRS of every
order. At each fixed order we can even find all the zeros in
deterministic polynomial time. In Section~\ref{ch3:sec:december}
we explain what has changed and why we still do not know whether
the sequence of order~$10$ in Section~\ref{ch3:sec:examples:order10}
ever takes a negative value.\par\medskip

Each Fibonacci number after the first two is the sum of its
two predecessors. Suppose we change the starting values or
the coefficients in this rule. Can we tell whether the
resulting sequence ever hits zero, or ever becomes negative?

Linear recurrences arise throughout mathematics and computer
science, as well as in physics, biology, and economics. Over the
last four decades, questions such as these have come up in
automata theory, formal languages and power series, loop termination,
stochastic verification, and control theory. Even for some of the
simplest questions we still have no general decision procedure.
The partial answers we do have draw on some of the deepest
theorems of modern number theory.

The present survey treats two such problems---the \emph{Skolem
  Problem} and the \emph{Positivity
  Problem}---together with certain natural
variants and a number of closely related questions. We trace the
historical development of the field, present the state of the art, and
survey advances made over the last decade or so.
We assume on the part
of the reader some familiarity with the standard background of
theoretical computer science and discrete mathematics; the more
specialized number-theoretic and $p$-adic prerequisites are developed
in Section~\ref{ch3:sec:prelim}.

Let us begin with some definitions. A \emph{rational linear
recurrence sequence}\index{linear recurrence sequence}
(LRS\index{LRS|see{linear recurrence sequence}}) is an infinite
sequence $\bm{u} = \langle u_n \rangle_{n=0}^{\infty}$ of rational
numbers satisfying a recurrence relation of the form
\begin{equation}
\label{ch3:eq:lrs}
u_{n+d} \;=\; a_{d-1}\, u_{n+d-1} \,+\, \cdots \,+\, a_0\, u_n
\qquad (n \in \mathbb{N}),
\end{equation}
together with rational coefficients $a_0,\ldots,a_{d-1}$ and
prescribed initial values
$u_0, u_1, \ldots, u_{d-1} \in \mathbb{Q}$. We assume throughout that
$a_0 \neq 0$, which entails that the recurrence can
be run not only forward but also backward from the initial values,
yielding a bi-infinite sequence to which we shall return shortly. The
smallest $d$ for which $\bm{u}$ obeys a relation of the form above
is called the \emph{order}\index{order of a linear recurrence sequence}\index{linear recurrence sequence!order} of the sequence. We associate with the recurrence
relation~\eqref{ch3:eq:lrs} its \emph{characteristic
polynomial}\index{characteristic polynomial}
\[
p(x) \;=\; x^d - a_{d-1}\, x^{d-1} - \cdots - a_1\, x - a_0;
\]
the characteristic polynomial of an LRS is then defined to be that of
its minimal-order recurrence relation.
By convention, the identically zero sequence has order~$0$
and characteristic polynomial~$1$. An LRS is said to be
\emph{simple}\index{simple linear recurrence sequence}\index{linear recurrence sequence!simple} if its
characteristic polynomial has exclusively simple (i.e., non-repeated) roots.

Every LRS admits a closed-form representation as an
\emph{exponential polynomial}\index{exponential-polynomial form}\index{linear recurrence sequence!exponential-polynomial form}\index{closed form|see{exponential-polynomial form}}: if
$\lambda_1, \ldots, \lambda_m$ are the distinct characteristic roots\index{characteristic root}
of $\bm{u}$, then there exist univariate polynomials
$Q_1, \ldots, Q_m$ with algebraic coefficients such that
\begin{equation}
\label{ch3:eq:expoly}
u_n \;=\; \sum_{j=1}^{m} Q_j(n)\, \lambda_j^{\,n}
\qquad (n \in \mathbb{N}).
\end{equation}
For the zero sequence the sum is empty.
An LRS is simple if and only if all of the $Q_j$ are constant
polynomials. The representation and this characterization are established
in Theorem~\ref{ch3:thm:expoly} and the discussion that follows it.

\begin{example}
\label{ch3:ex:fib}
The Fibonacci sequence\index{Fibonacci sequence}
$\langle 0, 1, 1, 2, 3, 5, 8, 13, \ldots \rangle$
satisfies the recurrence $f_{n+2} = f_{n+1} + f_n$ with $f_0 = 0$ and
$f_1 = 1$. Its characteristic polynomial $x^2 - x - 1$ has as its
roots the golden ratio $\varphi = (1 + \sqrt{5})/2$ together with
its Galois conjugate $\tilde{\varphi} = (1 - \sqrt{5})/2$, and the
Fibonacci sequence is therefore simple. It admits the well-known
exponential-polynomial representation
\[
f_n \;=\; \frac{1}{\sqrt{5}}\, \varphi^n
       \;-\; \frac{1}{\sqrt{5}}\, \tilde{\varphi}^{\,n},
\]
known as \emph{Binet's formula}\index{Binet's formula}.
\end{example}

\begin{problem}[The Skolem Problem]
\label{ch3:prob:skolem}\index{Skolem Problem}
Given an LRS $\bm{u}$, does there exist $n \in \mathbb{N}$ such that
$u_n = 0$?
\end{problem}

The Skolem Problem goes back to work of T.~Skolem
nearly a century ago~\cite{Skolem-1934,HalavaHarjuHirvensaloKarhumaki-2005}.
The lack of a decision procedure has been described as ``faintly outrageous'' by
T.~Tao~\cite{Tao-2008}---``it is saying that we do not know how to
decide the halting problem even for `linear' automata''---and as a
``mathematical embarrassment'' by
R.~J.~Lipton~\cite{Lipton-2009}.

\begin{problem}[The Positivity Problem]
\label{ch3:prob:positivity}\index{Positivity Problem}
Given an LRS $\bm{u}$, is it the case that $u_n \geq 0$ for all
$n \in \mathbb{N}$?
\end{problem}

The decidability of the Positivity Problem is stated as open in
the literature going back at least to the
1970s~\cite{Soittola-1976,LindenmayerRozenberg-1976,BerstelMignotte-1976},
as well as in many more recent
treatments~\cite{HalavaHarjuHirvensalo-2006,BellGerhold-2007,LaohakosolTangsupphathawat-2009,TarasovVyalyi-2011,OuaknineWorrell-2014b}.
A procedure for Positivity would also settle Skolem. For an \emph{integer} sequence the key is that
$v_n^2-1$ is negative precisely when $v_n=0$. By\index{Skolem Problem!reduction to Positivity}
Section~\ref{ch3:sec:lrs:closure}, the termwise (or Hadamard)
square of an LRS of order~$d$ is itself an LRS of order at most
$\binom{d+1}{2}$. Subtracting the constant sequence~$1$ gives
another LRS\@. A single Positivity test therefore tells us
whether the original sequence is zero-free.

For a rational LRS $\bm{u}$ we first clear denominators. Let $L$
be the least common denominator of the recurrence coefficients
and initial values, and put $v_n=L^{n+1}u_n$. The first $d$
terms of $\bm{v}$ are integers. In its recurrence the coefficient
of $v_{n+j}$ is $L^{d-j}a_j$, also an integer for $0\leq j<d$.
Thus every $v_n$ is an integer, and $v_n=0$ exactly when $u_n=0$.
This proves that Skolem reduces to Positivity. We suspect
that Positivity is considerably harder, and shall see why in
Section~\ref{ch3:sec:positivity}.

A natural variant of the Positivity Problem is the following.

\begin{problem}[The Ultimate Positivity Problem]
\label{ch3:prob:ultpos}\index{Ultimate Positivity Problem}
Given an LRS $\bm{u}$, does there exist $N \in \mathbb{N}$ such that
$u_n \geq 0$ for all $n \geq N$?
\end{problem}

While the Skolem and Positivity Problems remain open for the class of
simple LRS, as we shall see below, the Ultimate Positivity Problem is
decidable on this class.  It is worth remarking that, in a natural
measure-theoretic sense, `most' LRS are simple: for instance, when
drawing a polynomial uniformly at random by sampling its coefficients
independently and uniformly at random from a large interval, the
probability that the polynomial has simple roots tends to one as
the length of the interval grows.

\paragraph{The Skolem--Mahler--Lech Theorem.}
The structure of the zero set\index{zero set} $\{n \in \mathbb{N} : u_n = 0\}$ of an
LRS is described by the celebrated theorem of T.~Skolem, K.~Mahler, and
C.~Lech~\cite{Skolem-1934,Mahler-1935,Lech-1953}.

\begin{theorem}[Skolem--Mahler--Lech]
\label{ch3:thm:sml-intro}
\index{Skolem--Mahler--Lech Theorem} Given a linear recurrence sequence
$\bm{u}$, the set $\{n \in \mathbb{N} : u_n = 0\}$ is a union of
finitely many full arithmetic progressions,\footnote{Here a full arithmetic
progression is a set $\{r+Ln:n\in\mathbb N\}$, where $L\geq1$ and
$0\leq r<L$.} together with a finite set.
\end{theorem}

This theorem will be discussed at length in Sections~\ref{ch3:sec:lrs}
and~\ref{ch3:sec:skolem}; for now we make just three remarks.
Firstly, although this survey focuses on LRS over the rational
numbers, the Skolem--Mahler--Lech Theorem applies more generally
to LRS over fields of characteristic zero. Secondly, the
statement of the theorem can be refined by considering the notion of
\emph{non-degeneracy}\index{non-degenerate linear recurrence sequence}\index{linear recurrence sequence!non-degenerate}
of an LRS\@. An LRS is non-degenerate provided that no quotient of two
distinct characteristic roots is a root of unity.  A given LRS can be
effectively decomposed as an interleaving of finitely many
non-degenerate subsequences, some of which may be identically
zero. The core of the Skolem--Mahler--Lech Theorem is then the
assertion that a non-zero non-degenerate LRS has only finitely many
zeros. The difficulty lies in finding those finitely many zeros.
The known proofs give no way of telling how far to search.
If we could decide Skolem, we could ask whether a zero exists
and, if so, compute successive terms until we found the first
one. We could then ask the same question about the sequence
starting just after that zero. Finiteness guarantees that we
would eventually get the answer `no'. Conversely, an algorithm
listing the zeros on each non-zero subsequence would decide
Skolem, since we can recognize an identically zero subsequence
from its initial terms. No such algorithm is known in general. Finally, there is no similar simple structural
characterization of the positivity set\index{positivity set}
$\{n \in \mathbb{N} : u_n \geq 0\}$ of an LRS\@.  What is known in
general is that the positivity set always has a well-defined
density~\cite{BellGerhold-2007}, which can in fact be computed to
arbitrary precision~\cite{Kelmendi-2022}.

For the purposes of this survey, the effective nature of the
decomposition of an arbitrary LRS as an interleaving of finitely
many non-degenerate sequences allows us to assume without loss of
generality, whenever convenient, that all our LRS are non-degenerate, and
hence are either identically zero or possess only finitely many zeros.

\paragraph{Bi-infinite sequences and the Bi-Skolem Problem.}
A useful concept in the study of LRS is that of their bi-infinite
completion\index{bi-infinite completion}~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022}.
Since we have assumed that the tail coefficient $a_0$
of the recurrence~\eqref{ch3:eq:lrs} is non-zero, the recurrence can be run
backward as well as forward from the initial values, yielding a
\emph{linear recurrence
bi-sequence}\index{linear recurrence bi-sequence}\index{LRBS|see{linear recurrence bi-sequence}}
(LRBS) $\bm{u} = \langle u_n \rangle_{n=-\infty}^{\infty}$. The
bi-infinite completion of the Fibonacci sequence, for example, is
\[
\langle \ldots, 5, -3, 2, -1, 1, 0, 1, 1, 2, 3, 5, \ldots \rangle.
\]
The notions of order, simplicity, and non-degeneracy all carry over
in the obvious way to LRBS, and the exponential-polynomial
form~\eqref{ch3:eq:expoly} extends without change to all integers
$n \in \mathbb{Z}$. The Skolem--Mahler--Lech Theorem also remains
valid in the bi-infinite setting: a non-zero non-degenerate LRBS has only
finitely many zeros. 
The natural analogue of the Skolem Problem in
this setting is the following.

\begin{problem}[The Bi-Skolem Problem]
\label{ch3:prob:biskolem}
\index{Bi-Skolem Problem}
Given an LRBS $\bm{u}$, does there exist $n \in \mathbb{Z}$ such
that $u_n = 0$?
\end{problem}

Why allow negative indices? One reason is a classical conjecture,
the \emph{Exponential Local-Global Principle}
(Section~\ref{ch3:sec:skolem-conditional}). Suppose we can run
a simple LRBS in both directions modulo an integer $m\geq2$
and never encounter the residue~$0$. Then the sequence certainly
has no zero. The conjecture says that whenever a simple LRBS is
zero-free, some such $m$ will witness this fact.

Each test is finite. There are only finitely many possible
blocks of $d$ consecutive residues, and each block determines
both the next and the previous block. So the blocks repeat
periodically. If the conjecture holds, we can decide Bi-Skolem
for simple LRBS by alternating between two searches. We try
indices $0,1,-1,2,-2,\ldots$ in search of a zero, and suitable
moduli $m$ in search of a proof that there is none.

The Exponential Local-Global Principle concerns bi-sequences;
its analogue for ordinary LRS fails.  Consider, for example, the shifted Fibonacci sequence
$\langle 1, 1, 2, 3, 5, 8, 13, \ldots \rangle$. This LRS is
zero-free, but
its bi-infinite completion has a zero at index $-1$,
where we find $f_0=0$.  Moreover the
sequence is periodic when interpreted in $\mathbb{Z}/m\mathbb{Z}$ for
any non-zero modulus $m$.
Thus the shifted Fibonacci sequence
necessarily contains infinitely many zeros modulo $m$, for any $m \geq
2$. Metaphorically speaking, the shifted Fibonacci sequence is haunted
by the `ghost' of a zero in its past.

\paragraph{Where Skolem and Positivity arise.}
The Skolem and Positivity Problems connect number theory with
automata, formal languages, and algorithmic verification. In the
(non-exhaustive) list of applications below, they arise either directly or through reductions
that establish the hardness of other decision problems:
\begin{itemize}
\item \emph{Theoretical biology and developmental
systems}~\cite{LindenmayerRozenberg-1976,Soittola-1976}, where
Skolem-type questions arise in the analysis of Lindenmayer systems
and their growth functions.
\item \emph{Formal power series and weighted
automata}~\cite{BerstelReutenauer-2010,RozenbergSalomaa-1994,SalomaaSoittola-1978},
where the Skolem Problem arises in connection with decision problems
on the support of rational power series.
\item \emph{Loop termination and program
verification}~\cite{OuaknineSousaPintoWorrell-2015,OuaknineWorrell-2015,KarimovLefaucheuxOuakninePurserVaronkaWhitelandWorrell-2022},
where reachability of zero (or of a negative number) by an LRS captures the termination of
simple linear loops over the integers.
\item \emph{Reachability for linear dynamical
systems}~\cite{KannanLipton-1986,ChonevOuaknineWorrell-2015,BaierFunkeJantschKarimovLefaucheuxLucaOuakninePurserWhitelandWorrell-2021},
encompassing the Orbit Problem, the Polyhedron-Hitting Problem, and
their parametric and control-theoretic analogues.
\item \emph{Markov chains, Markov decision processes, and probabilistic
programs}~\cite{AkshayAntonopoulosOuaknineWorrell-2015,Vahanwala-2024,AghamovBaierKarimovNieuwveldOuakninePiribauerVahanwala-2024, PiribauerBaier-2020,BartheJacommeKremer-2022},
where Skolem-hardness and Positivity-hardness arise pervasively in
quantitative verification.
\item \emph{Control theory}~\cite{BlondelTsitsiklis-2000,FijalkowOuakninePoulySousaPintoWorrell-2019}, where
Skolem arises when we ask whether a trajectory ever hits a
given hyperplane. With restrictions on the allowed controls, even
reaching a given point can be Skolem-hard or Positivity-hard.
\item \emph{Matrix semigroups}~\cite{BellPotapovSemukhin-2021,CaiLiptonZalcstein-2000},
where a version of the matrix mortality problem asks whether a
particular entry of a power of a given matrix ever vanishes.
That entry, as a function of the exponent, satisfies a linear
recurrence.
\end{itemize}

\paragraph{The contemporary landscape.}
At what orders can we decide these problems? For Skolem
the answer has barely changed since the mid-1980s.
M.~Mignotte, T.~N.~Shorey, and R.~Tijdeman~\cite{MignotteShoreyTijdeman-1984}
and, independently, N.~K.~Vereshchagin~\cite{Vereshchagin-1985}
settled the problem up to order~$4$. Both proofs used Baker's
Theorem on linear forms in logarithms~\cite{Baker-1975}.
Order~$5$ remains open.

For Positivity we can go up to order~$5$ in
general~\cite{OuaknineWorrell-2014b} and up to order~$9$ for
simple LRS~\cite{OuaknineWorrell-2014a}. If we allow repeated roots, an algorithm
for order~$6$ would already tell us how well certain
transcendental numbers can be approximated by rationals.

One recent advance concerns the field of coefficients. P.~Bacik
settled Skolem at order~$4$ even when the coefficients and
initial terms are algebraic numbers~\cite{Bacik-2025}.
For rational sequences of order at most~$4$, the best complexity
bound went from $\NP^{\RP}$ to $\co\RP$~\cite{BacikOuaknineWorrell-2026}.

We can also restrict the indices at which we look for zeros.
Suppose we fix an infinite set $\mathcal S$ of indices and can
find all the zeros in $\mathcal S$ of any non-zero, non-degenerate
LRS\@. We call $\mathcal S$ a \emph{Universal Skolem Set}\index{Universal Skolem Set}.
The first construction gave a set of density
zero~\cite{LucaOuaknineWorrell-2021}. Sets of positive lower
density followed, first for simple LRS~\cite{LucaOuaknineWorrell-2022}
and then also for LRS with repeated
roots~\cite{LucaMaynardNoubissieOuaknineWorrell-2023}.
We now have a Universal Skolem Set of density
one~\cite{LucaOuaknineWorrell-2026}. In other words, the
proportion of indices we have to leave out tends to zero.

Several further results depend on conjectures. The Exponential
Local-Global Principle and a weak form of the $p$-adic Schanuel
Conjecture would let us decide Skolem for simple LRS of every
order~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022}.\footnote{The
  Exponential Local-Global Principle alone suffices at
  order~$5$~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022}
  and for simple LRS of orders $6$ and~$7$~\cite[Theorem~2.1.10
  and Section~2.4]{Nieuwveld-2025}.}
The full $p$-adic Schanuel Conjecture has consequences of its
own. It would settle a $p$-adic version of Skolem and let us
decide whether two coprime LRS have a zero at the same
index~\cite{BacikOuakninePurserWorrell-2026}. Finally, a
conjecture about gaps between primes would settle Skolem for
\emph{all} LRS, including those with repeated
roots~\cite{LucaOuaknineWorrell-2025,LucaOuaknineWorrell-2026}.

\paragraph{Scope and structure of this survey.}
We cover the present state of the Skolem and
Positivity Problems, with a particular emphasis on results and techniques that
have appeared since the mid-2010s.\footnote{An earlier and
considerably shorter exposition of some of the material below,
tracing the development of the field up to that point, appeared in
2015 as a SIGLOG News article~\cite{OuaknineWorrell-2015}; the present
survey substantially supersedes and extends that exposition.} We focus on rational and algebraic LRS\@. In positive
characteristic we know considerably more about the zeros,
thanks in particular to H.~Derksen~\cite{Derksen-2007}.
Section~\ref{ch3:sec:related} gives a brief account.

Section~\ref{ch3:sec:prelim} introduces the mathematical background
needed throughout: algebraic numbers and heights, Baker's Theorem on
linear forms in logarithms, and the fundamentals of $p$-adic
analysis. Section~\ref{ch3:sec:lrs} then develops the basic theory
of linear recurrence sequences in characteristic~$0$, including
their exponential-polynomial form, non-degeneracy, and closure
properties.

Section~\ref{ch3:sec:certificates} introduces \emph{certificates}
of zero-freeness and non-negativity. All known
unconditional decidability results, and most known conditional
ones, can be cast in terms of three classes of such certificates:
separation bounds (in either Archimedean or non-Archimedean form),
modular invariants, and semialgebraic invariants. 

Sections~\ref{ch3:sec:skolem}
and~\ref{ch3:sec:skolem-conditional} treat the Skolem Problem.
Section~\ref{ch3:sec:skolem} covers the Skolem--Mahler--Lech
Theorem, $p$-adic leapfrogging, the unconditional decidability
results at low orders and for the MSTV class, and recent complexity
advances~\cite{BacikOuaknineWorrell-2026}.
Section~\ref{ch3:sec:skolem-conditional} surveys conditional and
alternative approaches: the Bi-Skolem Problem and the Exponential
Local-Global Principle, the $p$-adic Schanuel Conjecture and the
conditional decidability results for simple LRS, the $p$-adic
Skolem Problem, the construction of Universal Skolem Sets, the
Cram\'er heuristic for large zeros, and twisted rational zeros.

Section~\ref{ch3:sec:positivity} treats the Positivity and Ultimate
Positivity Problems:
the unconditional decidability results at low orders and on simple
LRS, the Diophantine hardness barrier at order~$6$ for general
LRS, the frontier at order~$10$ for simple LRS, and some of the
related reduction machinery around the Positivity Problem.

Section~\ref{ch3:sec:examples} gives worked examples, from the
Fibonacci sequence to a simple LRS of order~$10$ whose positivity
remains open.
Section~\ref{ch3:sec:related} surveys the broader context: the
Skolem Problem in positive characteristic, continuous-time
analogues, robust and pseudo-variants, and a list of open problems.

\paragraph{What we do not cover.} A full treatment of the
connections between the Skolem and Positivity Problems and algorithmic
verification of linear and probabilistic systems would require a
survey of its own. We therefore content ourselves in
Section~\ref{ch3:sec:related} with pointers to the
literature. Likewise, we shall not discuss continuous-time linear
dynamical systems beyond a brief mention.
Finally, we omit any treatment of holonomic ($P$-finite) sequences, which
generalize linear recurrences with constant coefficients to the
setting of polynomial coefficients; for an entry point into that
literature we refer to~\cite{KauersPaule-2011,Ouaknine-2020}.

\section{Mathematical Preliminaries}
\label{ch3:sec:prelim}

In this section we collect the number-theoretic and $p$-adic
background needed in the remainder of the survey. Our treatment is
deliberately concise: our purpose is to fix notation and to introduce
sufficient machinery to enable the developments that
follow. For thorough expositions of algebraic number theory, the
reader is referred to~\cite{Lang-1994,Neukirch-1999}; for transcendence
theory and Baker's Theorem, to~\cite{Baker-1975,BakerWustholz-2007};
for $p$-adic analysis, to~\cite{Koblitz-1984,Cassels-1986,Robert-2000}.
A reader already comfortable with these topics may safely skim this
section on a first reading and refer back as needed.

\subsection{Algebraic Numbers, Number Fields, and Heights}
\label{ch3:sec:prelim:numfields}

A complex number $\alpha \in \mathbb{C}$ is
\emph{algebraic}\index{algebraic number} if it is a root of some
non-zero polynomial with rational coefficients. Among all such
polynomials, there is a unique monic polynomial of minimal degree,
called the \emph{minimal polynomial}\index{minimal polynomial} of
$\alpha$ over $\mathbb{Q}$ and denoted $\mu_\alpha(x) \in
\mathbb{Q}[x]$. The degree of $\mu_\alpha$ is called the \emph{degree}
of $\alpha$.
The roots of $\mu_\alpha$, including $\alpha$ itself, are called the
\emph{(Galois) conjugates}\index{Galois conjugate} of $\alpha$. An algebraic number is an \emph{algebraic integer}\index{algebraic integer} if its minimal polynomial has integer coefficients. The set of all algebraic numbers forms a field, denoted $\overline{\mathbb{Q}}$, and the algebraic integers form a subring thereof.

Let $K$ be a field extension of $\mathbb{Q}$.
The dimension $[K : \mathbb{Q}]$ of $K$ as a $\mathbb{Q}$-vector space
is called its \emph{degree}.
A finite-degree field extension is called a \emph{number field}\index{number field}.
Every number field is of the form $K = \mathbb{Q}(\alpha)$ for some
algebraic number $\alpha$, in which case $[K : \mathbb{Q}]$ equals the
degree of $\alpha$. The set of algebraic integers contained
in $K$ forms a subring $\mathcal{O}_K$ of~$K$, called the \emph{ring of integers}\index{ring of integers of a number field} of $K$.

For instance, take $K=\mathbb Q(\sqrt{2})$. Every element
of $K$ can be written uniquely as $a+b\sqrt{2}$ with $a,b\in\mathbb Q$,
so the degree is two. The two ways of embedding $K$ into $\mathbb C$
amount to choosing where to send $\sqrt{2}$. Its image must still
square to~$2$, so the choices are $\sqrt{2}$ and $-\sqrt{2}$.

For computational purposes, an algebraic number\index{algebraic number!representation} $\alpha$ of degree~$d$
is conventionally represented by its minimal polynomial $\mu_\alpha(x)
\in \mathbb{Q}[x]$ together with sufficiently accurate rational
approximations of its real and imaginary parts to distinguish it from
its other conjugates. The number of bits of precision needed is
polynomial in the degree and height of $\alpha$, where height is
defined below. With such a
representation, all standard arithmetic operations on
algebraic numbers, and decision of equality, can be carried out
effectively in time polynomial in the bit-size of the input;
see~\cite{Cohen-1993} for a comprehensive account.

\paragraph{Absolute values.} Let $K$ be a number field. An \emph{absolute value}\index{absolute value} on $K$ is a function $|\cdot| : K \to \mathbb{R}_{\geq 0}$ satisfying $|x| = 0$ if and only if $x = 0$, $|xy| = |x| \cdot |y|$, and $|x + y| \leq |x| + |y|$ for all $x, y \in K$. Two absolute values are \emph{equivalent} if they give the same
notion of convergence (equivalently, the same topology on $K$).
An equivalence class of \emph{non-trivial} absolute values is
called a \emph{place}\index{place of a number field} of $K$.
We exclude the trivial absolute value that assigns $1$ to every
non-zero element. There are two kinds of places.

Each of the $[K:\mathbb Q]$ embeddings $\sigma:K\to\mathbb C$
gives an absolute value $|x|_\sigma=|\sigma(x)|$, using the
ordinary modulus on the right. These give the
\emph{Archimedean places}\index{Archimedean place} (or
\emph{infinite places}). For instance, the two embeddings of
$\mathbb Q(\sqrt{2})$ assign different sizes to $1+\sqrt{2}$,
namely $1+\sqrt{2}$ and $\sqrt{2}-1$. Complex-conjugate embeddings,
on the other hand, always give the same absolute value.

Over $\mathbb Q$, finite places measure divisibility by primes. For a
non-zero integer $a$, the valuation $v_p(a)$ counts the factors of $p$
in $a$; for example, $v_3(45)=2$. Extending by
$v_p(a/b)=v_p(a)-v_p(b)$ gives the absolute value
$|x|_p=p^{-v_p(x)}$, with $|0|_p=0$. Thus a number divisible by a
large power of $p$ is small in the $p$-adic absolute value.

In a number field $K$ there may be several ways to measure
divisibility by the same prime. For example, in the Gaussian
integers $\mathbb Z[i]$ we have $5=(2+i)(2-i)$, so we can count
factors of $2+i$ or of $2-i$. More generally we work with the
non-zero prime ideals $\mathfrak p$ of $\mathcal O_K$. Each lies
over a unique rational prime $p$, meaning that the ordinary integers
it contains are precisely the multiples of $p$.
The resulting places are called \emph{non-Archimedean} or
\emph{finite places}\index{non-Archimedean place}.
For $x\in\mathcal O_K\setminus\{0\}$, let $v_{\mathfrak p}(x)$
be the largest integer $k$ for which $x\in\mathfrak p^k$.
This extends to $K^\times$ by
$v_{\mathfrak p}(x/y)=v_{\mathfrak p}(x)-v_{\mathfrak p}(y)$;
we set $v_{\mathfrak p}(0)=+\infty$.

Write $e_{\mathfrak p}=v_{\mathfrak p}(p)$, called the
\emph{ramification index}\index{ramification index} of $\mathfrak p$ over $p$. We define
the corresponding absolute value by
\[
  |x|_{\mathfrak p}:=p^{-v_{\mathfrak p}(x)/e_{\mathfrak p}}.
\]
Why divide by $e_{\mathfrak p}$? This ensures that
$|p|_{\mathfrak p}=1/p$ and, more generally, that
$|x|_{\mathfrak p}=|x|_p$ for every rational number~$x$.

A defining feature of non-Archimedean absolute values is the so-called \emph{ultrametric inequality}\index{ultrametric inequality}, which strengthens the usual triangle inequality:
\[
|x + y|_\mathfrak{p} \;\leq\; \max\bigl(|x|_\mathfrak{p},\, |y|_\mathfrak{p}\bigr).
\]

If the two absolute values differ, equality holds. Indeed, if
$|x|_{\mathfrak p}>|y|_{\mathfrak p}$, applying the same inequality
to $x=(x+y)-y$ shows that $|x+y|_{\mathfrak p}$ cannot be smaller
than $|x|_{\mathfrak p}$. Thus in a sum that vanishes, at least
two terms must tie for the largest absolute value.

\paragraph{Heights.} The notion of \emph{height}\index{height!of an algebraic number} provides a quantitative measure of the arithmetic complexity of an algebraic number. For a rational number $a/b$ in lowest terms, with $b > 0$, the natural notion of size is $\max(|a|, b)$. Heights generalize this to arbitrary algebraic numbers in a way that interacts well with field operations.

The \emph{absolute (logarithmic) Weil height}\index{Weil height} of an algebraic number $\alpha$ of degree~$d$, with conjugates $\alpha = \alpha_1, \alpha_2, \ldots, \alpha_d$, is defined as follows. Writing
\[
a_d \prod_{i=1}^{d} (x - \alpha_i) \;\in\; \mathbb{Z}[x] \quad (\gcd \text{ of coefficients } 1,\ a_d > 0)
\]
for the primitive integer multiple of the minimal polynomial $\mu_\alpha$, one sets
\[
h(\alpha) \;:=\; \frac{1}{d} \left( \log a_d \;+\; \sum_{i=1}^{d} \log \max(1, |\alpha_i|) \right).
\]
For a rational number $a/b$ in lowest terms with $b > 0$, this
specializes to $h(a/b) = \log \max(|a|, b)$, recovering the naive
notion. The Weil height enjoys a number of properties, of which we
record only those we shall need:
\begin{itemize}
\item $h(\alpha) \geq 0$ for all $\alpha \in \overline{\mathbb{Q}}$, with equality if and only if $\alpha = 0$ or $\alpha$ is a root of unity (a result known as Kronecker's theorem\index{Kronecker's theorem!on height}),
\item $h(\alpha + \beta) \leq h(\alpha) + h(\beta) + \log 2$ and $h(\alpha\beta) \leq h(\alpha) + h(\beta)$,
\item $h(\alpha^n)=|n|h(\alpha)$ for $\alpha\ne0$ and all $n\in\mathbb Z$,
\item $h(\alpha) = h(\beta)$ whenever $\alpha$ and $\beta$ are Galois conjugates.
\end{itemize}

We shall also use the following form of \emph{Liouville's inequality}\index{Liouville's inequality}.
If $K$ has degree $D$ and $0\neq\alpha\in K$, then, for every place $v$
with the absolute values chosen above,
\[
|\alpha|_v\;\geq\;\exp\bigl(-D h(\alpha)\bigr).
\]
Thus a non-zero algebraic number of bounded degree and height cannot
be arbitrarily small at any place; see~\cite{Waldschmidt-2000}.

For a rational number, adding one to its logarithmic height
gives, up to a constant factor, the number of bits needed to
write down the numerator and denominator. In general we must
also keep track of the degree. For example, roots of unity all
have height zero, yet their degrees can be arbitrarily large.
The height can be computed to any desired precision from the
minimal polynomial. Together, the degree and height give a
polynomial bound on the number of bits needed to represent
$\alpha$, and conversely each is polynomially bounded in this
bit-size~\cite{Waldschmidt-2000}.

\subsection{Baker's Theorem on Linear Forms in Logarithms}
\label{ch3:sec:prelim:baker}

How close can two powers, say $2^r$ and $3^s$, come to one
another \emph{relative to their size}? Taking logarithms leads
us to ask how small $r\log 2-s\log 3$ can be. Baker's Theorem
gives a computable lower bound, provided the difference is
non-zero. A.~Baker received the Fields Medal in 1970 for his work
on such linear forms in logarithms\index{linear forms in logarithms}~\cite{Baker-1975}. His results
allow algebraic coefficients, although for our purposes integer
coefficients suffice. See~\cite{BakerWustholz-2007,Matveev-2000} for
sharper formulations.

\begin{theorem}[Baker]
\label{ch3:thm:baker}
\index{Baker's Theorem}
Let $\alpha_1, \ldots, \alpha_n$ be non-zero algebraic numbers, and let $\log \alpha_1, \ldots, \log \alpha_n$ denote
the principal values of the logarithms, with imaginary parts
in $(-\pi,\pi]$. Let $b_1, \ldots, b_n \in \mathbb{Z}$, set $B := \max(|b_1|, \ldots, |b_n|, 3)$, and let
\[
\Lambda \;:=\; b_1 \log \alpha_1 + b_2 \log \alpha_2 + \cdots + b_n \log \alpha_n.
\]
If $\Lambda \neq 0$, then there is an effectively computable constant $C > 0$, depending only on $n$, on the degree of the number field $\mathbb{Q}(\alpha_1, \ldots, \alpha_n)$, and on the heights $h(\alpha_i)$, such that
\[
|\Lambda| \;\geq\; B^{-C}.
\]
\end{theorem}

The constant $C$ in Theorem~\ref{ch3:thm:baker} is, in concrete formulations, of the order
\[
C \;=\; (16 n d)^{2(n+2)} \prod_{i=1}^{n} \max\bigl(h(\alpha_i),\, |\log \alpha_i| / d,\, 1/d\bigr),
\]
where $d$ is the degree of the number field $\mathbb{Q}(\alpha_1,
\ldots, \alpha_n)$. The dependence of this lower bound on $n$ is doubly
exponential, but for fixed $n$ the dependence on the remaining
parameters is benign.
For LRS of bounded order, the associated linear forms involve only
a bounded number of logarithms.

\paragraph{The $p$-adic version.} In addition to the classical
Archimedean version, a $p$-adic analogue of Baker's Theorem is
needed. We formulate below a statement of this result, established by K.~Yu in~\cite{Yu-1999}.
The statement is closely parallel to the Archimedean case, albeit
phrased in terms of the $\mathfrak{p}$-adic valuation of the
quantity $\alpha_1^{b_1} \cdots \alpha_n^{b_n} - 1$ rather than in
terms of a linear form in $p$-adic logarithms.

\begin{theorem}[Baker, $p$-adic version]
  \label{ch3:thm:baker-padic}\index{Baker's Theorem!p-adic version@$p$-adic version}
Let $\alpha_1,\ldots,\alpha_n$ be non-zero algebraic numbers contained in a
number field $K$ of degree $d$. Let $\mathfrak{p} \subseteq \mathcal{O}_K$ be
a prime ideal lying above the rational prime $p$, such that
$v_{\mathfrak{p}}(\alpha_i) = 0$ for $i = 1, \ldots, n$. Let
$b_1, \ldots, b_n \in \mathbb{Z}$ be such that
\[
  \Xi := \alpha_1^{b_1} \cdots \alpha_n^{b_n} - 1 \neq 0.
\]
Then
\[
  v_{\mathfrak{p}}(\Xi) \;\leq\; C\, A_1 \cdots A_n \, \log B,
\]
where
\[
  A_j \geq \max\{\, h(\alpha_j),\, \log p \,\} \quad (j = 1, \ldots, n),
  \qquad
  B \geq \max\{\, |b_1|, \ldots, |b_n|,\, 3 \,\},
\]
and $C > 0$ is an effectively computable constant depending only on $n$, $d$,
and $\mathfrak{p}$.
\end{theorem}

The Archimedean and $p$-adic versions of Baker's Theorem are the basic tools underlying virtually all known unconditional decidability results for the Skolem and Positivity Problems at low orders, and we shall invoke them frequently in Sections~\ref{ch3:sec:skolem} and~\ref{ch3:sec:positivity}.

\subsection{\texorpdfstring{$p$}{p}-adic Numbers and \texorpdfstring{$p$}{p}-adic Analysis}
\label{ch3:sec:prelim:padic}

The $p$-adic numbers play a central role in the study of the Skolem
Problem, beginning with Skolem's original method, which underlies
the Skolem--Mahler--Lech Theorem (Section~\ref{ch3:sec:skolem:sml}).
We collect here the basic definitions and the technical results we
shall need.

\paragraph{Construction.} Fix a rational prime $p$ (i.e., a prime
number in $\mathbb{N}$). The $p$-adic
absolute value\index{p-adic absolute value@$p$-adic absolute value} $|\cdot|_p$ on $\mathbb{Q}$ is defined by $|0|_p := 0$
and, for $x = p^k a/b$ with $\gcd(a, p) = \gcd(b, p) = 1$, by
$|x|_p := p^{-k}$. The corresponding $p$-adic valuation\index{p-adic valuation@$p$-adic valuation} is
$v_p(x)=-\log |x|_p/\log p$ for $x\ne0$, with $v_p(0)=+\infty$. The field $\mathbb{Q}_p$ of
\emph{$p$-adic numbers}\index{p-adic numbers@$p$-adic numbers}
is obtained by completing $\mathbb Q$ with respect to $|\cdot|_p$,
just as completing $\mathbb Q$ in the usual absolute value gives
$\mathbb R$. To see what convergence now means, take $p=5$.
The partial sums $4,\,4+4\cdot5,\,4+4\cdot5+4\cdot5^2,\ldots$
tend to $-1$. Indeed the sum of the first $k$ terms is $5^k-1$,
whose $5$-adic distance from $-1$ is $5^{-k}$. The valuation ring of $\mathbb Q_p$
\[
\mathbb{Z}_p \;:=\; \{x \in \mathbb{Q}_p : |x|_p \leq 1\}
\]
is the ring of \emph{$p$-adic integers}\index{p-adic integers@$p$-adic integers},
and is the natural domain on which the $p$-adic analytic functions
arising from LRS will be defined.

The field $\mathbb{Q}_p$ is locally compact and complete, but not
algebraically closed. For our applications, we shall typically need
to work in a finite extension $K_\mathfrak{p}$ of
$\mathbb{Q}_p$, large enough to contain the characteristic roots of
the LRS under consideration. Such an extension comes with its own
ring of integers $\mathcal{O}_\mathfrak{p}$, and the $p$-adic
absolute value $|\cdot|_p$ extends uniquely from $\mathbb{Q}_p$ to
$K_\mathfrak{p}$. The algebraic
closure $\overline{\mathbb{Q}_p}$ of $\mathbb{Q}_p$ is itself not
complete, and its completion $\mathbb{C}_p$\index{p-adic complex numbers@$p$-adic complex numbers ($\mathbb{C}_p$)} is both algebraically
closed and complete; $\mathbb{C}_p$ is the natural $p$-adic
analogue of the complex numbers. We shall need $\mathbb{C}_p$ only
occasionally; it also provides a uniform setting in which the various
finite extensions encountered in the sequel may all be embedded.

\paragraph{Power series and discs.} For $a$ in (a finite extension
of) $\mathbb{Q}_p$ and $r > 0$, write
\[
D(a, r) \;:=\; \{x : |x - a|_p \leq r\}
\]
for the closed disc\index{p-adic disc@$p$-adic disc} of radius $r$ around $a$.
In $\mathbb Q_p$, for $a\in\mathbb Z_p$ and an integer $k\geq0$,
the disc $D(a,p^{-k})$ consists of the $x\in\mathbb Z_p$ satisfying
$x\equiv a\pmod{p^k}$. Any member of a congruence
class can represent the class. Likewise any point of a $p$-adic
disc can serve as its center, since the ultrametric inequality
gives $D(a,r)=D(b,r)$ whenever $|a-b|_p\leq r$. In particular,
each closed disc of positive radius is also open. The whole
of $\mathbb Z_p$ is the closed unit disc $D(0,1)$ in $\mathbb Q_p$.

A power series $f(x) = \sum_{n \geq 0} c_n x^n$ with $p$-adic
coefficients $c_n$ converges on $D(0, r)$ provided that
$|c_n|_p\, r^n \to 0$ as $n \to \infty$. Standard examples include
the $p$-adic exponential\index{p-adic exponential@$p$-adic exponential}
\[
\exp_p(x) \;:=\; \sum_{n \geq 0} \frac{x^n}{n!},
\]
which converges on the open disc
$\{x : |x|_p < p^{-1/(p-1)}\}$, and the $p$-adic logarithm\index{p-adic logarithm@$p$-adic logarithm}
\[
\log_p(1 + x) \;:=\; \sum_{n \geq 1} \frac{(-1)^{n+1} x^n}{n},
\]
which converges on $\{x : |x|_p < 1\}$. The latter extends
uniquely to a continuous homomorphism from the multiplicative group
$K_\mathfrak{p}^\times$ of any finite extension $K_\mathfrak{p}$ of
$\mathbb{Q}_p$ to the additive group of $K_\mathfrak{p}$,
satisfying $\log_p(p) = 0$ and $\log_p(\zeta) = 0$ for every root
of unity $\zeta$. To use the exponential and logarithm as
inverses we stay in the smaller discs where both series apply.
For $|x|_p<p^{-1/(p-1)}$ we have
\[
  \log_p(\exp_p x)=x,\qquad \exp_p(\log_p(1+x))=1+x.
\]

\paragraph{Strassmann's Theorem.} The single most important analytic
tool for our purposes is the following.

\begin{theorem}[Strassmann's Theorem]
\label{ch3:thm:strassmann}
\index{Strassmann's Theorem}
Let $f(x) = \sum_{n \geq 0} c_n x^n$ be a non-zero $p$-adic power
series converging on the closed unit disc $D(0, 1)$. Let $N$ be the
largest index such that $|c_N|_p = \max_{n \geq 0} |c_n|_p$. Then
$f$ has at most $N$ zeros in $D(0, 1)$.
\end{theorem}

Strassmann's Theorem is
the $p$-adic analogue of the basic complex-analytic fact that a
non-zero analytic function on a compact disc has only finitely many
zeros, and is what underlies the finiteness assertion of the
Skolem--Mahler--Lech Theorem (Theorem~\ref{ch3:thm:sml}).

A closely related result, of which Strassmann's Theorem is
essentially a corollary, is the \emph{Weierstrass Preparation
Theorem}\index{Weierstrass Preparation Theorem} for $p$-adic power series: any $f$ as above can be
written as $f(x) = u(x) \cdot P(x)$, where $P$ is a polynomial of
degree $N$ with all its roots in the closed unit disc of $\mathbb C_p$,
and $u(x)$ is a power series that converges and has no zeros on this
disc. Some roots of $P$ may lie outside $\mathbb Q_p$. For example,
$x^2+1$ has two roots in the closed unit disc of $\mathbb C_3$
and none in $\mathbb Z_3$. This finer statement
underlies the complexity results of
Section~\ref{ch3:sec:skolem:complexity}.

\paragraph{Mahler series.} A \emph{Mahler series}\index{Mahler series}
is a formal series 
\[
f(x) \;=\; \sum_{k \geq 0} c_k \binom{x}{k},
\]
where $\binom{x}{k}$ is the polynomial
$\binom{x}{k}:=\frac{x(x-1)\cdots (x-k+1)}{k!}$ and
$c_k \in \mathbb Q_p$ are such that $|c_k|_p \to 0$ as
$k\to \infty$.  A classical theorem of K.~Mahler asserts that $f$
as above defines a continuous function $f:\mathbb Z_p\to \mathbb Q_p$
and that every such function admits a unique representation in this
form.  We shall need to know when we can rearrange this series as a
power series in $x$ converging on the closed unit disc. The denominator $k!$ in $\binom{x}{k}$ may
cost us some factors of $p$. It suffices that
$v_p(c_k)-v_p(k!)$ tend to infinity, since the numerator is a
polynomial with integer coefficients. Counting the multiples
of $p$, then of $p^2$, and so on, gives
\[
  v_p(k!)=\sum_{j\geq1}\lfloor k/p^j\rfloor\leq k/(p-1).
\]
Thus $v_p(c_k)\geq k$ suffices for odd $p$. For $p=2$ we
can use $v_2(c_k)\geq2k$.
Mahler series are used to manipulate $p$-adic interpolations of
integer sequences in the algorithms
of~\cite{BacikOuaknineWorrell-2026,BacikOuakninePurserWorrell-2026};
see Section~\ref{ch3:sec:skolem:complexity}.

\subsection{A Note on Models of Computation}
\label{ch3:sec:prelim:complexity}

Throughout the survey, all complexity statements are with respect to
the standard Turing machine model, with inputs encoded in binary unless stated otherwise.
A rational LRS is encoded by the rational coefficients of its defining recurrence and its rational initial values. The bit-size\index{linear recurrence sequence!bit-size} of an LRS is the total bit-length of this encoding.

The complexity classes we shall work with include the standard classes $\mathsf{P}$, $\mathsf{NP}$, $\mathsf{coNP}$, $\mathsf{PSPACE}$, the randomized classes $\RP$ and $\co\RP$, and, in Section~\ref{ch3:sec:positivity}, the relativized classes $\NP^{\mathsf{PosSLP}}$ and $\co\NP^{\mathsf{PosSLP}}$. We shall also briefly mention the \emph{Counting Hierarchy}\index{Counting Hierarchy} $\mathsf{CH}$, a hierarchy of complexity classes built from $\PP$ in the same way that the polynomial hierarchy is built from $\NP$, which arises naturally in the analysis of the Positivity Problem at low orders (Sections~\ref{ch3:sec:positivity:low-orders} and~\ref{ch3:sec:positivity:simple}).

Start with $2$ and square it $k$ times. The result,
$2^{2^k}$, takes $2^k+1$ bits to write down, yet the calculation
itself has just $k$ steps. A straight-line program\index{straight-line program} records
those steps. Equivalently, an arithmetic circuit\index{arithmetic circuit} records which
earlier results each step uses.

For such a circuit with integer inputs and operations $+$, $-$,
and $\times$, the problem $\mathsf{PosSLP}$\index{PosSLP@$\mathsf{PosSLP}$} asks whether the
output is strictly positive. Whether $\mathsf{PosSLP}\in\mathsf{P}$
is a major open problem~\cite{AllenderBurgisserKjeldgaardPedersenMiltersen-2009}.
Asking instead whether the output is zero gives $\mathsf{EqSLP}$\index{EqSLP@$\mathsf{EqSLP}$},
which is known to be in $\co\RP$~\cite{Schonhage-1979}.

\section{Linear Recurrence Sequences}
\label{ch3:sec:lrs}

In this section we develop the basic theory of linear recurrence
sequences. We state the results for rational LRS, which is our
principal setting; the theory extends to LRS over any number field
(Section~\ref{ch3:sec:lrs:algebraic}) and in fact the
algebraic descriptions and the Skolem--Mahler--Lech Theorem also
hold over arbitrary fields of characteristic~$0$.
Most of the
material is classical and can be found, for example,
in~\cite{EverestvanderPoortenShparlinskiWard-2003,Stanley-2012,KauersPaule-2011}.

\subsection{The Exponential-Polynomial Form}
\label{ch3:sec:lrs:expoly}

Recall from Section~\ref{ch3:sec:intro} that a rational LRS of order
 $d\geq1$ is a sequence $\bm{u} = \langle u_n \rangle_{n=0}^{\infty}$ of
rational numbers satisfying a recurrence
\begin{equation}
\label{ch3:eq:lrs-section3}
u_{n+d} \;=\; a_{d-1}\, u_{n+d-1} \,+\, \cdots \,+\, a_0\, u_n
\qquad (n \in \mathbb{N})
\end{equation}
with $a_0, \ldots, a_{d-1} \in \mathbb{Q}$ and $a_0 \neq 0$, where
$d$ is least with this property, and that its characteristic
polynomial\index{characteristic polynomial} is
\[
p(x) \;=\; x^d - a_{d-1}\, x^{d-1} - \cdots - a_1\, x - a_0.
\]
The roots of $p(x)$ in $\overline{\mathbb{Q}}$ are the
\emph{characteristic roots}\index{characteristic root} of the LRS;
the assumption $a_0 \neq 0$ ensures that none of these roots is zero.
Throughout the survey, we denote the distinct characteristic roots
by $\lambda_1, \ldots, \lambda_m$, and their respective multiplicities
in $p(x)$ by $e_1, \ldots, e_m$, so that $\sum_{j=1}^{m} e_j = d$.

The following result gives the closed form of an LRS\@.

\begin{theorem}[\cite{EverestvanderPoortenShparlinskiWard-2003}]
\label{ch3:thm:expoly}
Let $\bm{u}$ be a rational LRS of order $d$, with distinct
characteristic roots $\lambda_1, \ldots, \lambda_m$ of multiplicities
$e_1, \ldots, e_m$. There exist unique polynomials
$Q_1, \ldots, Q_m \in \overline{\mathbb{Q}}[x]$, with
$\deg Q_j \leq e_j - 1$ for each $j$, such that
\begin{equation}
\label{ch3:eq:expoly-thm}
u_n \;=\; \sum_{j=1}^{m} Q_j(n)\, \lambda_j^{\,n}
\qquad (n \in \mathbb{N}).
\end{equation}
The polynomials $Q_j$ have coefficients in the splitting field of
$p(x)$ over $\mathbb{Q}$, and are computable from $\bm{u}$ by solving
a linear system.
\end{theorem}

\begin{proof}[Sketch]
The space $V$ of all sequences of complex numbers satisfying the
recurrence~\eqref{ch3:eq:lrs-section3} is a $\mathbb{C}$-vector space
of dimension $d$, since a sequence in $V$ is uniquely determined by
its first $d$ terms. How does a repeated root enter the closed form? Write $E$
for the shift operator, so that $(E\bm{u})_n=u_{n+1}$.
The recurrence says precisely that $p(E)\bm{u}=0$. For a
polynomial $Q$ and a non-zero number $\lambda$ we have
\[
  (E-\lambda)\langle Q(n)\lambda^n\rangle_n
   = \langle (Q(n+1)-Q(n))\lambda^{n+1}\rangle_n.
\]
Each application lowers a positive polynomial degree by one, and
a constant disappears altogether. Thus a factor
$(x-\lambda_j)^{e_j}$ of $p$ gives us $e_j$ solutions,
namely $\langle n^\ell\lambda_j^n\rangle_n$ for
$0\leq\ell<e_j$.

These $d$ solutions are linearly independent. Indeed, suppose
$\sum_i Q_i(n)\lambda_i^n=0$ for all $n$, with
$\deg Q_i<e_i$. To isolate the $j$-th term apply
$\prod_{i\ne j}(E-\lambda_i)^{e_i}$. This kills every other
term. On the $j$-th term each $E-\lambda_i$ replaces $Q_j(n)$
by $\lambda_jQ_j(n+1)-\lambda_iQ_j(n)$, which still has the
same degree if $Q_j$ is non-zero, since $\lambda_j\ne\lambda_i$.
Hence $Q_j$ must vanish identically. This proves independence
and gives us a basis of~$V$. 
The coefficients of the $Q_j$ are obtained by solving the invertible
linear system that expresses $u_0,\ldots,u_{d-1}$ in this basis.
All entries of the system lie in the splitting field of $p(x)$, so
its solution lies in that field as well.
\end{proof}

Since $d$ is the order of $\bm{u}$, minimality forces each $Q_j$ to
be non-zero of degree exactly $e_j - 1$: otherwise $\bm{u}$ would
satisfy a shorter recurrence.

The representation~\eqref{ch3:eq:expoly-thm} is called the
\emph{exponential-polynomial form}\index{exponential-polynomial form}\index{linear recurrence sequence!exponential-polynomial form}
of $\bm{u}$. Conversely, an expression of the form~\eqref{ch3:eq:expoly-thm}
with distinct non-zero algebraic bases and non-zero polynomials
$Q_j$ over $\overline{\mathbb Q}$ gives a recurrence of order
at most $\sum_j(\deg Q_j+1)$. Indeed, we can take the polynomial
$\prod_j(x-\lambda_j)^{\deg Q_j+1}$ as in the proof above.
The terms need not be rational. For instance, $(\sqrt{2})^n$
takes irrational values at odd indices.

From a rational recurrence and
its initial values we can compute
the roots and their coefficients in polynomial time, representing
the algebraic numbers individually~\cite{BasuPollackRoy-2006}.
In the reverse direction one must take care over how the
algebraic numbers are given. For example, if they are given
in a common number field with an explicit basis and multiplication
table, we can expand the product above and evaluate the initial
terms in polynomial time.

A characteristic root $\lambda$ is \emph{dominant}\index{dominant characteristic root}\index{characteristic root!dominant} if it
has maximal modulus among all of the characteristic roots, i.e., if
$|\lambda| = \max_i |\lambda_i|$. Likewise, for $\mathfrak{p}$ a prime
ideal, $\lambda$ is \emph{$\mathfrak{p}$-dominant}\index{characteristic root!dominance at a place} if it has maximal
$\mathfrak{p}$-adic absolute value among all characteristic roots, i.e., if
$|\lambda|_{\mathfrak{p}} = \max_i |\lambda_i|_{\mathfrak{p}}$.

Recall that an LRS is
\emph{simple}\index{linear recurrence sequence!simple}\index{simple linear recurrence sequence} if its characteristic polynomial has no repeated
roots, i.e., if $e_j = 1$ for every~$j$. By
Theorem~\ref{ch3:thm:expoly}, this is equivalent to requiring that
each $Q_j$ in~\eqref{ch3:eq:expoly-thm} is a constant polynomial. A
simple LRS thus admits a representation
\begin{equation}
\label{ch3:eq:simple-form}
u_n \;=\; \sum_{j=1}^{d} c_j\, \lambda_j^{\,n}
\qquad (n \in \mathbb{N})
\end{equation}
with $c_j \in \overline{\mathbb{Q}}$ and the $\lambda_j$ pairwise
distinct.

\begin{example}
\label{ch3:ex:fib-revisited}
The Fibonacci sequence (Example~\ref{ch3:ex:fib}) is simple, with
$\lambda_1 = \varphi = (1 + \sqrt{5})/2$,
$\lambda_2 = \tilde\varphi = (1 - \sqrt{5})/2$, and
$c_1 = -c_2 = 1/\sqrt{5}$. The Lucas sequence\index{Lucas sequence}
$\langle 2, 1, 3, 4, 7, 11, 18, \ldots \rangle$,
satisfying the same recurrence $L_{n+2} = L_{n+1} + L_n$ with initial
values $L_0 = 2$, $L_1 = 1$, has characteristic roots
$\varphi$ and $\tilde\varphi$ (the same as the Fibonacci sequence) but
coefficients $c_1 = c_2 = 1$, yielding the closed form
$L_n = \varphi^n + \tilde\varphi^{\,n}$.
\end{example}

\begin{example}
\label{ch3:ex:nonsimple}
Consider the order-$3$ LRS $\bm{u}$ defined by
$u_{n+3} = 5 u_{n+2} - 8 u_{n+1} + 4 u_n$, with initial values
$u_0 = 0$, $u_1 = 1$, $u_2 = 5$. Its characteristic polynomial
$x^3 - 5 x^2 + 8 x - 4 = (x - 1)(x - 2)^2$ has roots $\lambda_1 = 1$
(simple) and $\lambda_2 = 2$ (double); the LRS is therefore not
simple. Its exponential-polynomial form is
\[
u_n \;=\; 1 \cdot 1^n \;+\; (n-1) \cdot 2^n
\qquad (n \in \mathbb{N}),
\]
with $Q_1(n) = 1$ and $Q_2(n) = n - 1$. The non-constant
polynomial $Q_2$, a hallmark of repeated roots, is responsible for
several of the additional difficulties that arise in the analysis
of non-simple LRS, as we shall see in
Sections~\ref{ch3:sec:skolem} and~\ref{ch3:sec:positivity}.
\end{example}

\subsection{The Matrix Form}
\label{ch3:sec:lrs:matrix}

An LRS can also be viewed as an orbit of a linear map\index{linear recurrence sequence!matrix form}. Given an LRS $\bm{u}$
satisfying the recurrence~\eqref{ch3:eq:lrs-section3}, define the
column vector $\bm{v}_n := (u_n, u_{n+1}, \ldots, u_{n+d-1})^\top$
and the \emph{companion matrix}\index{companion matrix} of the
recurrence,
\begin{gather}
A \;:=\; \begin{pmatrix}
0 & 1 & 0 & \cdots & 0 \\
0 & 0 & 1 & \cdots & 0 \\
\vdots & & & \ddots & \vdots \\
0 & 0 & 0 & \cdots & 1 \\
a_0 & a_1 & a_2 & \cdots & a_{d-1}
\end{pmatrix} \;\in\; \mathbb{Q}^{d \times d}.
\label{ch3:eq:companion}
\end{gather}
The first $d-1$ rows move each entry up one place. The last row
computes the next term by the recurrence. Thus
$\bm{v}_{n+1}=A\bm{v}_n$, so $\bm{v}_n=A^n\bm{v}_0$.
Reading off its first entry gives
\begin{equation}
\label{ch3:eq:matrix-form}
u_n \;=\; \bm{e}_1^\top\, A^n\, \bm{v}_0
\qquad (n \in \mathbb{N}),
\end{equation}
where $\bm{e}_1 = (1, 0, \ldots, 0)^\top$ is the first standard basis
vector. The characteristic polynomial of $A$, in the sense of linear
algebra, coincides with the characteristic polynomial of $\bm{u}$;
its roots, with multiplicities, are precisely the eigenvalues of $A$.

More generally, one can consider sequences of the form
$u_n = \bm{\alpha}^\top A^n \bm{\beta}$, where $A$ is an arbitrary
$d \times d$ matrix over $\mathbb{Q}$ and $\bm{\alpha}, \bm{\beta}$
are arbitrary $d$-dimensional rational vectors. If $A$ is invertible, the Cayley--Hamilton Theorem gives a
recurrence of order at most~$d$ for this sequence. Indeed, multiply
the identity $p_A(A)=0$, where $p_A$ is the characteristic
polynomial of $A$, on the left by $\bm{\alpha}^{\top}A^n$
and on the right by $\bm{\beta}$. Invertibility ensures that
$p_A(0)\ne0$, as required by our convention.

If $A$ is singular, write $p_A(x)=x^e q(x)$ with $q(0)\ne0$.
The same argument gives the recurrence associated with $q$
starting at index~$e$. For example, $A=(0)$ and
$\bm{\alpha}=\bm{\beta}=(1)$ give $1,0,0,\ldots$.
Here the whole tail is zero. In general we check the first
$e$ terms separately and use the recurrence for the tail. With this
proviso, the matrix and recurrence descriptions can be converted
into one another in polynomial time.

In matrix form, the Skolem Problem asks:
given a square rational matrix $A$ and rational vectors
$\bm{\alpha}, \bm{\beta}$, does there exist $n \in \mathbb{N}$ such
that $\bm{\alpha}^\top A^n \bm{\beta} = 0$? In the rest of the
survey, we
shall use the two formulations interchangeably. The matrix view is
also the natural starting point for the reachability and
invariant-generation questions concerning linear dynamical systems
that we discuss in Sections~\ref{ch3:sec:certificates:semialgebraic}
and~\ref{ch3:sec:related}.

\subsection{Non-Degeneracy and the Skolem--Mahler--Lech Theorem}
\label{ch3:sec:lrs:nondeg}

\begin{definition}
\label{ch3:def:nondegenerate}
\index{non-degenerate linear recurrence sequence}\index{linear recurrence sequence!non-degenerate}
An LRS $\bm{u}$ with distinct characteristic roots
$\lambda_1, \ldots, \lambda_m$ is \emph{non-degenerate} if no
quotient $\lambda_i / \lambda_j$ (for $i \neq j$) is a root of unity\index{root of unity}.
\end{definition}

Every LRS can be split into finitely many non-degenerate subsequences. Suppose
$\bm{u}$ is degenerate, so that $\lambda_i / \lambda_j = \zeta$ is a
root of unity for some $i \neq j$, of order $L$ say. Then for each
residue class $r \in \{0, 1, \ldots, L - 1\}$, the subsequence
$\langle u_{Ln + r} \rangle_{n=0}^{\infty}$ is again an LRS, with
characteristic roots among the $\lambda_j^L$; in this subsequence,
the roots $\lambda_i^L$ and $\lambda_j^L$ coincide. Applying this
construction with $L$ a suitable common multiple of the orders of
all root-of-unity quotients yields a decomposition of $\bm{u}$ into
$L$ non-degenerate subsequences indexed by residue class modulo $L$.
The integer $L$ is bounded effectively in terms of the degree of the
characteristic roots; a classical theorem of A.~Schinzel~\cite{Schinzel-2008}
guarantees that $L$ may be taken at most $\exp\bigl(O(d \log d)\bigr)$,
where $d$ is the order of the original LRS\@. We summarize:

\begin{proposition}
\label{ch3:prop:nondeg-decomp}\index{linear recurrence sequence!decomposition}
Every rational LRS $\bm{u}$ admits an effective decomposition into a finite
interleaving of non-degenerate subsequences of the same or smaller order. Some of
the subsequences may be identically zero. The number of subsequences in the decomposition
is bounded by $\exp\bigl(O(d \log d)\bigr)$, and the decomposition
itself is computable in time polynomial in the size of the resulting
subsequences.
\end{proposition}

\begin{example}
\label{ch3:ex:degenerate}
The LRS $\bm{u}$ given by $u_{n+2} = -u_n$ with $u_0 = 1$, $u_1 = 0$
is degenerate: its characteristic roots are $\pm i$, whose quotient
$-1$ is a root of unity of order~$2$. The sequence is
$\langle 1, 0, -1, 0, 1, 0, -1, 0, \ldots \rangle$, and decomposes
into two interleaved non-degenerate subsequences:
$\langle 1, -1, 1, -1, \ldots \rangle$ at even indices, and the zero
sequence at odd indices. The Skolem Problem for the original LRS is
then immediately resolved by inspecting the two subsequences.
\end{example}

The zero set of an arbitrary LRS admits the following classical
description.

\begin{theorem}[Skolem--Mahler--Lech]
\label{ch3:thm:sml}
\index{Skolem--Mahler--Lech Theorem}
Let $\bm{u}$ be an LRS over a field of characteristic~$0$. Then the
zero set
\[
Z(\bm{u}) \;:=\; \{ n \in \mathbb{N} : u_n = 0 \}
\]
is the union of finitely many full arithmetic progressions together
with a finite set. Equivalently, in any non-degenerate decomposition
of $\bm{u}$, each non-zero non-degenerate subsequence has only
finitely many zeros.
\end{theorem}

The Skolem--Mahler--Lech Theorem was proved by
T.~Skolem~\cite{Skolem-1934} for LRS over $\mathbb{Q}$, by
K.~Mahler~\cite{Mahler-1935} for algebraic LRS, and by
C.~Lech~\cite{Lech-1953} in the generality stated above. All three
proofs proceed via Skolem's $p$-adic method, which we
develop in Section~\ref{ch3:sec:skolem:sml}. The
restriction to characteristic~$0$ is essential: over the field
$\mathbb{F}_p(x)$, for instance, the order-$3$ LRS
$u_n := (x+1)^n - x^n - 1$ vanishes precisely when $n$ is a power of~$p$. At $n=0$ the value is $-1$. For
$n=p^k m>0$ with $p\nmid m$ we have
$(x+1)^n=(1+x^{p^k})^m$. If $m=1$ the desired cancellation
occurs. If $m>1$ the coefficient of $x^{p^k}$ is $m$, which
is non-zero in $\mathbb F_p$. The zero set is infinite, but
the gaps between successive powers of $p$ tend to infinity,
so it contains no infinite arithmetic progression. The structure of zero sets in
characteristic~$p$ is described by Derksen's
theorem~\cite{Derksen-2007} in terms of $p$-automatic sets; see
Section~\ref{ch3:sec:related} for a brief discussion.

By
Proposition~\ref{ch3:prop:nondeg-decomp}, deciding whether an
arbitrary LRS has a zero reduces to deciding the same question on
each of finitely many non-degenerate subsequences; and by the
Skolem--Mahler--Lech Theorem, each such subsequence is either identically zero or has only
finitely many zeros. The Skolem Problem is therefore equivalent to
the problem of \emph{computing} the finitely many zeros of a
non-zero non-degenerate LRS, and we shall freely make use of this reduction whenever
convenient.

A key effective refinement of the Skolem--Mahler--Lech Theorem
concerns the \emph{number} of zeros of a non-degenerate LRS\@. The
following result, successively sharpened by
W.~M.~Schmidt~\cite{Schmidt-1999}, P.~B.~Allen~\cite{Allen-2007}, and
F.~Amoroso and E.~Viada~\cite{AmorosoViada-2011}, 
bounds the number of zeros in terms of the order alone. The explicit
form below follows the presentation
in~\cite{LucaOuaknineWorrell-2026}.

\begin{theorem}
\label{ch3:thm:zerocount}\index{zero set!number of zeros}
There is an effectively computable function $N : \mathbb{N} \to
\mathbb{N}$ such that any non-zero non-degenerate LRS of order $d$
has at most $N(d)$ zeros. Explicitly, one may take
$N(d) = \bigl(8d^{\,d}\bigr)^{8d^{\,6d}}$.
\end{theorem}

The bound $N(d)$ depends only on the order of the LRS, and is
valid for non-degenerate LRS over any field of
characteristic~$0$.
How sharp is it? F.~Beukers~\cite[Theorem~1]{Beukers-1991}
proved that a non-degenerate rational LRS of order~$3$ has
at most six zeros. Berstel's sequence\index{Berstel's sequence} attains this bound. It satisfies
$u_{n+3} = 2u_{n+2} - 4u_{n+1} + 4u_n$ with initial values
$0, 0, 1$ and has zero set $\{0, 1, 4, 6, 13, 52\}$
(see~\cite{EverestvanderPoortenShparlinskiWard-2003}). Yet
$N(3) = 216^{\,8 \cdot 27^{6}}$ exceeds $10^{10^{9}}$. Unfortunately---and this is precisely the content
of the Skolem Problem---no effective bound is currently known in general on the
\emph{magnitude} of the zeros, and Theorem~\ref{ch3:thm:zerocount}
does not directly help with their computation: even if one knows that
there are at most~$N$ zeros, one does not know in what range to search
for them.

\subsection{Closure Properties}
\label{ch3:sec:lrs:closure}

The class of LRS over a fixed field of characteristic~$0$ is closed under several natural
operations.

\begin{proposition}
\label{ch3:prop:closure}\index{linear recurrence sequence!closure properties}
Let $\bm{u}$ and $\bm{v}$ be LRS of orders $d_u$ and $d_v$
respectively. Then:
\begin{enumerate}
\item the termwise sum
$\bm{u} + \bm{v} := \langle u_n + v_n \rangle_{n=0}^{\infty}$ is an
LRS of order at most $d_u + d_v$,
\item the Hadamard product\index{Hadamard product}
$\bm{u} \odot \bm{v} := \langle u_n v_n \rangle_{n=0}^{\infty}$ is
an LRS of order at most $d_u \cdot d_v$,
\item for any $a \in \mathbb{Q}$, the scalar multiple
$\langle a u_n \rangle_{n=0}^{\infty}$ is an LRS of order at most
$d_u$,
\item for any $a, k \in \mathbb{N}$, the shifted subsequence\index{shifted subsequence}
$\langle u_{an+k} \rangle_{n=0}^{\infty}$ is an LRS of order at most
$d_u$.
\end{enumerate}
Over the field of rational numbers,
all of the corresponding constructions are effective and computable in polynomial
time.\footnote{For the subsequence $\langle u_{an+k}\rangle$ in
item~4, this claim assumes that $a$ and $k$ are given in unary: $a$
is the stride (the step between consecutive selected indices) and $k$
is the shift (the starting index). With binary encodings, the output can be exponentially larger
than the input: for $u_n=2^n$, the recurrence coefficient of
$\langle u_{an}\rangle$ is $2^a$, which requires $a+1$ bits.}
\end{proposition}

In a sum, the only possible characteristic roots are those
already present in one of the two sequences. In a product,
a pair of terms $P(n)\lambda^n$ and $Q(n)\mu^n$ contributes
$P(n)Q(n)(\lambda\mu)^n$. If $\lambda$ and $\mu$ have
multiplicities $r$ and $s$, this term contributes at most
$r+s-1\leq rs$ to the order. Summing $rs$ over all pairs
gives the bound $d_ud_v$. Different pairs may yield the same
product, and terms may even cancel. The bounds are nevertheless
sharp in general.

A consequence used several times below is that, given an LRS
$\bm{u}$, the sequence
$\langle u_n^2 \rangle_{n=0}^{\infty} = \bm{u} \odot \bm{u}$ is also
an LRS, of order at most $\binom{d_u + 1}{2}$.\index{Hadamard square}
To see why squaring improves the product bound, keep track of
all products $u_{n+i}u_{n+j}$ with $0\leq i\leq j<d_u$.
There are $\binom{d_u+1}{2}$ of these. The recurrence for
$\bm u$ expresses the next list as a linear function of the
current one, so Cayley--Hamilton gives the claimed bound. This is the
construction underlying the Skolem-to-Positivity reduction sketched
in Section~\ref{ch3:sec:intro}, and it will reappear in
Section~\ref{ch3:sec:positivity}.

\subsection{Algebraic LRS}
\label{ch3:sec:lrs:algebraic}

While most of our results
concern integer or rational LRS, we shall occasionally consider
\emph{algebraic LRS}\index{algebraic linear recurrence sequence}\index{linear recurrence sequence!algebraic}: LRS whose recurrence
coefficients and initial values lie in a fixed number field~$K$. The closed form, the matrix form, the decomposition into
non-degenerate subsequences, and the Skolem--Mahler--Lech
Theorem all remain available. When $K$ varies, the bounds must
also take the field into account. For example, let $\zeta$
be a primitive $M$-th root of unity with $M>1$. The sequence
$u_n=\zeta^n-1$ has order two over $\mathbb Q(\zeta)$.
Yet splitting it into non-degenerate subsequences at a common
step $L$ requires $M\mid L$, since otherwise $\zeta^L$ and
$1$ are still distinct roots whose quotient is a root of unity.
P.~Bacik's recent
result~\cite{Bacik-2025} for the Skolem Problem at order~$4$ over
the algebraic numbers, which we discuss in
Section~\ref{ch3:sec:skolem:lowdegree}, is naturally formulated in
this setting.

\section{Certificates of Zero-Freeness and Non-Negativity}
\label{ch3:sec:certificates}

A \emph{certificate}\index{certificate} is a finite, checkable argument that an LRS has
no zero, or that all its terms are non-negative. We group the methods
used to produce such certificates into three broad classes: separation
bounds, modular invariants, and semialgebraic invariants.

\subsection{The Certificate Framework}
\label{ch3:sec:certificates:framework}

If an LRS has a zero, its index $n$ is a \emph{positive witness}:
we can compute $u_n$ and check that it vanishes. The difficult case
is an LRS with no zero. How can we establish this with a finite
argument when there are infinitely many indices to check? Such an
argument is a \emph{negative certificate}. 
The algorithms in Sections~\ref{ch3:sec:skolem}
and~\ref{ch3:sec:skolem-conditional} search for a zero or establish
zero-freeness using certificates of the following kinds:
\begin{enumerate}
\item \emph{Separation-bound certificates}\index{separation-bound certificate}, which establish
$|u_n| > 0$ for all $n$ beyond an effectively computable
threshold $N$, by exhibiting a quantitative lower bound on
$|u_n|$ that holds for all such~$n$.
Such bounds often follow from Baker's Theorem on linear forms in
logarithms or its $p$-adic analogue.

\item \emph{Modular invariants}\index{modular invariant}, which establish $u_n \neq 0$ for
\emph{all} $n \in \mathbb{N}$ (or $\mathbb{Z}$, in the case of an
LRBS) by exhibiting a modulus $m \geq 2$ for which the sequence
$\langle u_n \bmod m \rangle$ is everywhere non-zero.
For an integer LRS, checking the witnessing modulus $m$ involves
examining the initial transient and one full period.
\item \emph{Semialgebraic invariants}\index{semialgebraic invariant}, which establish
$u_n \neq 0$ by exhibiting, in the matricial formulation of the
Skolem Problem (Section~\ref{ch3:sec:lrs:matrix}), an
$A$-invariant semialgebraic set\footnote{A \emph{semialgebraic
set}\index{semialgebraic set} is a subset of $\mathbb R^d$ defined by a
finite Boolean combination of polynomial equalities and inequalities.}
$I \subseteq \mathbb{R}^d$ that
contains the initial point $\bm{v}_0$ and is disjoint from the
hyperplane $\{\bm{x} : \bm{e}_1^\top \bm{x} = 0\}$, which the
orbit visits precisely at the zeros of $\bm{u}$.
\end{enumerate}
Certification applies equally to the Positivity Problem, with
non-negativity in place of non-zeroness---though with an important
caveat, to which we return in
Section~\ref{ch3:sec:certificates:positivity}.


\subsection{Separation-Bound Certificates}
\label{ch3:sec:certificates:separation}

The earliest decidability proofs use separation bounds\index{separation-bound certificate}: if one can establish, for a
given LRS $\bm{u}$, an effective bound $N \in \mathbb{N}$ such
that $|u_n| > 0$ for all $n \geq N$, then deciding whether
$\bm{u}$ has a zero reduces to evaluating $u_0, u_1, \ldots,
u_{N-1}$ and checking each.
Such zero-separation bounds come in two kinds, resting either on
the \emph{Archimedean (Euclidean) absolute value} or on one of its
\emph{non-Archimedean ($p$-adic)} counterparts. 
Both kinds are used in the low-order decidability results of
Section~\ref{ch3:sec:skolem:lowdegree}, and both are illustrated
concretely in Section~\ref{ch3:sec:examples:order3}.

Baker-type bounds typically require restrictions on the dominant
roots, as in the MSTV class
(Section~\ref{ch3:sec:skolem:lowdegree}). Another way to obtain
non-Archimedean separation bounds is by \emph{$p$-adic leapfrogging}\index{p-adic leapfrogging@$p$-adic leapfrogging}.
In Section~\ref{ch3:sec:skolem:leapfrogging} we shall see an
example in which $|u_n|_5=|n|_5\geq 1/n$ on the only residue
class left to check. The bound can get arbitrarily small, yet it
suffices to rule out every zero.

\subsection{Modular Invariants}
\label{ch3:sec:certificates:modular}

A zero of an integer LRS is still a zero when we reduce the
sequence modulo $m$\index{modular invariant}. So it suffices to find a single $m\geq 2$
for which the reduced sequence never takes the value zero.

To make this a finite test, keep track of $d$ consecutive
terms modulo $m$, where $d$ is the order of the recurrence.
There are only $m^d$ possible lists. Once a list recurs, all
subsequent terms repeat as well. If $\gcd(a_0,m)=1$, we can
even run the recurrence backwards modulo $m$, so the sequence
is periodic from the start. In this case the period divides
the order of the companion matrix in
$\mathrm{GL}_d(\mathbb Z/m\mathbb Z)$.

The modulus and this finite check give a \emph{modular-invariant}
certificate. Even if the reduced sequence has zeros before the repeating
part begins, we only need to check the corresponding indices
in the original LRS, provided the repeating part itself is
zero-free. 
Modular invariants are also related to separation bounds: a witnessing
modulus of the form $p^k$ amounts precisely to the $p$-adic
separation bound $|u_n|_p > p^{-k}$, valid for all
$n \in \mathbb{N}$.

\paragraph{When modular invariants suffice.} The Exponential
Local-Global Principle (Section~\ref{ch3:sec:skolem:elgp})
asserts, for simple LRBS, that the modular-invariant approach
is in fact \emph{always} sufficient: every zero-free simple LRBS
admits a witnessing modulus~$m$. The principle is conjectural
in general, but is known unconditionally in a number of special
cases (orders $2$ and certain order-$3$ families).

\paragraph{When modular invariants fail.} The non-simple LRS
$u_n = (2n+1)\,2^n$\index{modular invariant!failure} is strictly positive, yet for every
$m \geq 2$ there are infinitely many $n \in \mathbb{N}$ for which
$u_n \equiv 0 \pmod{m}$ (see Example~\ref{ch3:ex:elgp-fails-nonsimple}
in Section~\ref{ch3:sec:skolem:elgp}). Thus even discarding an
arbitrarily long initial segment need not help.

\subsection{Semialgebraic Invariants}
\label{ch3:sec:certificates:semialgebraic}

A third class of certificates uses the matrix formulation of the
Skolem Problem from Section~\ref{ch3:sec:lrs:matrix}. Recall that an LRS $\bm{u}$ of
order $d$ may be realized in matrix form as
$u_n = \bm{e}_1^\top A^n \bm{v}_0$, where $A$ is the companion 
matrix of $\bm{u}$ and $\bm{v}_0 \in \mathbb{Q}^d$ is the initial 
state. The Skolem Problem then becomes the question of whether
the orbit $\{ A^n \bm{v}_0 : n \in \mathbb{N} \}$ ever intersects
the hyperplane $H := \{ \bm{x} \in \mathbb{R}^d : \bm{e}_1^\top
\bm{x} = 0 \}$. A \emph{semialgebraic invariant}\index{semialgebraic invariant}
is a semialgebraic set $I\subseteq\mathbb R^d$ satisfying the
first two conditions below. If it also satisfies the third, we say
that it \emph{separates}\index{semialgebraic invariant!separation} the orbit from $H$.
\begin{enumerate}
\item $\bm{v}_0 \in I$,
\item $A I \subseteq I$, i.e., $I$ is closed under the dynamics, and
\item $I \cap H = \emptyset$.
\end{enumerate}

A separating invariant constitutes a finite, semialgebraic
certificate of zero-freeness: by induction on $n$,
$A^n \bm{v}_0 \in I$ for all $n \geq 0$, hence $A^n \bm{v}_0
\notin H$, hence $u_n \neq 0$.

\paragraph{Algebraic invariants as a special case.} An \emph{algebraic invariant}\index{algebraic invariant}
is one defined by polynomial equations alone. Take all polynomial equations that hold at every point of the orbit.
Their common solutions form
the smallest algebraic set containing the orbit. This set is
itself invariant and is called the \emph{strongest} algebraic
invariant.\index{algebraic invariant!strongest} One can compute a finite list of equations defining
it~\cite{HrushovskiOuakninePoulyWorrell-2018,HrushovskiOuakninePoulyWorrell-2023}.

The strongest algebraic invariant may still meet $H$, even when
the orbit avoids it. In Section~\ref{ch3:sec:examples:fibonacci}
we use an algebraic invariant to show that the Fibonacci orbit
never reaches the origin.

\paragraph{Decidability of existence of semialgebraic invariants.}
Unfortunately, strongest semialgebraic invariants do not generally exist.
A natural algorithmic question is thus whether, given an LRS $\bm{u}$ and a
target hyperplane (or, in the Positivity case, a target
half-space), one can decide whether \emph{some}
semialgebraic invariant separates the orbit
from the target. The following result settles this
in the affirmative~\cite{AlmagorChistikovOuaknineWorrell-2022}.

\begin{theorem}
\label{ch3:thm:semialg-invariants}
There is an effective procedure that, given an LRS $\bm{u}$ in
matrix form $(A, \bm{v}_0)$ and a hyperplane or
half-space $H \subseteq \mathbb{R}^d$
defined by a linear equation or inequality with real
algebraic coefficients, decides whether there
exists a semialgebraic invariant $I \subseteq \mathbb{R}^d$
satisfying $\bm{v}_0 \in I$, $A I \subseteq I$, and
$I \cap H = \emptyset$.
\end{theorem}

The procedure also constructs a separating invariant when one exists.
If it finds that none exists, this alone tells us nothing about
zero-freeness or positivity.

\subsection{Certificates for Positivity}
\label{ch3:sec:certificates:positivity}\index{Positivity Problem!certificates}

The same residue modulo $m$ can represent both a positive and a
negative integer. Likewise, $|x|_p=|{-x}|_p$. A modular or
$p$-adic certificate of zero-freeness therefore tells us
nothing by itself about the sign of a term. Two of our methods
do lend themselves to proving non-negativity.
\begin{enumerate}
\item \emph{Archimedean separation bounds.} Suppose we can write
$u_n=A(n)+B(n)$ and show that $A(n)>|B(n)|$ for all $n$
beyond a computable threshold. Then $u_n>0$ throughout that
range. In the low-order proofs for general LRS of order at
most~$5$~\cite{OuaknineWorrell-2014b} and simple LRS of order at
most~$9$~\cite{OuaknineWorrell-2014a}, Baker's Theorem helps
make this comparison when the contribution $A(n)$ of the dominant
roots comes close to zero and the remaining terms decay
exponentially relative to the dominant scale.
\item \emph{Semialgebraic invariants.} Here we must keep
the orbit out of the open half-space
$\{\bm{x}:\bm{e}_1^\top\bm{x}<0\}$. An $A$-invariant
semialgebraic set containing $\bm v_0$ and avoiding this
half-space does just that. Theorem~\ref{ch3:thm:semialg-invariants}
decides whether such a set exists.
\end{enumerate}

The Diophantine hardness results in
Section~\ref{ch3:sec:positivity:hardness} explain some of the
difficulties encountered by these methods.

\subsection{Beyond Existing Certificate Classes}
\label{ch3:sec:certificates:beyond}

The three certificate classes are
not mutually exclusive: a given LRS may admit certificates
of more than one kind, and a successful decidability proof on a
given class of inputs may proceed by combining several. The
analysis of the Skolem Problem at order~$3$ and order~$4$, for
example, combines Archimedean separation (via Baker) with $p$-adic
separation (via $p$-adic Baker).

Could other kinds of certificates help? For the simple LRS of
order~$10$ in Section~\ref{ch3:sec:examples:order10}, we know that
only finitely many terms can be negative, but we have no effective
bound on how far out to look for one. We can also prove that no
semialgebraic invariant certifies positivity.

\section{The Skolem Problem: Unconditional Results}
\label{ch3:sec:skolem}

As stated previously, the Skolem Problem asks whether a given LRS has a zero at a
natural-number index. We begin with its history and equivalent
formulations, then turn to the known unconditional decidability and
complexity results.

\subsection{Statement, History, and Basic Equivalences}
\label{ch3:sec:skolem:statement}

\paragraph{Equivalent formulations.} 
The Skolem Problem has the following equivalent formulations.\index{Skolem Problem!equivalent formulations}
\begin{enumerate}
\item \emph{The recurrence form.} Given a rational LRS $\bm{u}$
specified by its recurrence coefficients
$a_0, \ldots, a_{d-1} \in \mathbb{Q}$ and initial values
$u_0, \ldots, u_{d-1} \in \mathbb{Q}$, decide whether there exists
$n \in \mathbb{N}$ with $u_n = 0$.
\item \emph{The matrix form.} Given a square rational matrix
$A \in \mathbb{Q}^{d \times d}$ and rational vectors
$\bm{\alpha}, \bm{\beta} \in \mathbb{Q}^d$, decide whether there
exists $n \in \mathbb{N}$ with $\bm{\alpha}^\top A^n \bm{\beta} = 0$.
\item \emph{The hyperplane form.} Given a square rational matrix
$A$, a rational vector $\bm{\beta}$, and a rational hyperplane
$H \subseteq \mathbb{Q}^d$, decide whether there exists
$n \in \mathbb{N}$ with $A^n \bm{\beta} \in H$.
\item \emph{The exponential-polynomial form.} Given distinct non-zero
  algebraic numbers $\lambda_1, \ldots, \lambda_m$ and polynomials
  $Q_1(x), \ldots, Q_m(x)$, where $Q_j(x)$ has coefficients in
  $\mathbb{Q}(\lambda_j)$, decide whether there exists $n \in \mathbb{N}$ with
  $\sum_j Q_j(n) \lambda_j^{\,n} = 0$.
\end{enumerate}
Section~\ref{ch3:sec:lrs} explains how to pass between the
recurrence and matrix forms, checking a finite initial segment
separately if $A$ is singular. For $\bm\alpha\ne0$, forms 2 and 3 say the same thing
when the hyperplane has equation $\bm\alpha^\top\bm x=0$.
If $\bm\alpha=0$ the answer is always yes. For a hyperplane $\bm\alpha^\top\bm x=b$, append a coordinate
that stays equal to $1$ and subtract $b$ times this coordinate.
These changes take polynomial time.

Form 4 needs a little care. The closed form of a rational LRS
is an instance of 4, but an arbitrary input to 4 need not
give rational values. For example, take $u_n=(\sqrt{2})^n$.
The next proposition gives an effective reduction for such
inputs. Its order bound can be exponential in the field degree.

\paragraph{From algebraic to integer LRS\@.} The Skolem Problem is
also robust with respect to the field of definition. Zeros are
preserved under scaling, so the rational and integer versions of
the problem coincide (Section~\ref{ch3:sec:intro}); more
substantially, the algebraic case reduces to the integer one as
well~\cite{LucaOuaknineWorrell-2022b}.

\begin{proposition}
\label{ch3:prop:algebraic-skolem}\index{Skolem Problem!algebraic sequences}
Let $\bm{v}$ be an LRS of order $d$ over $\overline{\mathbb{Q}}$,
defined over a number field $K$ of degree $D$. One can effectively
construct an integer LRS $\bm{u}$ of order at most $d^{\,D}$ with
exactly the same zero set as $\bm{v}$; moreover, if $\bm{v}$ is
simple, then so is $\bm{u}$. Consequently, the Skolem Problem for
algebraic LRS is many-one reducible to the Skolem Problem for
integer LRS, and likewise the Skolem Problem for simple algebraic
LRS to the Skolem Problem for simple integer LRS\@.
\end{proposition}

For example, if $v_n=a_n+b_n\sqrt{2}$ with $a_n,b_n\in\mathbb Q$,
multiply it by its conjugate $a_n-b_n\sqrt{2}$. The product
$a_n^2-2b_n^2$ is rational and vanishes precisely when $v_n=0$.

For a general number field $K$ the corresponding product is the
\emph{field norm}\index{field norm} $N_K(v_n)=\prod_\sigma \sigma(v_n)$, taken over
all $D$ embeddings $\sigma:K\to\mathbb C$. Again, the product is
rational, and every embedding sends non-zero elements to non-zero
elements. Applying $\sigma$ to the recurrence gives another LRS
of order~$d$, simple whenever $\bm v$ is. The product thus has
order at most $d^D$ by Section~\ref{ch3:sec:lrs:closure}. We
finally clear denominators as in Section~\ref{ch3:sec:intro}.

A further equivalence, of independent interest, links the Skolem
Problem to $\mathbb{Z}$-weighted
automata~\cite{BerstelReutenauer-2010,Schutzenberger-1961}. A
$\mathbb{Z}$-weighted automaton\index{weighted automaton} is a finite automaton with an
integer weight on each transition and integer initial and final
weights for each state. A path contributes the product of its
transition weights, multiplied by the initial weight of its
first state and the final weight of its last state. To obtain
the weight of a word, add the contributions of all paths
labeled by that word. A classical theorem of M.~P.~Sch{\"u}tzenberger characterizes
the functions $w\mapsto\mathrm{weight}(w)$ obtained in this
way as the \emph{rational formal series}\index{rational formal series} over $\mathbb Z$.
With just one letter $a$, we can see the connection with
recurrences directly. Let $A_{ij}$ be the sum of the weights
of all transitions from state $i$ to state $j$.

To obtain $(A^n)_{ij}$, multiply the transition weights
along each path of length $n$ from $i$ to $j$ and add the products.
If $\bm\alpha$ and $\bm\beta$ are the initial and final
weight vectors, the weight of $a^n$ is
$\bm\alpha^\top A^n\bm\beta$. Conversely, an integer
matrix gives the transition weights of such an automaton, with
initial and final weights supplied by the two vectors. Thus the
Skolem Problem is equivalent to asking whether any word has
weight zero.

Restricting the search to a finite interval gives the Bounded
Skolem Problem.

\begin{problem}[The Bounded Skolem Problem]
\label{ch3:prob:bounded-skolem}
\index{Bounded Skolem Problem}
Given an LRS $\bm{u}$ and a positive integer $N$ (encoded in
binary), does there exist $n \in \{0, 1, \ldots, N\}$ such that
$u_n = 0$?
\end{problem}

The Bounded Skolem Problem is of course decidable, 
since the search space is
finite. However, as $N$ is encoded in binary, an exhaustive
term-by-term examination would require exponential time. We shall return
to these matters when we discuss recent complexity results in Section~\ref{ch3:sec:skolem:complexity}.

\paragraph{Hardness.} On the lower-bound side, the Skolem Problem
is known to be $\NP$-hard\index{Skolem Problem!NP-hardness@$\NP$-hardness}, by a reduction due to V.~D.~Blondel and
N.~Portier~\cite{BlondelPortier-2002} from
non-universality for unary NFAs, which is
$\NP$-complete~\cite{StockmeyerMeyer-1973}. Let $A$ be the $0$-$1$ adjacency matrix of a unary NFA (over
the singleton alphabet $\{a\}$, say), and let
$\bm{\alpha}$ and $\bm{\beta}$ be the vectors of
initial and accepting states, respectively. For any $n \in
\mathbb{N}$, the expression
$\bm{\alpha}^\top A^n \bm{\beta}$ counts the number of accepting paths
of length $n$ from an initial state to an accepting state, and the
word $a^n$ is accepted by the NFA precisely if this number is strictly
positive. Thus the NFA fails to be universal if and only if there is
some $n$ for which $\bm{\alpha}^\top A^n \bm{\beta} = 0$. 

A unary automaton with $d$ states has at most $2^d$
possible sets of states reachable after reading a word. Once
a set repeats, so does the pattern of acceptance and rejection.
Hence, if any word is rejected, some word of length less than
$2^d$ is rejected. Writing this bound in binary takes only
$d+1$ bits. The reduction therefore proves $\NP$-hardness for
Bounded Skolem as well. No hardness
result stronger than $\NP$-hardness is currently known for the
Skolem Problem.

Alternative proofs of $\NP$-hardness can be found
in~\cite{AkshayBalajiVyas-2017,AkshayBalajiMurhekarVarmaVyas-2020};
in particular, \cite{AkshayBalajiVyas-2017} establishes
$\NP$-completeness for the Skolem Problem in which all characteristic
roots are complex roots of unity.

\paragraph{Skolem's 1934 paper.} The Skolem Problem traces back
to a 1934 paper of T.~Skolem~\cite{Skolem-1934}, in which
he showed that any non-zero non-degenerate integer LRS has only finitely
many zeros, by introducing what is now known as the
\emph{$p$-adic method}. Skolem himself did not pose the problem of
\emph{computing} the zeros, but the question is implicit in his
work; it was first stated explicitly in print, to the best of our
knowledge, by several authors in the mid-to-late 1970s, such as
M.~Mignotte~\cite{Mignotte-1977}, A.~Salomaa, and M.~Soittola~\cite{LindenmayerRozenberg-1976,SalomaaSoittola-1978},
and has been a celebrated open problem ever since. (The name of
C.~Pisot is occasionally associated with the Skolem Problem, but despite
our best efforts we have been unable to find reliable sources in the
literature concretely linking Pisot to the study of the Skolem Problem.)

\subsection{The Skolem--Mahler--Lech Theorem and Skolem's \texorpdfstring{$p$}{p}-adic Method}
\label{ch3:sec:skolem:sml}

Recall the Skolem--Mahler--Lech Theorem\index{Skolem--Mahler--Lech Theorem!proof}\index{Skolem's p-adic method@Skolem's $p$-adic method}
(Theorem~\ref{ch3:thm:sml}): the zero set of an LRS over a field of
characteristic~$0$ is a union of finitely many full arithmetic
progressions together with a finite set.
We now sketch
Skolem's original argument, pertaining to integer LRS\@.

\begin{proof}
  Let $\bm{u}$ be an integer LRS\@.
  Write $\bm{u}$ in matrix form $u_n = \bm{e}_1^\top A^n \bm{v}_0$,
  where $A$ is the companion matrix of $\bm{u}$ and
  $\bm{v}_0 \in \mathbb{Z}^d$ is the vector of initial terms.
  Then $\det(A) = \pm a_0$ is non-zero.
  
  Choose an odd prime $p$ not dividing $\det(A)$. Modulo $p$,
  the powers of $A$ can take only finitely many values, so
  $A^i\equiv A^j\pmod p$ for some $i<j$. Since $A$ is invertible
  modulo $p$, we can cancel $A^i$. Thus for $L=j-i$ we have
  $A^L=I+pB$ for some integer matrix $B\in\mathbb Z^{d\times d}$.
  Then, for $r\in \{0,\ldots,L-1\}$ we have
\begin{eqnarray*}
  u_{Ln+r} &=& \bm{e}_1^\top A^{Ln+r} \bm{v}_0 \\
  &=& \bm{e}_1^\top A^r(A^L)^n \bm{v}_0 \\
    &=& \bm{e}_1^\top  A^r (I+pB)^n \bm{v}_0 \\
       &=& \sum_{k=0}^n \binom{n}{k} p^k \bm{e}_1^\top  A^r B^k \bm{v}_0.
\end{eqnarray*}

We would like to replace $n$ by a $p$-adic variable $x$.
The upper limit of summation seems to get in the way. But since $\binom{n}{k}=0$ for $k>n$, we can
first extend the sum to infinity. Write
$c_{r,k}=p^k\bm e_1^\top A^rB^k\bm v_0$ and put
\[
  f_r(x)=\sum_{k=0}^\infty c_{r,k}\binom{x}{k}.
\]
The factor $p^k$ gives $v_p(c_{r,k})\geq k$. Since $p$ is odd,
this is enough for the Mahler series to define an analytic
function on $\mathbb Z_p$ (Section~\ref{ch3:sec:prelim:padic}).
Since $f_r(n)=u_{Ln+r}$ for all $n \in \mathbb N$, the function
$f_r$ extends this subsequence to $p$-adic inputs. We call it a
\emph{$p$-adic interpolant}\index{p-adic interpolant@$p$-adic interpolant}
of the subsequence.
If $f_r$ is identically zero, this accounts for one of the full
arithmetic progressions of zeros. Otherwise,
by Strassmann's
Theorem~(Theorem~\ref{ch3:thm:strassmann}), we have that
$f_r$ has finitely many zeros on $\mathbb Z_p$.
Hence  the zero set of our original LRS $\bm{u}$
consists of finitely many full arithmetic progressions together with a
finite set, as required.
\end{proof}

\paragraph{Effectivity, and its absence.} Strassmann's
Theorem gives a computable bound on the number of zeros of each\index{Strassmann's Theorem}
non-zero $f_r$ in $\mathbb Z_p$. Suppose, for instance, that the
bound is one. How far along the subsequence should we search
before concluding that no term vanishes? The bound gives us no
stopping rule. Even if we know that a $p$-adic zero exists, we
still have to decide whether it belongs to $\mathbb Z$ or, for the one-sided sequence, to $\mathbb N$.
In Section~\ref{ch3:sec:skolem:lowdegree} we shall see how
Baker's Theorem helps at low orders. First we shall explore what
Skolem's method can tell us if we already know one of the zeros.

\paragraph{Effective bounds on the number of zeros.} While effective
bounds on the \emph{magnitude} of the zeros of a non-degenerate LRS
remain elusive, effective bounds on their \emph{number} have\index{zero set!number of zeros}
been known for some time. We have already mentioned
Theorem~\ref{ch3:thm:zerocount}, which gives a bound doubly
exponential in $d$, due ultimately to
F.~Amoroso and E.~Viada~\cite{AmorosoViada-2011}.  Through the notion of
Universal Skolem Sets (Section~\ref{ch3:sec:skolem:univ}), we shall
see how bounds on the number of zeros can be transformed into bounds
on their magnitude under certain arithmetic assumptions.

\paragraph{The role of characteristic~$0$.} The restriction to
characteristic~$0$ in the Skolem--Mahler--Lech Theorem is essential:
in characteristic~$p$, the zero set of an LRS need not be a union of
a finite set and finitely many arithmetic progressions, as the
example following Theorem~\ref{ch3:thm:sml} shows. The structure of
zero sets in positive characteristic is nonetheless well understood,
and the Skolem Problem is decidable in that setting, thanks to an
effective structure theorem of
H.~Derksen~\cite{Derksen-2007}; see Section~\ref{ch3:sec:related}.

\subsection{\texorpdfstring{$p$}{p}-adic Leapfrogging}
\label{ch3:sec:skolem:leapfrogging}
\index{p-adic leapfrogging@$p$-adic leapfrogging}\index{leapfrogging|see{$p$-adic leapfrogging}}

How much can we learn from \emph{one} zero of an LRS\@? Suppose we
have found that $u_a=0$. We would like to compute a step $M\geq 1$
such that $a$ is the only zero in its residue class modulo~$M$.
We could then skip this entire class when looking for further zeros.
This is the idea behind \emph{leapfrogging}~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022,Nieuwveld-2025}.
We shall see that we can sometimes use the very same idea to prove
that an LRS has \emph{no} zeros.

\paragraph{Isolating a zero.} Recall the interpolants $f_r$ of the
preceding subsection, with $f_r(k)=u_{Lk+r}$. Suppose we know a
zero $q\in\mathbb Z_p$ of one of them, say $f_r$, with $f_r$ not
identically zero. How small a disc around $q$ will exclude all
other zeros?

\begin{lemma}
\label{ch3:lem:leapfrogging}\index{p-adic zero@$p$-adic zero!isolation}
Suppose that
\[
  f(q+y)=a_m y^m+a_{m+1}y^{m+1}+\cdots
\]
converges for $y\in\mathbb Z_p$, with $m\geq 1$, $a_m\ne 0$, and
all $a_j\in\mathbb Z_p$. Put $\nu=v_p(a_m)$. Then
\[
  v_p(f(x))=\nu+m\,v_p(x-q)
  \qquad\text{whenever }v_p(x-q)>\nu.
\]
\end{lemma}

\begin{proof}
Put $y=x-q$. For $y\ne 0$ and $j>m$ we have
\[
  v_p(a_jy^j)\geq jv_p(y)>\nu+m\,v_p(y)=v_p(a_my^m).
\]
Thus the first term determines the valuation of the sum.
The case $y=0$ is immediate.
\end{proof}

The integrality assumption holds for the interpolants in
Section~\ref{ch3:sec:skolem:sml}. Indeed, the denominator $k!$ in
$\binom{x}{k}$ is offset by the factor $p^k$, since
$v_p(k!)\leq k$. Translating by $q\in\mathbb Z_p$ preserves integrality. More
generally, given a common lower bound on the valuations of the
coefficients, we can first multiply $f$ by a suitable power of~$p$.

Now write our known zero as $a=Lq+r$, with $0\leq r<L$ and
$q\in\mathbb N$. If $f_r$ is not identically zero, apply the
lemma at $q$ and take $M=Lp^{\nu+1}$. Then
\[
  u_{a+Mt}=f_r(q+p^{\nu+1}t)
\]
can vanish only for $t=0$. The same argument works for bi-infinite
sequences.

The catch is that we have to identify the first non-zero Taylor coefficient.
Seeing that a coefficient is non-zero takes only finite precision.
Proving that all the preceding ones vanish can be much harder.
We return to this point in Section~\ref{ch3:sec:skolem:conditional}.

\paragraph{Leapfrogging from a rational zero.} Suppose now that
$f_r$ is not identically zero but vanishes at some\index{p-adic leapfrogging@$p$-adic leapfrogging!from a rational zero}
$q\in\mathbb Q\cap\mathbb Z_p$ outside $\mathbb N$. We can
still ask for natural numbers $k$ congruent to $q$ modulo
$p^{\nu+1}$. For example, $k\equiv-1/2\pmod5$ means
$2k\equiv-1\pmod5$, or simply $k\equiv2\pmod5$. In general,
the denominator of $q$ in lowest terms is prime to $p$, so
there is exactly one such residue class. Every $k$ in it
differs from $q$. The lemma therefore certifies $u_{Lk+r}\ne0$
throughout that class.

Where might we look for such a $q$? It helps to work in the
original index $a=Lq+r$. Following~\cite{BiluLucaNieuwveldOuaknineWorrell-2025},
write $u_n=\sum_{j=1}^s Q_j(n)\lambda_j^n$ and let $a=c/b$ be in
lowest terms, with $b>0$. We call $a$ a \emph{rational zero}%
\index{rational zero} if $\sum_j Q_j(a)\lambda_j^a=0$ for some
choice of the $b$-th roots $\lambda_j^a$ of $\lambda_j^c$.
If we also allow ourselves to multiply the terms by roots of
unity $\xi_j$, we obtain the notion of a \emph{twisted rational
zero}\index{twisted rational zero}. In other words, we require
\[
  \sum_{j=1}^s Q_j(a)\,\xi_j\lambda_j^a=0.
\]
Even an integer $a$ can be a twisted rational zero without being
a zero of the sequence.

To see where the twists come from, choose $L$ so that
$|\lambda_j^L-1|_p<p^{-1/(p-1)}$ for each $j$. This is possible
when the roots are $p$-adic units, by taking a common power that
is $1$ modulo the maximal ideal and then raising it to a sufficiently
large power of~$p$. We can now interpolate each exponential using
$(\lambda_j^L)^x=\exp_p(x\log_p\lambda_j^L)$. The value used for $\lambda_j^a$ on
the progression $Lk+r$ is then
$t_j=\lambda_j^r(\lambda_j^L)^q$. Raise this expression to the power $bL$. The point of
choosing $bL$ is that $bLq=c-br$ is an integer. By the addition law for $\exp_p$, raising
$\exp_p(q\log_p\lambda_j^L)$ to this power multiplies the
argument by $bL$. We are back to ordinary integer powers, so
\[
  t_j^{bL}
  =\lambda_j^{rbL}(\lambda_j^L)^{bLq}
  =\lambda_j^{rbL}(\lambda_j^L)^{c-br}
  =\lambda_j^{cL}.
\]
Thus if $w$ is any chosen $b$-th root of $\lambda_j^c$,
then $(t_j/w)^{bL}=1$. This quotient is precisely the twist. In particular,
$f_r(q)=0$ makes $a$ a twisted rational zero. Conversely, given a
twisted rational zero $a$, we must check that $q=(a-r)/L$ belongs
to $\mathbb Z_p$ and that the \emph{particular} interpolant $f_r$
we need vanishes there. This is an exact test. Each $t_j$ belongs
to a finite list of algebraic numbers, the roots of
$X^{bL}-\lambda_j^{cL}$. We can identify the right one by
$p$-adic approximation and then test the sum for equality to zero
using exact arithmetic in a number field.

\paragraph{An example.} Consider the order-$4$ integer LRS\index{p-adic leapfrogging@$p$-adic leapfrogging!examples}
\begin{equation}
  \label{ch3:eq:leapfrogging}
  u_n=(1+4i)^n+(1-4i)^n+n.
\end{equation}
Its first few terms are $2,3,-28,-91,326,2247,-984,\ldots$.
We shall prove that it has no zero, even though it has infinitely
many zeros modulo \emph{every} integer $m\geq 2$.

Since $u_n\equiv 2+n\pmod 4$, we need only consider $n\equiv 2\pmod 4$.
Now $0$ is a twisted rational zero, since changing the sign of the
second exponential at $n=0$ gives $1-1+0=0$. Can we arrange for
this cancellation to occur in an interpolant of the remaining
subsequence?

On this progression we are free to multiply either base by $-1$,
whereas multiplying it by $i$ changes the sign of its $n$-th power.
We would like both modified bases to be congruent to $1$ modulo
our chosen prime. Try $p=5$ and take the square root $i$ of $-1$
in $\mathbb Q_5$ with $i\equiv 2\pmod 5$. Put
\[
  A=-(1+4i), \qquad B=i(1-4i).
\]
Both $A$ and $B$ are congruent to $1$ modulo~$5$, so
$F(x)=A^x-B^x+x$ is analytic on $\mathbb Z_5$. For
$n\equiv 2\pmod 4$ we have $(-1)^n=1$ and $i^n=-1$, whence
$F(n)=u_n$. Moreover, for $C\in 1+5\mathbb Z_5$ the binomial series gives
\[
  C^x-1=x\sum_{j\geq 1}\frac{(C-1)^j}{j}
                    \binom{x-1}{j-1}\in 5x\mathbb Z_5
  \qquad(x\in\mathbb Z_5),
\]
since the binomial coefficients are $5$-adic integers and
$v_5((C-1)^j/j)\geq j-v_5(j)\geq 1$.
Applying this to $A$ and $B$ gives $A^x=1+5xa$ and
$B^x=1+5xb$ for some $a,b\in\mathbb Z_5$ depending on $x$.
Thus
\[
  F(x)=x\bigl(1+5(a-b)\bigr).
\]
The factor in parentheses is congruent to $1$ modulo~$5$, so
it is a $5$-adic unit.
In particular,
\[
  v_5(u_n)=v_5(n)\qquad\text{for }n\equiv 2\pmod 4.
\]
This settles the matter, since $0$ does not belong to this residue
class. In the notation above, $f_2(x)=F(4x+2)$ has just one
$5$-adic zero, $q=-1/2$. It corresponds to the original index
$4q+2=0$, even though $u_0=2$.

\paragraph{Why no modulus works.} Write $s_n=u_n-n$\index{modular invariant!failure}. We shall
choose $n$ one digit at a time so that $n\equiv -s_n\pmod m$.
The key is that each digit of $s_n$ will already be determined
when we come to choose the corresponding digit of~$n$.

Put $d_2=1$ and $d_p=p^2-1$ for odd primes $p$. We claim that
\[
  s_{n+d_p p^{e-1}}\equiv s_n\pmod{p^e}
  \qquad(e\geq 1,\ n\geq p^{e-1}).
\]
Indeed, for $z=1\pm4i$ we have $z^{1+d_p}\equiv z\pmod p$.
This is immediate for $p=2$. For odd $p$, applying the binomial
theorem twice gives $(1\pm4i)^{p^2}\equiv1\pm4i^{p^2}=1\pm4i\pmod p$.
Raising both sides of a congruence modulo $p^j$ to the $p$-th power
gives a congruence modulo $p^{j+1}$ for $j\geq1$. Thus
\[
  z^{(1+d_p)p^{e-1}}\equiv z^{p^{e-1}}\pmod{p^e}.
\]
Multiply by $z^{n-p^{e-1}}$ and add the two congruences. This proves
the claim. We never divided by $z$, so the argument works even
for $p=17$, the prime dividing its norm.

To make sure we know $n$ modulo $d_p$ by the time we come to
$p$, we enlarge the modulus. Let $P$ be the largest prime divisor
of $m$ and put
$M=m\prod_{p\leq P}d_p$, the product being over primes. Every
prime factor of $d_p$ is smaller than $p$, since for odd $p$ both
$p-1$ and $(p+1)/2$ are smaller than $p$. Thus $M$ has no prime
factor greater than~$P$.

Take the prime divisors $p$ of $M$ in increasing order, and for
each $p$ take $e=1,\ldots,v_p(M)$ in turn. At step $e$ we already
know $n$ modulo $d_p$ and modulo $p^{e-1}$, hence modulo their
product. By the claim, this fixes $s_n\bmod p^e$ for all
sufficiently large representatives. We can therefore prescribe
$n\equiv -s_n\pmod{p^e}$, consistently with the previous $e-1$
digits. By the Chinese Remainder Theorem, every sufficiently large
$n$ in the resulting class modulo $M$ satisfies
$u_n\equiv 0\pmod M$, and hence $u_n\equiv 0\pmod m$.

For example, take $m=9$. Then $d_3=8$ and $M=72$. We first
solve modulo~$8$. Since $(1\pm4i)^n\equiv1\pm4ni\pmod8$, we have $s_n\equiv2\pmod8$. This forces
$n\equiv6\pmod8$. Now $s_6=-990$ is divisible by $9$, so the claim with $p=3$
and $e=1$ gives $n\equiv0\pmod3$. Combining these conditions
gives $n\equiv6\pmod{24}$. We can use $s_6$ again, this time
with $e=2$, to obtain $n\equiv0\pmod9$. Thus every
$n\equiv54\pmod{72}$ works.

\paragraph{How much have we certified?} In our example a single
leap settled the only residue class left by the modular test. In
general a leap may leave infinitely many indices unaccounted for.
If, however, we can list \emph{all} the zeros in $\mathbb Z_p$ of
each remaining interpolant $f_r$ and they are all rational, we
are done. We simply retain the pairs $(r,q)$ with $q\in\mathbb N$
and report the indices $Lq+r$.

Each successful step is unconditional and requires no simplicity
assumption. For an application outside the MSTV class of the
next subsection, see J.~Nieuwveld's
thesis~\cite[Example~2.7.5]{Nieuwveld-2025}.

\subsection{Decidability at Low Orders and the MSTV Class}
\label{ch3:sec:skolem:lowdegree}

We now turn to the unconditional decidability results for the
Skolem Problem. Despite very recent progress, the picture remains
rather limited: decidability is known for all LRS of order at most~$4$, and for
some specific classes of higher-order LRS\@.

\paragraph{Easy cases.} For LRS of order~$0$ or $1$,
sequences are of the form $u_n = c \lambda^n$ for some constants
$c, \lambda$, and a zero exists if and only if $c = 0$, in which case
the sequence is identically zero. For LRS of order~$2$, the hardest
subcase involves sequences having closed form
$u_n = c_1 \lambda_1^n + c_2\lambda_2^n$, with all constants non-zero
algebraic numbers. In turn, finding $n$ such that $u_n=0$ involves
solving the exponential Diophantine equation
$(\lambda_1/\lambda_2)^n=-c_2/c_1$, an elementary exercise in
algebraic number theory (the procedure can moreover be carried out in
polynomial time)~\cite{ChonevOuaknineWorrell-2016}.

The first substantial results appear at orders $3$ and~$4$, and were
established in the mid-1980s by M.~Mignotte, T.~N.~Shorey, and
R.~Tijdeman~\cite{MignotteShoreyTijdeman-1984} and independently by
N.~K.~Vereshchagin~\cite{Vereshchagin-1985}. Their methods apply to a class defined by the number of dominant
characteristic roots at suitable places. This is now called the
\emph{MSTV class}~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022},
after the four authors. We follow Y.~Bilu's
exposition~\cite{Bilu-2025}, which contains complete proofs.

\paragraph{The MSTV class.} Let $\bm u$ be non-degenerate and let $K$ be a
number field containing its distinct characteristic roots
$\lambda_1,\ldots,\lambda_m$. We can change which roots are dominant simply by changing
how we measure their size. For instance, of the two numbers
$2$ and $3$, the larger in the usual absolute value is $3$,
whereas $|2|_3=1>|3|_3=1/3$. Recall from
Section~\ref{ch3:sec:prelim:numfields} that a place $v$ of $K$
gives us such a choice of absolute value $|\cdot|_v$, via an
embedding into $\mathbb C$ or a non-zero prime ideal of $\mathcal O_K$. We say
that $\lambda_j$ is
\emph{$v$-dominant}\index{v-dominant@$v$-dominant characteristic root}\index{characteristic root!dominance at a place}
if $|\lambda_j|_v=\max_i|\lambda_i|_v$.

\begin{definition}
\label{ch3:def:mstv}
\index{MSTV class}
Let $\bm{u}$ be a non-degenerate LRS over $\overline{\mathbb{Q}}$
whose characteristic roots lie in the number field $K$. We say that
$\bm{u}$ belongs to the \emph{MSTV class} if at least one of the
following two conditions holds:
\begin{enumerate}
\item there exists an Archimedean place $v$ of $K$ such that
$\bm{u}$ has at most three $v$-dominant characteristic roots;
\item there exists a non-Archimedean place $v$ of $K$ such that
$\bm{u}$ has at most two $v$-dominant characteristic roots.
\end{enumerate}
\end{definition}

Since absolute values extend and restrict along field extensions in a
manner that preserves the induced ordering of the $|\lambda_j|_v$,
membership in the MSTV class does not depend on the choice of the
number field~$K$. Moreover, when the characteristic polynomial has
rational coefficients---in particular, for LRS over
$\mathbb{Q}$---every embedding of $K$ into $\mathbb{C}$ permutes
the characteristic roots, and the first condition then simply asks
that at most three of the roots be dominant in modulus, in the
sense of Section~\ref{ch3:sec:lrs:expoly}. 

\begin{theorem}[MSTV Theorem]
\label{ch3:thm:mstv}
\index{MSTV Theorem}
Let $\bm{u}$ be a non-degenerate LRS in the MSTV class. Then one can
effectively compute all zeros of $\bm{u}$. In particular, the Skolem
Problem is decidable on the MSTV class.
\end{theorem}

Two remarks are in order. First, the proof gives an effective bound on the magnitude of every zero,
so the full zero set can be computed by finite search. Second, the MSTV
class contains LRS of arbitrarily high order: what matters is the
number of dominant roots at a suitable place, rather than the total
number of roots.

\paragraph{The role of Baker's Theorem.} Let us sketch how the two\index{Baker's Theorem!MSTV Theorem}
versions of Baker's Theorem from
Section~\ref{ch3:sec:prelim:baker} combine to prove
Theorem~\ref{ch3:thm:mstv}.
Choose $K$ large enough to contain both the characteristic
roots and the coefficients of the polynomials $Q_j$ in the closed form.
Fix a place $v$ as in
Definition~\ref{ch3:def:mstv}, and renumber the characteristic roots
so that $|\lambda_1|_v \geq |\lambda_2|_v \geq \cdots \geq
|\lambda_m|_v$. The $v$-dominant roots are then
$\lambda_1, \ldots, \lambda_k$, where $k \leq 3$ if $v$ is
Archimedean, and $k \leq 2$ if $v$ is non-Archimedean. Splitting the exponential-polynomial
representation of $\bm{u}$ accordingly, write
\[
u_n \;=\; A(n) + B(n), \qquad
A(n) := \sum_{j=1}^{k} Q_j(n)\, \lambda_j^{\,n}, \qquad
B(n) := \sum_{j=k+1}^{m} Q_j(n)\, \lambda_j^{\,n}.
\]

We check $n=0$ and $n=1$ directly, along with the finitely many
indices at which some $Q_j(n)$ vanishes. We can find all these
indices by solving polynomial equations.
Could the smaller roots cancel the contribution of the
dominant ones? If $k=m$ there is no tail. Otherwise, for
$n\geq2$,
\[
  \frac{|B(n)|_v}{|\lambda_1|_v^n}
  \leq C_1 n^D
  \left(\frac{|\lambda_{k+1}|_v}{|\lambda_1|_v}\right)^n
\]
for computable $C_1,D$. The ratio in parentheses is strictly
less than one. The danger is that the dominant terms might
almost cancel \emph{one another}, leaving a sum just as small
as the tail. To rule this out we seek a bound of the form
\begin{equation}
\label{ch3:eq:mstv-lower}
|A(n)|_v \;\geq\; |\lambda_1|_v^{\,n}\; e^{-C\, (\log n)^2}
\end{equation}
whenever $n$ is sufficiently large and $A(n)\ne0$. Indeed,
the factor $e^{-C(\log n)^2}$ tends to zero more slowly than
any exponential $\theta^n$ with $0<\theta<1$. So we can
compute a threshold beyond which $|A(n)|_v>|B(n)|_v$ whenever
$A(n)\ne0$. We must also bound the indices at which $A(n)=0$
exactly. Once we have both bounds, a finite search suffices. 

When $k = 1$, the quantity $|A(n)|_v = |Q_1(n)|_v\, |\lambda_1|_v^{\,n}$
is bounded below directly: the height of the algebraic number
$Q_1(n)$ grows only logarithmically in $n$, and Liouville's
inequality (Section~\ref{ch3:sec:prelim:numfields})
yields $|Q_1(n)|_v \geq e^{-C \log n}$
whenever $Q_1(n) \neq 0$.

When $k = 2$, factoring out the first term gives
\[
|A(n)|_v \;=\; |Q_1(n)|_v\, |\lambda_1|_v^{\,n}\,
\bigl| \alpha_n \lambda^n - 1 \bigr|_v,
\qquad \text{where } \alpha_n := -\frac{Q_2(n)}{Q_1(n)}, \quad
\lambda := \frac{\lambda_2}{\lambda_1}.
\]
First set aside the indices for which $\alpha_n\lambda^n=1$.
Taking heights gives $n h(\lambda)=h(\alpha_n)=O(\log n)$.
Non-degeneracy ensures that $\lambda$ is not a root of unity, so
$h(\lambda)>0$ is an effectively computable constant. These indices
are therefore effectively bounded and can be checked directly.
At every remaining index, Baker's Theorem bounds the non-zero factor:
$|\alpha_n\lambda^n-1|_v\geq e^{-C(h(\alpha_n)+1)\log n}$.
At an Archimedean place, this follows from
Theorem~\ref{ch3:thm:baker}. At a non-Archimedean place,
$|\lambda|_v=1$: if $|\alpha_n|_v\neq1$, the ultrametric inequality
already gives $|\alpha_n\lambda^n-1|_v\geq1$; otherwise,
Theorem~\ref{ch3:thm:baker-padic} applies.
Since $h(\alpha_n)=O(\log n)$, this gives
\eqref{ch3:eq:mstv-lower}.

When $k = 3$---so that $v$ is Archimedean---we may regard $K$ as a
subfield of $\mathbb{C}$ and drop the subscript $v$. Two new issues arise.
For large $n$ none of the $Q_i(n)$ vanishes. First suppose $A(n)=0$. Divide by $Q_3(n)\lambda_3^n$ to get
\[
  1+\frac{Q_1(n)}{Q_3(n)}
  \left(\frac{\lambda_1}{\lambda_3}\right)^n
  =-\frac{Q_2(n)}{Q_3(n)}
  \left(\frac{\lambda_2}{\lambda_3}\right)^n.
\]
At our chosen place the three roots are equally large. Change
to a place $w$ at which $|\lambda_2/\lambda_3|_w<1$. Such a
place exists by Kronecker's theorem applied to
$\lambda_3/\lambda_2$ and can be found effectively. At $w$ the
right-hand side is exponentially small. If
$|\lambda_1/\lambda_3|_w\ne1$, the second term on the left
either tends to zero or grows without bound in absolute value,
since the polynomial ratios and their reciprocals grow at most
polynomially. In either case cancellation is impossible for
large $n$. If $|\lambda_1/\lambda_3|_w=1$, the two-term
argument gives a lower bound of $e^{-C(\log n)^2}$ on the
absolute value of the left-hand side, which we know is non-zero.
For large enough $n$ this exceeds the upper bound on the right.

It remains to bound $|A(n)|$ from below when $A(n)\ne0$. Return to the
original Archimedean place and write
\[
A(n) \;=\; Q_1(n)\, \lambda_1^{\,n}\, \bigl( z_1(n) - z_0(n) \bigr),
\qquad
z_0(n) := -\frac{Q_2(n)}{Q_1(n)} \left( \frac{\lambda_2}{\lambda_1}
\right)^{\!n}, \quad
z_1(n) := 1 + \frac{Q_3(n)}{Q_1(n)} \left( \frac{\lambda_3}{\lambda_1}
\right)^{\!n},
\]
and observe that, since the root ratios have modulus one,
$z_0(n)$ lies on a
circle centered at $0$ of radius $|Q_2(n)/Q_1(n)|$, and
$z_1(n)$ on a circle centered at $1$ of radius $|Q_3(n)/Q_1(n)|$.
For disjoint circles, the gap between them gives a lower
bound on the distance between our two points.

For two fixed intersecting circles the only way to bring
the two points arbitrarily close is to bring both close to
the same intersection point $\varsigma$. This is useful
because the intersection points can be calculated from the
radii alone. Estimating $|z_i(n)-\varsigma|$ thus takes us
back to the two-term case, after taking out a known factor.
If one point already equals $\varsigma$, the other cannot,
since $A(n)\ne0$. Here the radii vary with $n$. We need an estimate
that still works when the circles nearly touch. For this
step see~\cite{Bilu-2025}.
The geometric idea goes back to F.~Beukers and
R.~Tijdeman~\cite{BeukersTijdeman-1984}.

\paragraph{Low orders and the MSTV class.}
A non-degenerate LRS with at most
three distinct characteristic roots trivially belongs to the MSTV
class. The Skolem Problem is
therefore decidable for non-degenerate LRS of order at most~$3$ over
the algebraic numbers---and hence, via the effective decomposition of
Proposition~\ref{ch3:prop:nondeg-decomp}, for arbitrary algebraic LRS
of order at most~$3$.

Four distinct characteristic roots require a further argument:
an LRS may have four dominant roots at every Archimedean place,
ruling out the first condition of Definition~\ref{ch3:def:mstv},
so that one must go looking for a suitable non-Archimedean
place. This analysis was carried out for
\emph{real-valued} algebraic LRS of order at most~$4$ in the original
works of the mid-1980s; the general complex-algebraic case was
settled only recently~\cite{Bacik-2025}, by means of the following
lemma.

\begin{lemma}
\label{ch3:lem:bacik}
Every non-degenerate LRS over $\overline{\mathbb{Q}}$ with four
distinct characteristic roots---in particular, every non-degenerate
simple algebraic LRS of order~$4$---belongs to the MSTV class.
Concretely, if $\lambda_1, \lambda_2, \lambda_3, \lambda_4 \in
K^\times$ are such that no quotient $\lambda_i/\lambda_j$ (for
$i \neq j$) is a root of unity, then there exists a place $v$ of $K$
such that, after renumbering, either
\[
|\lambda_1|_v \,\geq\, |\lambda_2|_v \,\geq\, |\lambda_3|_v \,\geq\,
|\lambda_4|_v \quad \text{with} \quad |\lambda_1|_v > |\lambda_3|_v,
\]
or
\[
|\lambda_1|_v \,=\, |\lambda_2|_v \,=\, |\lambda_3|_v \,>\,
|\lambda_4|_v \quad \text{with $v$ Archimedean}.
\]
\end{lemma}

\begin{proof}[Sketch]
Suppose, for a contradiction, that no such place exists. Then at
every Archimedean place all four absolute values
$|\lambda_i|_v$ coincide, while at every non-Archimedean place
three of them coincide and the fourth is no larger. Regard $K$ as a
subfield of $\mathbb{C}$, enlarged so as to be closed under complex
conjugation. The Archimedean condition at the distinguished embedding
then reads
\[
\lambda_1 \overline{\lambda_1} \;=\; \lambda_2 \overline{\lambda_2}
\;=\; \lambda_3 \overline{\lambda_3} \;=\; \lambda_4
\overline{\lambda_4}.
\]
Now let $v$ be any non-Archimedean place, and let $\bar{v}$ denote its
conjugate place, defined by $|x|_{\bar{v}} := |\overline{x}|_v$. The
displayed equation gives
$|\lambda_i|_v \, |\lambda_i|_{\bar{v}} =
|\lambda_j|_v \, |\lambda_j|_{\bar{v}}$ for all $i, j$. Suppose one absolute value at $v$ were smaller
than the other three. Since the products are all equal, that
same root would have strictly \emph{larger} absolute value
than the other three at $\bar v$. This is impossible, as at
least three roots must tie for the largest absolute value at
$\bar v$. Thus all four absolute values agree at $v$. Hence $|\lambda_i/\lambda_j|_v = 1$ for every place $v$ of
$K$, so that each quotient $\lambda_i/\lambda_j$ has height zero and
is therefore a root of unity, by Kronecker's theorem
(Section~\ref{ch3:sec:prelim:numfields})---contradicting the
hypothesis.
\end{proof}

Combining Lemma~\ref{ch3:lem:bacik} with the MSTV Theorem yields the
current unconditional state of the art.

\begin{theorem}[Mignotte--Shorey--Tijdeman, Vereshchagin, Bacik]
\label{ch3:thm:bacik-order4}\index{Skolem Problem!low orders}
The Skolem Problem is decidable for LRS of order at most~$4$ over
the algebraic numbers; moreover, all zeros of such LRS can be
effectively computed.
\end{theorem}

\paragraph{Order 5 and beyond.} At order~$5$\index{Skolem Problem!order 5}, decidability of the
Skolem Problem remains open, and the analogue of
Lemma~\ref{ch3:lem:bacik} for five numbers fails: a non-degenerate
LRS of order~$5$ may have four dominant characteristic roots at every
Archimedean place and three or more at every non-Archimedean place,
thereby escaping the MSTV class. For rational LRS, the outstanding
hard configuration at order~$5$ comprises simple LRS whose dominant
roots form two complex-conjugate pairs of equal modulus, together
with one further real root of strictly smaller modulus.
(A non-degenerate
order-$5$ LRS with repeated roots has at most four distinct roots,
and hence lies in the MSTV class; a place-hunting argument in the
style of Lemma~\ref{ch3:lem:bacik} disposes of the configuration in
which all five roots share the same
modulus~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022}.)
We return to the case of two dominant conjugate pairs in
Section~\ref{ch3:sec:positivity:hardness}, where we reduce Skolem
at order~$5$ to Positivity for simple LRS of order~$10$.

As we shall see in Section~\ref{ch3:sec:skolem-conditional}, the
Exponential Local-Global Principle, a widely believed conjecture in
number theory, implies decidability of the Skolem Problem for simple
LRS of order
at most~$7$~\cite[Theorem~2.1.10 and Section~2.4]{Nieuwveld-2025}.
The case of order~$5$ was established earlier
in~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022}.
For
\emph{reversible}\index{reversible linear recurrence sequence}\index{linear recurrence sequence!reversible} LRS---integer LRS whose bi-infinite completion takes only integer
values---decidability at order~$7$ or less is known
unconditionally~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022};
the Positivity Problem for this class is studied
in~\cite{KenisonNieuwveldOuaknineWorrell-2023}.

\subsection{Complexity at Low Orders}
\label{ch3:sec:skolem:complexity}

The preceding proofs tell us how far to search for zeros.
For a non-degenerate LRS of
order at most~$4$, the bound $N$ on the index can be exponential
in the input length. The same holds for non-degenerate LRS of
any fixed order in the MSTV class~\cite{ChonevOuaknineWorrell-2016,BacikOuaknineWorrell-2026}.
There is a big difference between writing $N$ in binary and
examining $N$ terms. We can do the former in polynomial time.
This reduces Skolem to Bounded Skolem
(Problem~\ref{ch3:prob:bounded-skolem}). Can we avoid examining
the terms one by one?

One idea is to guess a zero index $n\leq N$. The guess is short,
but $u_n$ itself may be far too large to write down. We can
still give a short description of the calculation that produces
it. After clearing denominators, use repeated squaring of the
companion matrix to build an arithmetic circuit for $u_n$.
Testing the guess is now an instance of $\mathsf{EqSLP}$
(Section~\ref{ch3:sec:prelim:complexity}), which we can solve
in randomized polynomial time~\cite{Schonhage-1979}.

This puts Bounded Skolem for arbitrary LRS in $\NP^{\RP}$,
as is implicit in earlier work on the Orbit
Problem~\cite{ChonevOuaknineWorrell-2016}. It gives the same
bound for Skolem up to order~$4$. S.~Akshay and coauthors
used an exponential search bound for another
class, allowing arbitrary order but requiring that some positive
power of each characteristic root be real. They also showed
$\NP$-hardness for this class~\cite{AkshayBalajiMurhekarVarmaVyas-2020}.

These upper bounds were recently substantially improved as
follows~\cite{BacikOuaknineWorrell-2026}.

\begin{theorem}
\label{ch3:thm:bow-corp}\index{Bounded Skolem Problem}\index{Skolem Problem!complexity at low orders}
For every fixed $d \in \mathbb{N}$, the Bounded Skolem Problem for
LRS of order at most~$d$ lies in $\co\RP$. Consequently, the Skolem
Problem for LRS of order at most~$4$ lies in $\co\RP$.
\end{theorem}

The same reasoning places the Skolem Problem in $\co\RP$ for LRS of
any fixed order in the MSTV class, as well as for the class of
S.~Akshay et al.\ at any fixed order. Moreover, the corresponding
function problem---computing \emph{all} zeros up to $N$, output as a
finite set together with finitely many arithmetic progressions
truncated at $N$---is
solvable in polynomial time with an oracle for $\mathsf{EqSLP}$\index{EqSLP@$\mathsf{EqSLP}$}, and
hence in randomized polynomial time. In effect,
Theorem~\ref{ch3:thm:bow-corp} shaves a full exponential off the
earlier guess-and-check procedures.

\paragraph{The algorithm.} The search narrows down the possible
zeros by their residues modulo increasing powers of a small prime.
First clear denominators as in Section~\ref{ch3:sec:intro}.
Choose a prime $p\geq d+2$ not dividing $a_0$. Since the product of
the primes below $x$ grows exponentially in $x$, such a prime can be
chosen of magnitude polynomial in the bit-size of $\bm{u}$.
Skolem's construction splits the LRS into polynomially many
subsequences $\langle u_{Ln+r}\rangle_{n=0}^{\infty}$, with
$p$-adic interpolants $f_r$. Inspecting $d$ initial terms detects\index{p-adic interpolant@$p$-adic interpolant!search by residue class}
any identically zero
subsequence. For each such subsequence we report the
indices $Ln+r\leq N$ as a single truncated progression.

For each remaining subsequence, a refinement of Skolem's argument
due to A.~J.~van der Poorten and
H.~P.~Schlickewei~\cite{vanderPoortenSchlickewei-1991b} bounds the
number of zeros of $f_r$ on the closed unit disc in $\mathbb C_p$
by $d-1$. To test a residue class $a\bmod p^j$, substitute $x=a+p^j y$ in $f_r(x)$ and let $y$ run over the
closed unit disc in $\mathbb C_p$. This gives the disc
$|x-a|_p\leq p^{-j}$ containing all the indices in the
class. We keep the class only if the
disc contains a zero. The Weierstrass Preparation Theorem
reduces this to asking whether the polynomial factor of
$f_r(a+p^j y)$ has positive degree. A finite comparison of
valuations of Mahler coefficients suffices. For this comparison
we need only $d$ terms of the LRS in arithmetic progression,
computed modulo a prime power of polynomial bit-size by
repeated matrix squaring. Thus the test uses only integer
arithmetic.

At each step we try the $p$ possible next digits of the
index in base~$p$. For example, the class $a\bmod p$ splits
into the classes $a+bp\bmod p^2$ for $0\leq b<p$. The discs
at the same depth are disjoint, so at most $d-1$ classes
survive at each depth for each $f_r$. We search depth first
and stop when $p^j>N$. This takes $O(1+\log(N+1))$ levels.
Each surviving class now contains at most one possible
subsequence index $n$ with $0\leq Ln+r\leq N$.

A disc may contain a $p$-adic zero even if its candidate
integer is not a zero. We check all the candidates at once.
A product of integers vanishes exactly when at least one of
its factors vanishes, so we build a polynomial-size arithmetic
circuit for the product of the corresponding LRS terms. The
final $\mathsf{EqSLP}$ test is the only randomized step.

The running time of the algorithm
of Theorem~\ref{ch3:thm:bow-corp} depends exponentially on the order
$d$, as is to be expected: the $\NP$-hardness reduction of
Section~\ref{ch3:sec:skolem:statement} applies equally to the
Bounded Skolem Problem, though it requires LRS of unbounded order. In
fact, this exponential dependence
only manifests itself through the number of subsequences $L$, which
is itself bounded above by $p^{d^2}$.

Note also that the theorem imposes no non-degeneracy hypothesis:
degenerate LRS are accommodated because the splitting into
subsequences isolates the identically zero ones. Since the
sole source of randomness is arithmetic-circuit identity testing,
whose derandomization is a longstanding open problem
(Section~\ref{ch3:sec:prelim:complexity}), an intriguing question is
whether the $\co\RP$ upper bounds above can be improved to
deterministic polynomial time. 

\section{The Skolem Problem: Conditional and Alternative Approaches}
\label{ch3:sec:skolem-conditional}

Several conjectures in number theory would extend the decidability
results above, most notably to all simple LRS\@. We discuss these
conditional results alongside approaches that modify the questions:
looking for $p$-adic zeros, restricting the allowed indices, or
allowing roots-of-unity twists in the closed form.

\subsection{The Bi-Skolem Problem and the Exponential Local-Global Principle}
\label{ch3:sec:skolem:elgp}

Recall the Bi-Skolem Problem\index{Bi-Skolem Problem} (Problem~\ref{ch3:prob:biskolem}):
given an LRBS $\bm{u} = \langle u_n \rangle_{n=-\infty}^{\infty}$,
decide whether there exists $n \in \mathbb{Z}$ with $u_n = 0$. The
Bi-Skolem Problem reduces to the Skolem Problem: $\bm{u}$ has a zero
if and only if at least one of the one-way infinite sequences
$\langle u_n \rangle_{n=0}^{\infty}$ and
$\langle u_{-n} \rangle_{n=0}^{\infty}$, both of which are LRS, has
a zero. Whether there is a reduction in the converse direction is
open. For simple LRBS, the following conjecture would give a decision
procedure for the Bi-Skolem Problem.

Let $\bm u$ be a rational LRBS\@. Choose a positive integer $b$ divisible by the denominators of the
initial values, of all the recurrence coefficients, and of $a_0^{-1}$.
The reciprocal lets us run the recurrence backwards.
In either direction, every term of our rational LRBS can now be
written as an integer divided by a power of $b$. This is what it
means for the terms to lie in the ring $\mathbb Z[1/b]$.

For $m\geq2$ with $\gcd(b,m)=1$, we can divide by $b$
modulo~$m$. Thus we can run the recurrence in both directions modulo~$m$.
The companion matrix permutes the finitely many possible windows
of $d$ consecutive terms, so the sequence repeats from the start.
It suffices to inspect one period. If no term is zero modulo~$m$,
then no term of the original sequence is zero. For simple LRBS
the following conjecture says that whenever there are no zeros,
some modulus will reveal this fact.

\begin{conjecture}[Exponential Local-Global Principle]
\label{ch3:conj:elgp-simple}
\index{Exponential Local-Global Principle}
Let $\bm{u}$ be a simple rational LRBS taking values in
$\mathbb{Z}[1/b]$. Then $\bm{u}$ is everywhere non-zero on
$\mathbb{Z}$ if and only if there exists an integer $m \geq 2$ with
$\gcd(b, m) = 1$ such that $\bm{u}$ is everywhere non-zero
modulo~$m$.
\end{conjecture}

The conjecture was first formulated by T.~Skolem in
1937~\cite{Skolem-1937}, in the context of purely exponential
Diophantine equations, and was historically known as the
\emph{Skolem Conjecture}\index{Skolem Conjecture};
following~\cite{BartolomeBiluLuca-2013}, we adopt the more
descriptive name. (Skolem's original formulation
concerns such equations in several integer unknowns;
Conjecture~\ref{ch3:conj:elgp-simple} is its specialization to a
single exponent, which is the case relevant to LRBS\@.) Recall the two searches in Section~\ref{ch3:sec:intro}.
One looks for a zero, trying $0,1,-1,2,-2,\ldots$ in turn.
The other tries the admissible moduli, inspecting one period for
each. For a simple LRBS the conjecture guarantees that one of the
two searches succeeds. But suppose the first search finds a zero
at $-3$. What does this tell us about the existence of a zero at
a \emph{non-negative} index? We do not know whether the conjecture
alone suffices to decide the Skolem Problem. In the next subsection
we bring in the weak $p$-adic Schanuel Conjecture.

The restriction to simple LRBS cannot be dropped, as the following
counterexample from~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022} shows.

\begin{example}
\label{ch3:ex:elgp-fails-nonsimple}
Consider the LRBS $\bm{u}$ defined by $u_{n+2} = 4 u_{n+1} - 4 u_n$
with $u_0 = 1$, $u_1 = 6$, so that $u_n = (2n + 1)\, 2^n$ with the
repeated characteristic root $\lambda = 2$. Here $\bm{u}$ takes
values in $\mathbb{Z}[1/2]$, so the admissible moduli are the odd
integers $m \geq 3$. The sequence is everywhere non-zero on
$\mathbb{Z}$, since the polynomial factor $2n + 1$ has no integer
root. However, for any odd $m$, the congruence
$2n + 1 \equiv 0 \pmod{m}$ has infinitely many solutions
$n \in \mathbb{Z}$, and consequently $u_n \equiv 0 \pmod{m}$ for
infinitely many $n$. Thus no admissible modulus witnesses the
zero-freeness of $\bm{u}$.\footnote{For certifying
  zero-freeness over the domain $\mathbb{N}$ (as opposed to $\mathbb{Z}$), any
 integer modulus $m \geq 2$ could in principle be considered, since $u_n$
 is always an integer for $n \in \mathbb{N}$. Nevertheless, no
 witnessing modulus exists: writing $m = o\cdot 2^{\ell}$, with $o$ odd, we
 see that there are infinitely many $n \in \mathbb{N}$ such that $u_n
 \equiv 0 \pmod{m}$, namely all those $n \geq \ell$ such that $2n+1$ is divisible
 by $o$.}

\end{example}

\paragraph{What is known unconditionally.} The Exponential
Local-Global Principle has been established in the following cases:\index{Exponential Local-Global Principle!known cases}
\begin{itemize}
\item certain families of LRBS of order~$3$, by
A.~Schinzel~\cite{Schinzel-1977,Schinzel-2003};
\item all simple LRBS whose characteristic roots generate a
multiplicative group of rank one, by B.~Bartolom\'e, Y.~Bilu, and
F.~Luca~\cite{BartolomeBiluLuca-2013}. To see how order~$2$ fits in, consider two distinct roots.
Dividing $c_1\lambda_1^n+c_2\lambda_2^n$ by $\lambda_2^n$
leaves just one base, $\lambda_1/\lambda_2$. This division preserves
zeros modulo~$m$ because both roots are units in
$\mathbb Z[1/b,\lambda_1,\lambda_2]$ (their product is $-a_0$).
If the ratio is a root of unity, the resulting expression is periodic.
Otherwise the ratio generates a group of rank one.

\end{itemize}
C.~Bert\'ok and L.~Hajdu~\cite{BertokHajdu-2016} studied
a related family of exponential Diophantine equations in which
the exponents can vary independently. With the bases and
coefficients fixed, they proved a local-global principle for
almost every integer right-hand side. They later obtained a
related result over number fields~\cite{BertokHajdu-2018}.
In full generality the principle remains wide open, and constitutes
an important challenge in number theory.

\subsection{The \texorpdfstring{$p$}{p}-adic Schanuel Conjecture and Conditional Decidability for Simple LRS}
\label{ch3:sec:skolem:conditional}

The parallel search for a zero or a witnessing modulus yields the
following consequence of the Exponential Local-Global Principle.

\begin{proposition}
\label{ch3:prop:elgp-biskolem}
Assume the Exponential Local-Global Principle
(Conjecture~\ref{ch3:conj:elgp-simple}). Then the Bi-Skolem Problem
is decidable for simple LRBS\@~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022}.
\end{proposition}

First consider a non-zero, non-degenerate sequence.
If we could list all the zeros of its bi-infinite completion, we
could simply discard those at negative indices. The argument
of~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022} shows how to
obtain such a list from a procedure that answers yes or no to the
Bi-Skolem Problem, assuming a second conjecture.

The algorithm developed below, using both the Exponential
Local-Global Principle and the weak $p$-adic Schanuel Conjecture,
has a useful guarantee even without either conjecture: whenever it
halts, its answer is unconditionally correct and comes with a
checkable certificate. The conjectures merely ensure that it always halts.

\paragraph{The $p$-adic Schanuel Conjecture.} Schanuel's classical
conjecture,\index{Schanuel's conjecture} a unifying principle in transcendence theory, asserts
that for any complex numbers $\alpha_1, \ldots, \alpha_s$ that are
linearly independent over $\mathbb{Q}$, the field
$\mathbb{Q}(\alpha_1, \ldots, \alpha_s, e^{\alpha_1}, \ldots,
e^{\alpha_s})$ has transcendence degree at least~$s$
over~$\mathbb{Q}$.\footnote{The transcendence degree\index{transcendence degree} of a field
extension is the largest size of an algebraically independent
subset: a set whose elements satisfy no non-zero polynomial relation
with coefficients in the base field.} We shall require the following $p$-adic
analogue.

\begin{conjecture}[$p$-adic Schanuel Conjecture]
\label{ch3:conj:padic-schanuel}
\index{p-adic Schanuel Conjecture@$p$-adic Schanuel Conjecture}
Let $s \geq 1$, and let $t_1, \ldots, t_s \in \mathbb{C}_p$ be linearly
independent over $\mathbb{Q}$, with $v_p(t_i) > 1/(p-1)$ for
$1 \leq i \leq s$. Then 
\[
\operatorname{trdeg}_{\mathbb{Q}} \mathbb{Q}\bigl(t_1, \ldots, t_s,
\exp_p(t_1), \ldots, \exp_p(t_s)\bigr) \;\geq\; s,
\]
where the transcendence degree is the largest number of entries
we can select from this list so that no non-zero polynomial with
rational coefficients vanishes on the selected tuple. For $s=1$,
the conjecture says that if $t_1$ is non-zero then at least one
of $t_1$ and $\exp_p(t_1)$ is transcendental.
\end{conjecture}

For the results of this subsection, only the following weaker
formulation is required (see~\cite[Conjecture~3.10]{CalegariMazur-2009});
Conjecture~\ref{ch3:conj:padic-schanuel} will be needed in its full
strength in Section~\ref{ch3:sec:skolem:padic}.

\begin{conjecture}[Weak $p$-adic Schanuel Conjecture]
\label{ch3:conj:weak-padic-schanuel}
\index{p-adic Schanuel Conjecture@$p$-adic Schanuel Conjecture!weak form}
Let $\alpha_1, \ldots, \alpha_s \in 1 + p\mathbb{Z}_p$ be non-zero
algebraic numbers whose logarithms
$\log_p \alpha_1, \ldots, \log_p \alpha_s$ are linearly independent
over $\mathbb{Q}$. Then these logarithms are algebraically
independent over the algebraic numbers; that is, for every non-zero
polynomial $P \in \mathbb{Q}_p[X_1, \ldots, X_s]$ whose coefficients
are algebraic over $\mathbb{Q}$, it holds that
$P(\log_p \alpha_1, \ldots, \log_p \alpha_s) \neq 0$.
\end{conjecture}

To see how the weak form follows from the full conjecture, take $t_i=\log_p\alpha_i$ in Conjecture~\ref{ch3:conj:padic-schanuel}.
For odd $p$ the exponentials then give back the $\alpha_i$.
For $p=2$ use $t_i=2\log_2\alpha_i$ instead, so that the
exponentials converge and give $\alpha_i^2$. Either way, all
the exponentials are algebraic. The $s$ logarithms must therefore
account for the entire transcendence degree of at least~$s$.
In other words, they must be algebraically independent.

We already know that a non-zero linear polynomial with algebraic
coefficients cannot vanish at these logarithms. This is a theorem
of A.~Brumer~\cite{Brumer-1967}, the $p$-adic analogue of Baker's
Theorem on linear independence of logarithms. For polynomials of
higher degree the problem appears to lie well beyond the reach of
current methods, both here and in the Archimedean case.

\paragraph{Computing all zeros.} The following result
of~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022} supplies the
bridge from the Bi-Skolem Problem to the Skolem Problem.

\begin{theorem}
\label{ch3:thm:schanuel-reduction}\index{Bi-Skolem Problem!reduction from Skolem}
Assume the weak $p$-adic Schanuel Conjecture
(Conjecture~\ref{ch3:conj:weak-padic-schanuel}). Then the set of zeros of a
non-degenerate LRBS can be computed using an oracle for the
Bi-Skolem Problem. In particular, the Skolem Problem is
Turing-reducible to the Bi-Skolem Problem.
\end{theorem}

The procedure behind Theorem~\ref{ch3:thm:schanuel-reduction} is
recursive. Given a non-degenerate LRBS $\bm{u}$---which we may
assume is not identically zero, this case being trivial to
detect---first query the oracle: if $\bm{u}$ is zero-free, there
is nothing further to do. Otherwise, search systematically until a
zero is found (the search must succeed, given the oracle's answer),
and re-index so that the zero lies at index~$0$. We now use
leapfrogging (Section~\ref{ch3:sec:skolem:leapfrogging})\index{p-adic leapfrogging@$p$-adic leapfrogging!recursive algorithm} to
compute a step $M$ such that $u_{Mn}\ne 0$ for all non-zero
$n\in\mathbb Z$. We can then set aside the multiples of $M$ and
recurse on the remaining subsequences
$\langle u_{Mn+r}\rangle_{n\in\mathbb Z}$, $0<r<M$. Each call
that gives rise to further calls finds a new zero. There are only
finitely many by the Skolem--Mahler--Lech Theorem.

Where do we need the weak $p$-adic Schanuel Conjecture? Recall
that to compute the step it suffices to identify the first
non-zero Taylor coefficient of an interpolant at~$0$. Write
$u_n=\sum_i Q_i(n)\lambda_i^n$. We want to work in $\mathbb Q_p$ itself, with all the $\lambda_i$
in the same field. We therefore choose an odd prime $p$ that
splits completely in the splitting field of the characteristic
polynomial. Chebotarev's density theorem\index{Chebotarev's density theorem} gives infinitely many
such primes. We can afford to discard the finitely many at which
some $\lambda_i$ is not a unit or some coefficient of a $Q_i$ is
not integral. Now each $\lambda_i$ is a unit in $\mathbb Z_p$,
so we can take $L=p-1$ to get $\lambda_i^L\equiv1\pmod p$ for
every~$i$.
The interpolant of $\langle u_{Ln}\rangle_{n\in\mathbb Z}$ is
\[
  f(x)=\sum_i Q_i(Lx)\exp_p\bigl(x\log_p\lambda_i^L\bigr)
      =\sum_{j\geq0} a_jx^j.
\]
Its coefficients are integral, since the valuation of
$(\log_p\lambda_i^L)^k/k!$ is at least $k-v_p(k!)$.

To compute $a_j$ we need only the terms up to degree $j$ in
each exponential series. Thus $a_j$ is a polynomial with
algebraic coefficients in the logarithms $\log_p(\lambda_i^L)$.
These logarithms may satisfy relations. For example, if
$\lambda_3=\lambda_1\lambda_2$ then the third logarithm is the
sum of the first two.

A theorem of D.~Masser~\cite{Masser-1988} lets us select a
maximal multiplicatively independent subset of the roots and
express powers of the remaining roots as products of integer
powers of the selected ones. Taking logarithms gives us the
corresponding substitutions. A rational linear relation among the remaining logarithms
would, on clearing denominators and applying $\exp_p$, give a
multiplicative relation among the selected powers. Hence the
remaining logarithms are
linearly independent over $\mathbb Q$.

By the weak $p$-adic Schanuel Conjecture,
$a_j=0$ precisely when, after these substitutions, every
coefficient of the polynomial is zero. We can check this by
exact arithmetic on algebraic numbers. Since $\bm u$ is non-zero and
non-degenerate, $f$ cannot vanish identically. Once we reach
the first non-zero coefficient $a_{j_0}$, we compute its digits
until we see the first non-zero one. This gives
$\nu=v_p(a_{j_0})$, and Lemma~\ref{ch3:lem:leapfrogging}
gives $M=Lp^{\nu+1}$.

Every subsequence encountered in the recursion is simple when the
input is simple. Combining Proposition~\ref{ch3:prop:elgp-biskolem}
and Theorem~\ref{ch3:thm:schanuel-reduction} therefore gives the
following result.

\begin{theorem}
\label{ch3:thm:simple-conditional}\index{Skolem Problem!simple sequences}
Assume the Exponential Local-Global Principle
(Conjecture~\ref{ch3:conj:elgp-simple}) and the weak $p$-adic Schanuel
Conjecture (Conjecture~\ref{ch3:conj:weak-padic-schanuel}). Then the
Skolem Problem is decidable for all simple LRS\@~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022}.
\end{theorem}

At low orders, the weak $p$-adic Schanuel Conjecture can moreover
be dispensed with: decidability of the Skolem Problem for simple LRS of order
at most~$5$ holds assuming the Exponential Local-Global Principle
alone~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022}, and
likewise at orders $6$ and~$7$~\cite[Theorem~2.1.10 and Section~2.4]{Nieuwveld-2025}.

Whenever the algorithm halts, we can check its answer.
For a non-zero, non-degenerate input we obtain a partition into finitely many
subsequences. For each one we have either a modulus certifying
that there is no zero (Section~\ref{ch3:sec:certificates:modular})
or a zero together with $p$-adic data certifying its uniqueness.
If the original sequence is degenerate, we first split it into
non-degenerate subsequences and record separately any that vanish
identically. The entire certificate can be checked without either
conjecture. Only the guarantee of termination in
Theorem~\ref{ch3:thm:simple-conditional} depends on them.

\paragraph{The \textsc{skolem} tool.} The leapfrogging algorithm
underlying Theorem~\ref{ch3:thm:simple-conditional} is implemented
in the \textsc{skolem} tool\index{skolem tool@\textsc{skolem} tool}~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022},
available online at \url{https://skolem.mpi-sws.org/}. On a simple
integer LRS, a successful run computes all zeros of its bi-infinite
completion and produces the independent certificates described above.
More recent versions incorporate further algorithms, including a
Baker--Davenport-style procedure and the $p$-adic algorithm that we
discuss in Section~\ref{ch3:sec:skolem:padic}. In
practice, the tool handles many interesting instances within
seconds---including several examples from the literature to which
no previously known technique applied---although random instances
of order~$7$ and beyond typically remain out of practical
reach~\cite{BiluLucaNieuwveldOuakninePurserWorrell-2022}.

\subsection{The \texorpdfstring{$p$}{p}-adic Skolem Problem}
\label{ch3:sec:skolem:padic}

Recall from the proof of the Skolem--Mahler--Lech Theorem in
Section~\ref{ch3:sec:skolem:sml} that, given a non-zero,
non-degenerate integer LRS $\bm{u}$ and a prime $p$ not dividing the coefficient
$a_0$ of its recurrence, there exist a positive integer $L$ and
analytic functions $f_r : \mathbb{Z}_p \to \mathbb{Z}_p$, for
$0 \leq r < L$, such that $f_r(n) = u_{Ln+r}$ for all
$n \in \mathbb{N}$.\footnote{For $p=2$, use $A^L\equiv I\pmod{4}$
in the matrix construction, giving Mahler coefficients with
$v_2(c_{r,k})\geq 2k$ and hence analytic interpolants.}
A \emph{$p$-adic zero}\index{p-adic zero@$p$-adic zero} of $\bm{u}$
is a zero $x\in\mathbb Z_p$ of one of these interpolants. We keep
track of $r$ as well as $x$. As we saw in
Section~\ref{ch3:sec:skolem:leapfrogging}, the original index
$Lx+r$ can be a natural number even when $x$ is not. Every
natural-number zero gives rise to a $p$-adic zero, and Strassmann's
Theorem ensures that there are only finitely many $p$-adic zeros.

Equivalently, on the progression $Lk+r$ we seek a compatible
family of solutions, i.e., natural numbers $k_1,k_2,\ldots$ with
\[
  u_{Lk_j+r}\equiv 0\pmod{p^j},\qquad
  k_{j+1}\equiv k_j\pmod{p^j}\quad(j\geq 1).
\]
Their $p$-adic limit $x$ satisfies $f_r(x)=0$. Conversely, given
such an $x$, take $k_j$ to be its least non-negative residue
modulo $p^j$. The congruences follow from the integrality of
the power series coefficients of $f_r$. The family can be taken
eventually constant precisely when $x\in\mathbb N$.

An LRS may well possess $p$-adic zeros that do not come from
natural-number zeros, as the following example
from~\cite{BacikOuakninePurserWorrell-2026} illustrates.

\begin{example}
\label{ch3:ex:padic-zero}
Take $u_n=4^n+2$ and $p=3$. Here $L=1$ and $f(x)=4^x+2$.
Which square root of $4$ does $4^{1/2}$ denote in this formula?
Every power $4^n$ is congruent to $1$ modulo~$3$. By continuity
the same holds for $4^{1/2}$, so it must be $-2$, giving
$f(1/2)=0$.

We can even see the approximations explicitly. Put
$n_j=(1+3^j)/2$. Since $-2\equiv1\pmod 3$, cubing repeatedly
gives $(-2)^{3^j}\equiv1\pmod{3^{j+1}}$. Thus
$4^{n_j}=(-2)^{1+3^j}\equiv-2\pmod{3^{j+1}}$.
As $j$ grows, $n_j$ tends to $1/2$ in $\mathbb Z_3$, although
$u_n>0$ at every natural-number index.
\end{example}

In general, no algorithm is known for distinguishing natural-number
zeros of an interpolant from other rational zeros or from
irrational ones. We can, however, ask a different question.

\begin{problem}[The $p$-adic Skolem Problem]
\label{ch3:prob:padic-skolem}
\index{p-adic Skolem Problem@$p$-adic Skolem Problem}
Given a non-zero, non-degenerate integer LRS $\bm{u}$ and a
prime $p$ not dividing the coefficient $a_0$ of its recurrence,
decide whether $\bm{u}$ has a $p$-adic zero.
\end{problem}

The corresponding function problem asks for exact representations
of \emph{all} the $p$-adic zeros. For each zero we specify the
interpolant $f_r$ and a disc in $\mathbb Z_p$ containing that zero\index{p-adic zero@$p$-adic zero!isolation}
and no other zero of $f_r$. This lets us approximate the zero to
any prescribed precision, much as an algebraic number is conventionally
represented by its minimal polynomial together with an isolating
approximation (Section~\ref{ch3:sec:prelim:numfields}). The
following is the main result
of~\cite{BacikOuakninePurserWorrell-2026}.

\begin{theorem}
\label{ch3:thm:padic-skolem}\index{p-adic Skolem Problem@$p$-adic Skolem Problem}
Assume the $p$-adic Schanuel Conjecture
(Conjecture~\ref{ch3:conj:padic-schanuel}). Then the $p$-adic
Skolem Problem is decidable, and exact representations of all
$p$-adic zeros of any such LRS can be computed. As in
Section~\ref{ch3:sec:skolem:conditional}, the conjecture is needed
only for termination: the output of the algorithms is
unconditionally correct.
\end{theorem}

Think of the algorithm as looking for the digits of a zero,
starting with its residue modulo $p$. At stage $j$ it discards
each class on which the interpolant is non-zero modulo $p^j$.
For the remaining classes it tries to prove that there is
exactly one zero in the class. Hensel's Lemma\index{Hensel's Lemma} gives a test for
this, and Newton iteration then computes as many further digits
as we wish.
If all the zeros are simple, the test eventually
succeeds near each of them. How do we know when we have found
them all? The Newton polygon\index{Newton polygon} counts zeros, with multiplicity,
in the closed unit disc of $\mathbb C_p$. The algorithm isolates
these zeros and then determines which lie in $\mathbb Z_p$.

A zero can be multiple for three reasons. A factor may occur twice, two
different factors may vanish at the same point, or a single
factor may itself have a multiple zero. Factoring each
interpolant into irreducible exponential polynomials lets us
deal with the first possibility straight away.

For the other two, the $p$-adic Schanuel Conjecture has two
consequences in this setting. Coprime exponential polynomials
with algebraic coefficients can share only rational $p$-adic
zeros. And every multiple zero of an irreducible factor is
rational. The second assertion needs a separate proof. It is tempting to apply the first to a factor and its derivative,
but differentiating $\alpha^x$ introduces $\log_p\alpha$,
which need not be algebraic~\cite[Theorem~11 and
Corollary~15 of the extended version]{BacikOuakninePurserWorrell-2026}.
The algorithm therefore searches for rational zeros of each
factor in parallel with the search for simple zeros.

Under the same conjecture, Mariaule~\cite{Mariaule-2014} proved
that the first-order theory of $(\mathbb Z_p;+,\cdot,E_p)$ is
decidable. Here $E_p(x)=\exp_p(px)$ for odd $p$ and
$E_2(x)=\exp_2(4x)$, so the exponential series converges for
every $x\in\mathbb Z_p$. This gives another way to decide
the $p$-adic Skolem Problem in principle. The algorithm above
was designed for implementation.

How might we use the output for leapfrogging? Suppose that the
first few digits of a zero suggest a rational number $q$ in its
isolating disc. If we can verify $f_r(q)=0$ exactly, we know that
$q$ is the only zero in the disc. We can
then settle the corresponding subsequence simply by checking
whether $q\in\mathbb N$. This is just what happened with $q=-1/2$
in Section~\ref{ch3:sec:skolem:leapfrogging}. If the zero is
irrational, however, no finite number of its digits can tell us so.
Whether the Skolem Problem reduces to the $p$-adic
Skolem Problem remains open.

\paragraph{The Simultaneous Skolem Problem.} The result on coprime exponential polynomials also applies to the
search for common zeros.

\begin{problem}[The Simultaneous Skolem Problem]
\label{ch3:prob:simultaneous-skolem}
\index{Simultaneous Skolem Problem}
Given two LRS $\bm{u}$ and $\bm{v}$, does there exist
$n \in \mathbb{N}$ such that $u_n = v_n = 0$?
\end{problem}

\begin{theorem}
\label{ch3:thm:simultaneous-skolem}
Assume the $p$-adic Schanuel Conjecture
(Conjecture~\ref{ch3:conj:padic-schanuel}). Then the Simultaneous
Skolem Problem is decidable for \emph{coprime}\index{coprime linear recurrence sequences}
LRS~\cite{BacikOuakninePurserWorrell-2026}. Here the two closed
forms must be expressible as coprime polynomials in $n$ and
$\alpha_1^n,\ldots,\alpha_s^n$ for a common set of multiplicatively
independent algebraic numbers $\alpha_i$, with negative powers
allowed in the exponential variables.
\end{theorem}

To see what coprimality means here, suppose the bases are
$2$ and $3$. Replace $2^n$ and $3^n$ by variables $X$ and $Y$.
Then $6^n$ becomes $XY$. We test for common non-constant factors
in $n,X,Y$, ignoring powers of $X$ and $Y$ since we can divide
by them.

Choose a common admissible prime $p$ and a common step $L$.
On each progression $Lk+r$, let $f_r$ and $g_r$ interpolate
$\bm u$ and $\bm v$. We must use the \emph{same} $r$ for both,
since we want a zero at the same index. Form $w_n=v_n^2+p u_n^2$.
Its interpolant is $g_r^2+p f_r^2$. If both summands are non-zero,
the first has even valuation and the second odd valuation, so
they cannot cancel. Thus the zeros in $\mathbb Z_p$ of this interpolant are
precisely the common zeros of $f_r$ and $g_r$.

The choice of multiplicatively independent bases ensures that
$\bm w$ is non-degenerate. Coprimality now tells us that each
common zero is rational. We can isolate each such zero and try
rational candidates in its disc until we find it. We then check
whether it belongs to $\mathbb N$.

Unconditional results on the Simultaneous Skolem Problem, in the
variant where several LRS are considered at once, were recently
obtained in~\cite{BacikVaronka-2026}: given $k$ linearly independent
algebraic LRS satisfying a common non-degenerate recurrence of
order~$d$, the set of common zeros is computable whenever
$d - k \leq 2\log_3 d$. The essential observation is that a common
zero of several LRS is a zero of \emph{every} linear combination of
them, and the combination may be chosen so as to make the resulting
LRS as tractable as possible. The same paper establishes a tight
correspondence between the Simultaneous Skolem Problem and the
Subspace Orbit Problem\index{Subspace Orbit Problem}, to which we return in
Section~\ref{ch3:sec:related:benchmarks}.

The function-problem algorithm of Theorem~\ref{ch3:thm:padic-skolem}
is implemented in the \textsc{skolem} tool, in the case where all
characteristic roots lie in $\mathbb{Z}_p$ (which, as noted in
Section~\ref{ch3:sec:skolem:conditional}, holds for infinitely many
primes).

\subsection{Universal Skolem Sets}
\label{ch3:sec:skolem:univ}

Suppose we want to find all the zeros whose indices lie in
a set $\mathcal S$ chosen in advance. How large can we make
$\mathcal S$? This question led to the study of Universal Skolem
Sets~\cite{LucaOuaknineWorrell-2021}.

\begin{definition}
\label{ch3:def:universal-skolem-set}
\index{Universal Skolem Set}
An infinite set $\mathcal S\subseteq\mathbb N$ is a
\emph{Universal Skolem Set} if there is an algorithm that,
given a non-zero, non-degenerate LRS $\bm u$, computes the
finite set
\[
  \{n\in\mathcal S : u_n=0\}.
\]
\end{definition}

Suppose $\mathbb N$ itself were a Universal Skolem Set.
Would this help us with a degenerate sequence? By
Proposition~\ref{ch3:prop:nondeg-decomp}, we can split it into
finitely many non-degenerate subsequences. If one vanishes
identically, we already have a zero. Otherwise we can find all
the zeros of each subsequence. This would settle Skolem
in full generality. Conversely, as we saw in Section~\ref{ch3:sec:intro},
an algorithm for Skolem would let us find all the zeros of
any non-zero, non-degenerate LRS\@.

One way to measure the size of $\mathcal S$ is to take the
proportion of indices $0,\ldots,N-1$ that belong to it.
The limit of this proportion as $N$ tends to infinity, if it
exists, is the \emph{density}\index{density of a set of indices} of $\mathcal S$. Its lower limit
is the \emph{lower density}\index{lower density}. Even a set of density one can miss
infinitely many indices, any one of which might be the only
zero of our sequence.

\paragraph{The known constructions.} The original
paper~\cite{LucaOuaknineWorrell-2021} exhibited a Universal Skolem
Set defined by a sparse super-exponential recursion: with
$f(n) := \lfloor \sqrt{\log n} \rfloor$, set $s_0 := 1$ and
inductively $s_n := n! + s_{f(n)}$ for $n > 0$; then
$\mathcal{S}_0 := \{ s_n : n \in \mathbb{N} \}$ is a Universal
Skolem Set. The construction has the advantage of being elementary,
but the resulting set has density zero.\index{Universal Skolem Set!density zero}

Luca, Ouaknine, and Worrell~\cite{LucaOuaknineWorrell-2022}
then constructed a set of positive lower density for which
they could find all the zeros of a non-zero, non-degenerate
\emph{simple} LRS\@. Their proof combined sieve methods with
bounds of H.~P.~Schlickewei and W.~M.~Schmidt on the number of
solutions of polynomial-exponential
equations~\cite{SchlickeweiSchmidt-2000}.

Luca, Maynard, Noubissie, Ouaknine, and
Worrell~\cite{LucaMaynardNoubissieOuaknineWorrell-2023} lifted
the restriction to simple LRS\@. They constructed a Universal
Skolem Set $\mathcal S_1$ of lower density at least $1/8$.\index{Universal Skolem Set!positive lower density}
For a given non-zero, non-degenerate LRS they also gave an
explicit bound beyond which it has no zeros in $\mathcal S_1$.

Roughly speaking, $\mathcal S_1$ consists of indices $n$
that can be written in many ways as
\[
  n=Pq+a,
\]
where $P$ and $q$ are primes and $q$ and $a$ are small
compared with $n$. For each integer $X\geq 2^{10}$ with
$X\leq n\leq 2X$, the authors prescribe intervals for $q$ and
$a$ with computable rational endpoints. We can therefore
list all the representations for each $X$. We include $n$ if
for some such $X$ there are sufficiently many representations
and the values of $a+q$ are well separated from one another,
as are the values of $a-q$.

Why ask for many representations? Suppose $u_n=0$. After
clearing denominators, we can reduce the closed form modulo a
prime ideal above $P$. This gives a congruence in the two small
variables $q$ and $a$. For sufficiently large $n$, the authors
show that the expression congruent to zero has norm smaller in
absolute value than $P$. Since $P$ divides the norm, the
expression must vanish. We shall see a similar argument in the
next subsection.

Each representation thus gives a solution $(q,a)$ of one of
finitely many auxiliary equations. The key step is to bound
the number of solutions arising from a given $n$ in terms of
the LRS alone. Yet the number of representations required for
membership tends to infinity with $n$. Thus a bound on
\emph{how many} solutions there can be tells us \emph{how far}
to search for zeros.

The same set $\mathcal S_1$ has density one assuming G.~Martin's
uniform version of the Bateman--Horn Conjecture\index{Bateman--Horn Conjecture}\index{Universal Skolem Set!density one} (Hypothesis~UH).
Bateman--Horn predicts how often several polynomials take prime
values simultaneously. For $t$ and $t+2$, for example, it
gives a quantitative version of the twin prime conjecture.

To see where pairs of polynomials arise here, consider two
representations $Pq+a=P'q'+a'$ of the same index. Fix $a,a'$
and distinct primes $q,q'$. Given one integer solution
$(P_0,P'_0)$, all the solutions are
\[
  P=P_0+q't,\qquad P'=P'_0+qt,\qquad t\in\mathbb Z.
\]
We want both values to be prime. The coefficients of these
linear polynomials vary with $X$, which is why we need a
uniform estimate. The algorithm for finding the zeros in
$\mathcal S_1$ is unconditional.

The next subsection gives a different Universal Skolem Set
whose density is one unconditionally. Its definition refers
to zeros of LRS, whereas membership of $\mathcal S_1$ depends
only on the arithmetic of the index.

Why keep looking for other examples? Universal Skolem Sets
are closed under shifts and finite unions. If finitely many
such sets covered $\mathbb N$, we would have
solved the Skolem Problem.

\subsection{Large Zeros and the Cram\'er Heuristic}
\label{ch3:sec:skolem:large-zeros}

How large can a zero be compared with the data defining the LRS\@?
The results of~\cite{LucaOuaknineWorrell-2026}, improving
on~\cite{LucaOuaknineWorrell-2025}, approach the Skolem Problem
through this question. For an
integer LRS $\bm{u}$ of order $d$, define its \emph{height}\index{height!of a linear recurrence sequence}
$H_{\bm{u}}$ to be the maximum of $d$ and the absolute values of
the recurrence coefficients and initial terms (note that this
measures the \emph{magnitude} of the data, rather than its
bit-size). If $\bm u$ is non-zero and non-degenerate, we call $n$ a
\emph{large zero}\index{large zero} if $u_n=0$ and
\begin{equation}
\label{ch3:eq:large-zero}
n \;\geq\; \exp \exp \bigl( 10\, H_{\bm{u}} \log H_{\bm{u}} \bigr).
\end{equation}
Plainly, if one could show that large zeros do not exist, then
every zero would admit a doubly exponential bound in the height,
and decidability of the Skolem Problem would follow by direct
search. No such proof is currently in sight; but there are good
heuristic grounds---and, as we shall see, unconditional density
results---supporting the view that large zeros should not exist.
Indeed, no family of non-degenerate LRS is known whose largest
zeros grow even singly exponentially in the height.

\paragraph{Good primes.} Suppose $u_n=0$ and write $n=P+m$, with $P$ a prime just
below $n$. We want to turn this zero into
a zero of an auxiliary sequence at the much
smaller index $m$. For integer bases the idea is already
visible in Fermat's little theorem. Modulo $P$ we have
$\lambda^{P+m}\equiv\lambda\,\lambda^m$.

For algebraic roots we work modulo a prime ideal above $P$.
After multiplying through by a common denominator, write the
sum as
$\sum_i Q_i(n)\lambda_i^n$. The $Q_i$ now have algebraic integer coefficients. For the large primes considered
here, the Frobenius automorphism permutes the roots in such
a way that $\lambda_i^P\equiv\lambda_{\sigma(i)}$.
Since $Q_i(P+m)\equiv Q_i(m)$, we obtain
\[
  \sum_i Q_i(m)\lambda_{\sigma(i)}\lambda_i^m\equiv0.
\]
The sum lies in a prime ideal above $P$. Thus its field norm
is an ordinary integer divisible by $P$.

How can we turn this congruence into an equality? Call $P$
\emph{bad}\index{large zero!good and bad primes} if it divides the norm of a \emph{non-zero} sum
of this form, within the bounds on the height and on $m$
specified in~\cite{LucaOuaknineWorrell-2026}. A counting
argument shows that there are only $O(X^{2/3})$ bad primes
up to $X$. All other primes are called \emph{good}.

Each good prime close enough to $n$ therefore gives a genuine
zero of the auxiliary sequence defined by the sum above
at $m=n-P$. Different primes give different indices, and
there are only finitely many permutations $\sigma$ to choose
from. Applying the Amoroso--Viada bounds underlying
Theorem~\ref{ch3:thm:zerocount} to each of the resulting
sequences bounds the number of good primes just below a large
zero $n$. We need the constants here. For $H=H_{\bm u}$
sufficiently large, the interval $[n-\tfrac12 n^{1/4},n]$
contains at most $\exp\exp(8H\log H)$ good
primes~\cite[proof of Theorem~4.3]{LucaOuaknineWorrell-2026}.

\paragraph{Conditional decidability.} The classical
Cram\'er--Granville Conjecture\index{Cramer--Granville Conjecture@Cram\'er--Granville Conjecture} asserts that gaps between
consecutive primes satisfy
$p_{j+1} - p_j = O\bigl( (\log p_j)^2 \bigr)$; it is motivated by
the probabilistic model, going back to H.~Cram\'er, in which the
primes behave like a random set of integers of density prescribed
by the prime number theorem, and it is supported by extensive
computational evidence
(though even the strongest unconditional bounds on
prime gaps remain very far from this conjecture). Almost all primes are good, but this tells us little about
any \emph{particular} short interval. We need an extra
assumption. The strengthened conjecture
of~\cite{LucaOuaknineWorrell-2026} imposes the same gap bound
on consecutive \emph{good} primes. Our interval would then contain at least a constant times
$n^{1/4}/(\log n)^2$ good primes. For sufficiently large $n$
this is more than $n^{1/8}$. But if $n$ is a large zero,
\[
  n^{1/8}\geq\exp\bigl(\tfrac18\exp(10H\log H)\bigr)
         >\exp\exp(8H\log H)
\]
for sufficiently large $H$. This contradicts the upper bound.

\begin{theorem}
\label{ch3:thm:cramer-decidable}
Assume the strengthened Cram\'er--Granville Conjecture\index{Cramer--Granville Conjecture@Cram\'er--Granville Conjecture}\index{large zero!conditional bound}
of~\cite{LucaOuaknineWorrell-2026}. Then for every non-zero,
non-degenerate integer LRS $\bm u$ of sufficiently large height,
every zero satisfies
$n < \exp \exp ( 10\, H_{\bm{u}} \log H_{\bm{u}} )$.
Consequently, the Skolem Problem is decidable.
\end{theorem}

There is a catch in the words \emph{sufficiently large}. We do
not know the height from which the bound applies. Below that
height there are only finitely many integer recurrences with
their initial values. A decision procedure could store the
correct answers for these finitely many inputs in a table.
The proof tells us that such a table exists, without telling
us how to construct it. Even above the cutoff the bound is too
large for practical use.

\paragraph{Unconditional consequences.} We can still say something about large zeros without making
any conjecture about prime gaps. Let $\mathcal L$ be the set
of indices that occur as large zeros of at least one non-zero,
non-degenerate integer LRS\@. Using a result of C.~Jia on primes
in short intervals, Luca, Ouaknine, and
Worrell~\cite{LucaOuaknineWorrell-2026} proved the following.

\begin{theorem}
\label{ch3:thm:large-zeros-sparse}
The set $\mathcal{L}$ has density zero; in fact, its counting
function satisfies
$\#\bigl(\mathcal{L} \cap [1, X]\bigr) = O\bigl(X/(\log X)^B\bigr)$
for every constant $B > 0$.
\end{theorem}

\begin{corollary}
\label{ch3:cor:uss-density-one}\index{Universal Skolem Set!density one}
The set $\mathcal{S} := \mathbb{N} \setminus \mathcal{L}$ is a
Universal Skolem Set of density one.
\end{corollary}

The density assertion follows at once from
Theorem~\ref{ch3:thm:large-zeros-sparse}. To test whether $n$
belongs to $\mathcal L$, note that~\eqref{ch3:eq:large-zero}
bounds the height of any sequence for which $n$ could be a
large zero. This leaves only finitely many integer recurrences
and initial values to try.

Now take a non-zero, non-degenerate LRS $\bm u$, clearing
denominators as in Section~\ref{ch3:sec:intro} if necessary.
By construction, no zero of $\bm u$ in $\mathcal S$ can be
large. So we find them all by checking just the indices in
$\mathcal S$ below the bound in~\eqref{ch3:eq:large-zero}.

\subsection{Twisted Rational Zeros}
\label{ch3:sec:skolem:twisted}

We introduced twisted rational zeros in
Section~\ref{ch3:sec:skolem:leapfrogging} to help us find
rational zeros of $p$-adic interpolants. The first clue came from the Tribonacci sequence\index{Tribonacci sequence}, given by
$T_0=0$, $T_1=T_2=1$, and $T_{n+3}=T_{n+2}+T_{n+1}+T_n$.
Run the recurrence backwards as well as forwards. Its zeros
occur at $0,-1,-4,-17$. D.~Marques and
T.~Lengyel~\cite{MarquesLengyel-2014} found these same four
numbers in a seemingly different calculation. They asked how
many times $2$ divides $T_n$. On suitable residue classes the
answer is either constant or of the form $v_2(n-a)+c$, where
$a$ is one of the four zeros. In the latter case each extra
factor of $2$ in $n-a$ gives one extra factor of $2$ in $T_n$. More generally, every integer zero $a$ of a non-zero,
non-degenerate LRBS gives rise, for all but finitely many primes
$p$, to a valuation formula\index{p-adic valuation@$p$-adic valuation!of recurrence terms}
\[
v_p(u_n) = \kappa v_p(n-a)+c
\]
on a suitable residue class, where $\kappa \geq 1$ is the
multiplicity of the corresponding zero of the $p$-adic analytic
interpolant~\cite[Theorem~1.1]{BiluLucaNieuwveldOuaknineWorrell-2025}.
This analytic multiplicity need not equal $1$, even when the
characteristic roots are simple.

For a given prime $p$, can we find a modulus such that
on each residue class $v_p(T_n)$ is either constant or of
the form above, allowing rational centers $a$ and finitely
many exceptions?
The authors of~\cite{BiluLucaNieuwveldOuaknineWorrell-2023}
give criteria that settle the question for many primes and yield
the corresponding valuation formulas in the affirmative cases.
For $p=47$ and $p=103$, two primes for which these tests were
inconclusive, see~\cite[Example~21 of the extended version]{BacikOuakninePurserWorrell-2026}.

As we saw in Section~\ref{ch3:sec:skolem:leapfrogging}, the
center $a$ of a valuation formula need not be a zero of the
sequence. For instance, $u_n=2^n+1$ has no integer zero, yet
$0$ is a twisted rational zero, since $2^0-1^0=0$. On odd
indices we have $v_3(2^n+1)=1+v_3(n)$. More generally a
valuation formula centered at $0$ holds on a suitable residue
class for every prime $p\equiv\pm3\pmod 8$%
~\cite{BiluLucaNieuwveldOuaknineWorrell-2025}. At $p=7$, however,
even the congruence $2^n\equiv-1\pmod 7$ has no solution.
In Example~\ref{ch3:ex:padic-zero} we met a non-integral rational
zero, namely $1/2$ for the sequence $4^n+2$, with $4^{1/2}=-2$.

\paragraph{Detecting a twisted rational zero.}
Suppose the characteristic roots are $p$-adic units. Say that $p$
\emph{detects}\index{twisted rational zero!detection by a prime} $a\in\mathbb Q$ if $f_r(q)=0$ for some interpolant
and some $q\in\mathbb Z_p$ with $Lq+r=a$. Equivalently, there are
natural numbers $n_k$ with $n_k\to a$ and $u_{n_k}\to0$ $p$-adically.
In one direction, approximate $q$ by natural numbers $x_k$ and
take $n_k=Lx_k+r$. In the other, pass to a subsequence on which
the $n_k$ have the same residue $r$ modulo $L$ and use continuity.
By Section~\ref{ch3:sec:skolem:leapfrogging}, any $a$ detected in
this way is a twisted rational zero.

When can a prime detect a twisted rational zero? Suppose both
$2$ and $4$ occur as roots. Since $4^n=(2^n)^2$, a twist by
$\xi$ on $2^n$ forces a twist by $\xi^2$ on $4^n$. We cannot
choose the two twists independently.

More generally, suppose that the group generated by the
characteristic roots is torsion-free\index{characteristic root!torsion-free group}, meaning that the only
root of unity it contains is $1$. Choose a basis
$\mu_1,\ldots,\mu_t$. Every characteristic root is a product
of integer powers of these numbers, so we can write
$u_n=P(n,\mu_1^n,\ldots,\mu_t^n)$, allowing negative powers
of the last $t$ variables. A twisted rational zero $a$ is
\emph{compatible}\index{twisted rational zero!compatibility} if there are roots of unity
$\xi_1,\ldots,\xi_t$ such that
\[
  P(a,\xi_1\mu_1^a,\ldots,\xi_t\mu_t^a)=0.
\]
Thus we choose one twist for each basis element, and all
other twists follow. Under the
torsion-free hypothesis, P.~Bacik proved that a non-trivial
twisted rational zero of a rational LRS is detected by infinitely
many primes if and only if it is compatible~\cite[Theorem~7]{Bacik-TRZ-2026}.
Here \emph{non-trivial}\index{twisted rational zero!non-trivial} means that the polynomials $Q_j$ in the
closed form do not all vanish at $a$.

\paragraph{Finiteness.}

The principal result
of~\cite{BiluLucaNieuwveldOuaknineWorrell-2025} extends the
Skolem--Mahler--Lech Theorem to this generalized notion of zero.

\begin{theorem}
\label{ch3:thm:twisted}\index{twisted rational zero!finiteness}
A non-zero non-degenerate LRS over a field of characteristic~$0$ admits at
most finitely many twisted rational zeros.
\end{theorem}

Write a twisted rational zero as $c/b$ in lowest terms, with
$b>0$. Following an argument of M.~Laurent, one first bounds
$b$. Over a number field this bound is effective. For each of the finitely many possible denominators, the classical
Skolem--Mahler--Lech Theorem and results on equations in
roots of unity then give only finitely many possible
numerators. The difficulty, as in the classical theorem, is
that the proof gives us no way to tell how far to search for
$c$. We can find all twisted rational zeros in many special
cases, but no general algorithm is known.
For the Tribonacci sequence\index{Tribonacci sequence}, the twisted rational zeros are shown
in~\cite{BiluLucaNieuwveldOuaknineWorrell-2025} to be exactly
\[
0, \quad -1, \quad -4, \quad -17, \quad \tfrac{1}{3}, \quad
-\tfrac{5}{3}.
\]
The first four are the integer zeros of the bi-infinite Tribonacci
sequence, while the two genuinely rational values manifest
themselves $p$-adically: for infinitely many primes $p$, one has
$v_p(T_n) \geq v_p(n - \tfrac{1}{3})$ on a suitable residue class,
and likewise for
$-\tfrac{5}{3}$~\cite{BiluLucaNieuwveldOuaknineWorrell-2023}.

\section{The Positivity and Ultimate Positivity Problems}
\label{ch3:sec:positivity}

To rule out a zero, it can be enough to find a modulus for
which the sequence never vanishes. To rule out a negative term,
we need different information. For example, $1$ and $1-m$
are congruent modulo $m$ but have opposite signs for $m\geq2$.
We shall see how to decide Positivity at low orders and Ultimate
Positivity for simple LRS of every order. For general LRS, both
questions already lead to difficult problems in Diophantine
approximation at order~$6$.

\subsection{Statements and Basic Facts}
\label{ch3:sec:positivity:statements}

Recall that `positivity' means non-negativity throughout.

\begin{problem}[The Positivity Problem]
\label{ch3:prob:positivity-restated}\index{Positivity Problem}
Given an LRS $\bm{u}$ over $\mathbb{Q}$, decide whether
$u_n \geq 0$ for all $n \in \mathbb{N}$.
\end{problem}

\begin{problem}[The Ultimate Positivity Problem]
\label{ch3:prob:ultpos-restated}\index{Ultimate Positivity Problem}
Given an LRS $\bm{u}$ over $\mathbb{Q}$, decide whether there
exists $N \in \mathbb{N}$ such that $u_n \geq 0$ for all
$n \geq N$.
\end{problem}

The formal-power-series
literature~\cite{SalomaaSoittola-1978,RozenbergSalomaa-1994}
traditionally groups four questions about a given LRS: does $u_n = 0$ hold for some $n$ (the Skolem
Problem)? for infinitely many $n$? does $u_n \geq 0$ hold for all
$n$ (Positivity)? for all but finitely many $n$ (Ultimate
Positivity)? The second of these questions, in contrast to the
other three, has long been known to be
decidable~\cite{BerstelMignotte-1976}.

\begin{theorem}[Berstel--Mignotte]
\label{ch3:thm:bm-infzeros}\index{Berstel--Mignotte Theorem}\index{zero set!infinitude}
There is an effective procedure that, given an LRS $\bm{u}$
over~$\mathbb{Q}$, decides whether $\bm{u}$ has infinitely many
zeros.
\end{theorem}

Split $\bm{u}$ into finitely many non-degenerate subsequences
as in Proposition~\ref{ch3:prop:nondeg-decomp}. If there are
infinitely many zeros, one of these subsequences must contain
infinitely many of them. By the Skolem--Mahler--Lech Theorem that
subsequence is identically zero. This is easy to test. For a
recurrence of order $d$, the first $d$ terms determine all the rest.

For an integer LRS, $u_n^2-1$ is negative precisely when $u_n=0$.
This is how a Positivity test can answer the Skolem question
(Section~\ref{ch3:sec:intro}). Squaring term by term increases the
order at most quadratically. In
Section~\ref{ch3:sec:positivity:hardness} we shall see how to get
from Skolem at order~$5$ to Positivity for simple LRS of order~$10$.
The same trick with Ultimate Positivity would tell us only whether
there are finitely many zeros. No reduction of Skolem to Ultimate
Positivity is known. We also
recall from
Section~\ref{ch3:sec:intro} that the positivity set\index{positivity set}
$\{n \in \mathbb{N} : u_n \geq 0\}$ of any LRS has a well-defined
natural density, which is computable to arbitrary
precision~\cite{BellGerhold-2007,Kelmendi-2022}; but density alone cannot decide either Positivity Problem:
negative terms may occur, even infinitely often, on a set of
density zero.

A further basic fact, established
in~\cite{KarimovKelmendiNieuwveldOuaknineWorrell-2023}, is that
the Positivity Problem over the real algebraic numbers is no
harder than over the integers.

\begin{theorem}
\label{ch3:thm:algebraic-positivity}\index{Positivity Problem!real algebraic sequences}
The Positivity Problem for LRS over
$\mathbb{R} \cap \overline{\mathbb{Q}}$ Turing-reduces to the
Positivity Problem for integer LRS\@. Moreover, the reduction
preserves simplicity: for simple real algebraic LRS, an oracle for
Positivity of simple integer LRS suffices.
\end{theorem}

Why not use the field norm again? The number $\sqrt{2}$ is positive but its norm in $\mathbb Q(\sqrt{2})$ is $-2$.
The norm detects zeros perfectly, but it can change signs.

Here the reduction uses an oracle, meaning that we may ask
for the answer to Positivity for an integer LRS at any stage
of the computation. The queries concern auxiliary sequences
built from rational approximations to the algebraic data.
Their orders can be exponential in the order of the input
and the degree of the number field.

To see why both problems are $\co\NP$-hard, consider the
reduction from unary automata in
Section~\ref{ch3:sec:skolem:statement}. For the hardness proof
we can use automata made up of disjoint cycles, so the numbers
of accepting paths form a periodic integer LRS $\bm u$.
If $u_n=0$ at any index, then $u_n^2-1$ is negative there
and again in every period. If there are no zeros, $u_n^2-1$
is always non-negative. Thus either Positivity test decides universality for these automata~\cite{OuaknineWorrell-2014b}.

We can set aside the identically zero sequence, for which both
answers are yes.
The following simple test for ruling out positivity works at every
order~\cite{BellGerhold-2007}.

\begin{proposition}
\label{ch3:prop:no-pos-dominant}
A non-zero LRS with no positive real dominant characteristic root has
infinitely many negative terms (as well as infinitely many
positive ones).
\end{proposition}

\paragraph{Irreducible characteristic polynomials.}
Consider $u_{n+12}=2u_n$. All twelve roots of $X^{12}-2$ are
dominant, and the polynomial is irreducible over $\mathbb Q$ by
Eisenstein's criterion at~$2$. Yet the first twelve terms settle
both Positivity and Ultimate Positivity. Indeed,
\[
  u_{12n+r}=2^n u_r \qquad (0\leq r<12),
\]
so each initial term determines the sign of every term in its
residue class.

Is it a coincidence that we have twelve dominant roots and can
split the recurrence into twelve independent recurrences?

\begin{theorem}[Boyd~\cite{Boyd-1994}]
\label{ch3:thm:boyd}\index{Boyd's Theorem}
Suppose $f\in\mathbb Q[X]$ is irreducible and has exactly $m$
dominant roots, one of them positive and real. Then $f(X)=g(X^m)$
for some irreducible $g\in\mathbb Q[X]$.
\end{theorem}

Joris Nieuwveld observed that Positivity is decidable when the
characteristic polynomial is irreducible. His observation extends to
powers of such polynomials.

\begin{theorem}
\label{ch3:thm:positivity-irreducible}\index{characteristic polynomial!powers of irreducible polynomials}\index{Positivity Problem!irreducible polynomials}\index{Ultimate Positivity Problem!irreducible polynomials}
Positivity and Ultimate Positivity are decidable for rational LRS
whose characteristic polynomial is a power of an irreducible
polynomial over~$\mathbb Q$.
\end{theorem}

\begin{proof}
Write the characteristic polynomial as $f(X)^k$, with $f$
irreducible and $k\geq 1$. By
Proposition~\ref{ch3:prop:no-pos-dominant} we may assume that
$f$ has a positive real dominant root~$\rho$. Let $m$ be the
number of distinct dominant roots. By Boyd's Theorem,
$f(X)^k=g(X^m)^k$.

Since $g(\rho^m)=0$, all $m$ solutions of $X^m=\rho^m$ are roots
of~$f$. These account for all its dominant roots, so $\rho^m$ is
the only dominant root of~$g$.

Since the exponents in $g(X^m)^k$ are all multiples of~$m$, the
recurrence relates only terms whose indices agree modulo~$m$.
Thus for each $0\leq r<m$ the subsequence $v_n=u_{mn+r}$
satisfies the recurrence given by $g(X)^k$. Its characteristic
polynomial divides $g(X)^k$, since a non-zero remainder upon
polynomial division would give a shorter recurrence. As $g$ is
irreducible, either the subsequence is identically zero or its
characteristic polynomial is $g(X)^\ell$ for some $1\leq\ell\leq k$.

In the latter case the closed form of $v_n$ has a term
$Q(n)(\rho^m)^n$, where $Q$ has degree $\ell-1$ and non-zero
leading coefficient~$a$. Choose $0<\theta<1$ so that every other
root of $g$ has modulus at most $\theta\rho^m$. For $n\geq 1$,
\[
  \left|\frac{v_n}{n^{\ell-1}(\rho^m)^n}-a\right|
  \leq \frac{A}{n}+B\theta^n
\]
for computable constants $A,B\geq 0$. The first summand accounts
for the lower powers of $n$ in $Q$. The second bounds the
contribution of all other roots, since their polynomial coefficients
also have degree at most $\ell-1$.

Increase $n$ until the bound falls below $|a|$. From then on,
$v_n$ has the sign of~$a$. If any subsequence is eventually
negative, both answers are no. Otherwise Ultimate Positivity holds,
and checking the finitely many earlier terms settles Positivity.
\end{proof}
\subsection{Decidability at Low Orders}
\label{ch3:sec:positivity:low-orders}

At order~$2$, J.~R.~Burke and W.~A.~Webb settled Ultimate
Positivity~\cite{BurkeWebb-1981}, and V.~Halava, T.~Harju, and
M.~Hirvensalo settled Positivity~\cite{HalavaHarjuHirvensalo-2006}.
At order~$3$, K.~Nagasaka and J.-S.~Shiue decided Ultimate
Positivity for sequences with repeated roots~\cite{NagasakaShiue-1990}.
V.~Laohakosol and P.~Tangsupphathawat decided Positivity at
order~$3$~\cite{LaohakosolTangsupphathawat-2009}.
The following theorem takes both results up to
order~$5$~\cite{OuaknineWorrell-2014b}.

\begin{theorem}
\label{ch3:thm:positivity-order5}\index{Positivity Problem!low orders}\index{Ultimate Positivity Problem!low orders}
The Positivity and Ultimate Positivity Problems are decidable for
LRS of order at most~$5$. Moreover, Ultimate Positivity at order
at most~$5$ is decidable in polynomial time, while Positivity at
order at most~$5$ lies in $\co\NP^{\mathsf{PosSLP}}$, a class
contained in the Counting Hierarchy, which in turn sits within
$\PSPACE$.
\end{theorem}

Proposition~\ref{ch3:prop:no-pos-dominant} disposes at once of
every configuration lacking a positive real dominant root: such an
LRS is neither positive nor ultimately positive. In particular,
the configuration of four dominant complex roots together with a
real root of smaller modulus---the outstanding hard case for the
\emph{Skolem} Problem at order~$5$
(Section~\ref{ch3:sec:skolem:lowdegree})---is trivial for
Positivity. In the remaining configurations there is a positive
real dominant root $\rho$; since non-degeneracy rules out $-\rho$
being a root as well, the dominant roots consist of $\rho$
together with some number of complex-conjugate pairs, so that
their count is odd: $1$, $3$, or $5$ at order at most~$5$.

Normalizing, write
\begin{equation}
\label{ch3:eq:positivity-normal-form}
\frac{u_n}{\rho^n} \;=\; A(n) \;+\; \sum_{i=1}^{m}
\Bigl( C_i(n)\, \lambda_i^{\,n} \,+\, \overline{C_i(n)}\,
\overline{\lambda_i}^{\,n} \Bigr) \;+\; r(n),
\end{equation}
where the $\lambda_i$ are the quotients by $\rho$ of the dominant
complex roots---algebraic numbers of modulus~$1$ which, by
non-degeneracy, are not roots of unity---and $r(n)$, the
contribution of the non-dominant roots, decays exponentially.
At order at most five, a repeated
non-real dominant root takes up four places in the characteristic polynomial,
since its conjugate is repeated too. That leaves just one place
for $\rho$. The oscillating term then has linearly growing amplitude,
since $C_1(n)$ has degree one,
and the powers of $\lambda_1$ come arbitrarily close to every point
on the unit circle. In particular, the oscillation takes arbitrarily
large negative values. Conversely, if $\rho$ is repeated, all the
oscillating terms are bounded and the leading coefficient of $A(n)$
determines the eventual sign. This leaves the case in which all
dominant roots are simple. We give two examples.

\paragraph{The Baker case: three dominant roots.} Suppose the
dominant roots are $\rho$ and the complex pair $\rho\lambda_1,
\rho\overline{\lambda_1}$. Writing $A(n) = c$,
$C_1(n) = c_1 = |c_1|\, e^{i\varphi}$, and
$\lambda_1 = e^{i\theta}$, Equation~\eqref{ch3:eq:positivity-normal-form}
becomes
\[
\frac{u_n}{\rho^n} \;=\; c + 2\,|c_1| \cos(n\theta + \varphi)
+ r(n).
\]
The smallest possible value of $c+2|c_1|\cos x$ is $c-2|c_1|$.
If this is positive, we can compute when $|r(n)|$ drops below it.
If it is negative, the expression stays below some fixed negative
number on an interval around $\pi$. As $\theta/\pi$ is irrational,
$n\theta+\varphi$ visits this interval modulo $2\pi$ infinitely
often, even after $r(n)$ has become arbitrarily small.

When $c=2|c_1|$, the cosine can bring the main term
arbitrarily close to zero. Write $d_n$ for the distance from
$n\theta+\varphi$ to the nearest odd multiple of $\pi$. The main
term is $4|c_1|\sin^2(d_n/2)$. Exact cancellation would require
$\lambda_1^n=-|c_1|/c_1$. This can happen at most once, since
$\lambda_1$ is not a root of unity. The height identity
$n h(\lambda_1)=h(-|c_1|/c_1)$ bounds that index effectively.

For the other indices, Baker's Theorem in the form due to A.~Baker
and G.~W\"ustholz gives an inverse-polynomial lower bound on $d_n$.
Since $\sin(d_n/2)\geq d_n/\pi$, the same is true of the main
term. We can therefore compute an index beyond which this term
exceeds $|r(n)|$, which decays exponentially. Only a finite initial
segment remains to be checked.

\paragraph{The torus case: five dominant roots.} At order~$5$ with
five dominant roots there are no non-dominant roots at all, so
that $r(n)$ vanishes identically and
\[
\frac{u_n}{\rho^n} \;=\; c \,+\, c_1 \lambda_1^{\,n} +
\overline{c_1}\, \overline{\lambda_1}^{\,n} \,+\, c_2
\lambda_2^{\,n} + \overline{c_2}\, \overline{\lambda_2}^{\,n}
\;=\; c + h\bigl(\lambda_1^{\,n}, \lambda_2^{\,n}\bigr)
\]
where each argument of the real-valued function $h$ lies on the
unit circle. Can we vary the two arguments independently? If, for
example, $\lambda_2=\lambda_1^2$, every pair we visit has the form
$(z,z^2)$. Minimizing over all pairs of points on the two circles
could then give the wrong answer.

In general, each relation $\lambda_1^a\lambda_2^b=1$ with
$a,b\in\mathbb Z$ imposes the equation $z_1^a z_2^b=1$ on the
pairs we visit. Masser's theorem\index{Masser's theorem}~\cite{Masser-1988} lets us compute
a finite basis of these relations. Let $T$ be the set of pairs
on the unit circles satisfying the corresponding equations.\index{multiplicative relations}\index{torus}
Kronecker's theorem\index{Kronecker's theorem!on dense orbits}\index{orbit closure} tells us that the orbit is dense in $T$, and
so is every tail of the orbit.

If $c+h$ is negative anywhere on $T$, continuity makes it negative
throughout a neighborhood of that point in $T$. Every tail visits
this neighborhood. Otherwise all terms are non-negative. Thus
both questions amount to testing $c+h\geq 0$ on $T$. Writing each
$z_i$ in real and imaginary parts gives a fixed number of real
variables, so Renegar's quantifier-elimination procedure\index{quantifier elimination}
applies in polynomial time~\cite{Renegar-1992}.

\paragraph{Complexity.} For Ultimate Positivity the computations above, including the
multiplicative relations, the tests over the reals, and the bounds
from Baker's Theorem, take polynomial time at orders up to~$5$.
Where does the extra cost of Positivity in
Theorem~\ref{ch3:thm:positivity-order5} come from?

Suppose the answer to Ultimate Positivity is yes. We now have a
bound $N$ beyond which no term is negative. Although $N$ can be
exponential in the input length, writing down a single index
$n\leq N$ takes only polynomially many bits. So to disprove
Positivity we can guess such an index and check that $u_n<0$.
Repeated squaring of the matrix in
Section~\ref{ch3:sec:lrs:matrix} gives a small arithmetic circuit
for $-u_n$ after clearing denominators by a positive factor. Asking
whether its output is positive is precisely a $\mathsf{PosSLP}$
query (Section~\ref{ch3:sec:prelim:complexity}).

If Ultimate Positivity fails, no guess is needed. This puts the
complement of Positivity in $\NP^{\mathsf{PosSLP}}$. Since
$\mathsf{PosSLP}$ lies in the Counting
Hierarchy~\cite{AllenderBurgisserKjeldgaardPedersenMiltersen-2009},
so does Positivity, and the hierarchy is contained in $\PSPACE$.

\paragraph{The order-6 barrier.} At order~$6$ a new configuration
appears, in which $A(n)$ and $C_1(n)$
in~\eqref{ch3:eq:positivity-normal-form} are \emph{both}
non-constant (linear) polynomials---as happens when the
characteristic roots are a real number and a complex-conjugate
pair, all of the same modulus and each of multiplicity two. The two growing terms can nearly cancel, and the analysis above
no longer applies. In Section~\ref{ch3:sec:positivity:hardness},
sequences of this form show that deciding either Positivity
Problem at order~$6$ would resolve longstanding open problems
in Diophantine approximation.

\subsection{The Simple Case}
\label{ch3:sec:positivity:simple}

For simple LRS, the state of the art reaches considerably
further~\cite{OuaknineWorrell-2014a,OuaknineWorrell-2014c}.

\begin{theorem}
\label{ch3:thm:simple-positivity-9}\index{Positivity Problem!simple sequences}\index{Ultimate Positivity Problem!simple sequences}
The Positivity Problem is decidable for simple LRS of order at
most~$9$, with complexity in $\co\NP^{\mathsf{PosSLP}}$, as in
Theorem~\ref{ch3:thm:positivity-order5}. The Ultimate Positivity
Problem is decidable for simple LRS of arbitrary order, in
polynomial space, and in polynomial time for each fixed order.
\end{theorem}

The contrast between the two halves of the theorem is striking:
Ultimate Positivity is settled unconditionally at \emph{all}
orders, whereas Positivity proper remains open beyond order~$9$.

\paragraph{Ultimate Positivity at all orders.} Let $\bm{u}$ be a
non-zero, simple, non-degenerate LRS\@. By
Proposition~\ref{ch3:prop:no-pos-dominant} we may assume a
positive real dominant root $\rho$, and normalizing as
in~\eqref{ch3:eq:positivity-normal-form} we write
\[
\frac{u_n}{\rho^n} \;=\; c \;+\; h\bigl( \lambda_1^{\,n}, \ldots,
\lambda_k^{\,n} \bigr) \;+\; r(n),
\]
where $h$ is linear in its arguments and their conjugates and $r(n)$
decays exponentially. Simplicity ensures that the coefficients
of $h$ are constant. As in Section~\ref{ch3:sec:positivity:low-orders},
Masser's theorem~\cite{Masser-1988} gives the multiplicative
relations among the $\lambda_i$. These define a closed subgroup\index{multiplicative relations}\index{orbit closure}\index{torus}
$T$ of the product of $k$ unit circles. By Kronecker's theorem
every tail of the orbit is dense in $T$.

Renegar's procedure tells us whether the minimum of $c+h$ on $T$
is positive, negative, or zero. A positive minimum eventually
exceeds $|r(n)|$. A negative minimum gives a whole neighborhood
on which $c+h$ stays below some fixed negative number, and the
orbit visits it infinitely often. Only when the minimum is zero
can an arbitrarily small error matter. In this case the dominant
part
\[
w_n \;:=\; \rho^n \bigl( c + h(\lambda_1^{\,n}, \ldots,
\lambda_k^{\,n}) \bigr)
\]
is non-negative. How close to zero can it get? A growth theorem\index{growth theorem for simple LRS}
of J.-H.~Evertse and of A.~J.~van der Poorten and
H.~P.~Schlickewei~\cite{Evertse-1984,vanderPoortenSchlickewei-1991}
says that, for a non-zero $\bm w$ as above and any
$0<\varrho<\rho$, we eventually have $|w_n|>\varrho^n$.

Choose $\varrho$ larger than the modulus of every non-dominant
root but smaller than $\rho$. Every term of the tail then grows more slowly in absolute value
than $\varrho^n$. Eventually
$|\rho^n r(n)|<\varrho^n<w_n$, so $u_n>0$.

\paragraph{Effective versus ineffective.} The procedure decides Ultimate Positivity without computing an
index from which all terms are non-negative. The growth theorem
guarantees that $w_n$ eventually dominates the tail, but its known
proofs use the Subspace Theorem\index{Subspace Theorem} (in Schlickewei's $p$-adic form)
and provide no bound on when this happens. Such a bound would
also decide Positivity: one would only need to check the remaining
finite initial segment. For simple LRS of order~$10$, this would
in turn settle the Skolem Problem at order~$5$, by the reduction
in the next subsection.
The order-$9$ Positivity result
of~\cite{OuaknineWorrell-2014a} instead uses effective bounds
from Baker's Theorem, much as in
Section~\ref{ch3:sec:positivity:low-orders}. The arguments that
make those bounds applicable have not been extended beyond
order~$9$.

On the lower-bound side, both problems for simple LRS admit a
polynomial-time reduction from $\forall\mathbb{R}$, the decision
problem for the universal theory of the
reals~\cite{OuaknineWorrell-2014c}. The latter is $\co\NP$-hard
and contained in $\PSPACE$, so that Ultimate Positivity for
simple LRS is pinned between $\forall\mathbb{R}$ and $\PSPACE$.

\subsection{Diophantine Hardness}
\label{ch3:sec:positivity:hardness}

Deciding Positivity or Ultimate Positivity at order~$6$ would\index{Diophantine approximation}
allow us to compute certain constants measuring how well
transcendental numbers can be approximated by
rationals~\cite{OuaknineWorrell-2014b}. Such constants are not
currently known even for individual numbers in the family below.

Fix a real number $x$ and think of $c>0$ as an error allowance.
We ask how small we can make $c$ in the inequality
\[
  \left|x-\frac{n}{m}\right|<\frac{c}{m^2},
  \qquad n\in\mathbb Z,\quad m=1,2,\ldots.
\]
If we want just one solution, the infimum of the admissible
values of $c$ is the \emph{(homogeneous) approximation
type}\index{approximation type} $L(x)$, in the terminology of
J.~C.~Lagarias and J.~O.~Shallit~\cite{LagariasShallit-1997}.
If we insist on infinitely many solutions, the corresponding
infimum is the \emph{Lagrange constant}\index{Lagrange constant}
$L_\infty(x)$. In particular $L(x)\leq L_\infty(x)$. Almost every real number has $L_\infty(x) = L(x) = 0$,
by a classical result of A.~Ya.~Khinchin, but the numbers with
$L_\infty(x) > 0$---the \emph{badly approximable}\index{badly approximable number} numbers---form
an uncountable class; Hurwitz's theorem gives
$L_\infty(x) \leq 1/\sqrt{5}$ for every irrational $x$, with
equality at the golden ratio, and a theorem of A.~Markov places
$L_\infty(x) \in [0, 1/3]$ for every transcendental~$x$.
Determining these constants for specific numbers of interest is
notoriously difficult: it is, for instance, a longstanding open
problem whether $L_\infty(\pi)$ equals $0$, or $1/3$, or lies
somewhere in between.

Now let
\[
\mathcal{T} \;:=\; \left\{ \frac{\arg(p + qi)}{2\pi} \;:\;
p, q \in \mathbb{Q}, \; p^2 + q^2 = 1, \; pq \neq 0 \right\},
\]
a countable dense subset of $(-1/2,1/2)$. Why is each
$t\in\mathcal T$ transcendental? If $t$ were rational,
$p+qi=e^{2\pi i t}$ would be a root of unity in $\mathbb Q(i)$.
The only ones are $\pm1$ and $\pm i$, all excluded by $pq\ne0$.
If $t$ were algebraic and irrational, the Gelfond--Schneider
theorem would make $e^{2\pi i t}$ transcendental, since it is a
value of $(-1)^{2t}$. Yet $p+qi$ is algebraic.

Even for a single $t$ in this family, we do not know how to
compute its Lagrange constant or its approximation type.

\begin{theorem}
  \label{ch3:thm:positivity-hardness}\index{Positivity Problem!Diophantine hardness}\index{Ultimate Positivity Problem!Diophantine hardness}
  \
\begin{enumerate}
\item If the Ultimate Positivity Problem is decidable for integer
LRS of order~$6$, then the Lagrange constant $L_\infty(t)$ is
uniformly computable from the rational point $p+qi$ determining
$t \in \mathcal{T}$.
\item If the Positivity Problem is decidable for integer LRS of
order~$6$, then the approximation type $L(t)$ is uniformly computable from the rational point $p+qi$ determining
$t \in \mathcal{T}$.
\end{enumerate}
\end{theorem}

Here uniform computability means that there is a \emph{single}
algorithm that, given the rational point $p + qi$ determining
$t \in \mathcal{T}$ together with a rational $\varepsilon > 0$,
outputs a rational number within $\varepsilon$ of the constant in
question. To see why uniformity matters, suppose that
every one of these constants were algebraic. Each could then be
computed to any desired accuracy if we knew its minimal polynomial
and an interval isolating it from the other roots. We would still
need a way of obtaining the right constant from the point $p+qi$
we are given. Partial converses also
hold, so that at
order~$6$ even proofs of \emph{undecidability} would have
substantial Diophantine consequences; and analogous hardness
results can be formulated in terms of \emph{inhomogeneous}\index{Diophantine approximation!inhomogeneous}
Diophantine approximation~\cite{OuaknineWorrell-2014b}.

To see the connection in Theorem~\ref{ch3:thm:positivity-hardness},
given
$t = \theta/2\pi \in \mathcal{T}$ and a positive rational $r$,
consider
\[
u_n \;=\; r \sin (n\theta) - n \bigl( 1 - \cos (n\theta) \bigr),
\qquad
v_n \;=\; -r \sin (n\theta) - n \bigl( 1 - \cos (n\theta) \bigr).
\]
These are rational LRS of order~$6$, with characteristic roots
$1$, $e^{i\theta}$, and $e^{-i\theta}$, each of multiplicity
two---the very configuration identified in
Section~\ref{ch3:sec:positivity:low-orders} as the order-$6$ barrier.
How does the square of the denominator enter the picture?
For $n\geq 1$, let $\delta_n$ be the distance from $nt$ to the
nearest integer. Then $2\pi\delta_n$ is the distance from
$n\theta$ to the nearest multiple of $2\pi$. Using the half-angle
formulas and $0<\delta_n<1/2$, we get
\[
  \max(u_n,v_n)>0
  \quad\Longleftrightarrow\quad
  \tan(\pi\delta_n)<r/n
  \quad\Longleftrightarrow\quad
  n\delta_n<\frac{n}{\pi}\arctan(r/n).
\]
If $\ell$ is the nearest integer to $nt$, the left side of the
last inequality is $n^2|t-\ell/n|$. The right side tends to $r/\pi$
from below.

We can clear denominators by a positive scaling as in
Section~\ref{ch3:sec:intro}. This preserves signs and order.
If $r/\pi<L_\infty(t)$, the inequality can therefore hold only
finitely often. If $r/\pi>L_\infty(t)$, choose $c$ strictly
between them. Infinitely often $n\delta_n<c$, and eventually the
right side exceeds $c$. Thus testing Ultimate Positivity of both
$\langle -u_n\rangle$ and $\langle -v_n\rangle$ tells us on
which side of $r/\pi$ the constant lies, allowing equality on
either side. Varying $r$ narrows the interval as much as we please.

For $L(t)$, we care even about a single success. Choose a suffix
on which the right side is within a prescribed tolerance of
$r/\pi$. A Positivity test on each negated sequence over this
suffix tells us whether the inequality ever holds there. If it
does, the infimum over the suffix is at most $r/\pi$. If it does
not, that infimum is at least $r/\pi$ minus the tolerance. We can approximate
the minimum over the finite prefix directly. Taking the smaller
of the two infima and varying $r$ and the tolerance gives
$L(t)$ to any prescribed accuracy.
The two sequences used here are non-simple. For simple LRS of
order~$6$, both problems are decidable by
Theorem~\ref{ch3:thm:simple-positivity-9}.
To obtain the examples of Section~\ref{ch3:sec:examples:pos6}, take
$e^{i\theta}=(-7+24i)/25$ and $r=1/C$, with $C=25$ or $10^{20}$.
Multiplying $-v_n$ by $C\cdot25^n$ clears the denominators.

\paragraph{Simple LRS at order 10.} For simple LRS, no
Diophantine-hardness reduction of the above kind is known. What is
known is that the techniques underlying
Theorem~\ref{ch3:thm:simple-positivity-9} break down at
order~$10$, and that one can exhibit concrete simple LRS of
order~$10$ whose positivity no current technique appears able to
settle; we present such a hard instance in
Section~\ref{ch3:sec:examples:order10}. There is, moreover, the
following reduction, showing that decidability of Positivity for
simple LRS of order~$10$ would resolve the outstanding case of the
Skolem Problem at order~$5$.

\begin{theorem}
\label{ch3:thm:simple-pos-10-skolem-5}
The Skolem Problem for LRS of order at most~$5$ Turing-reduces to\index{Skolem Problem!reduction to Positivity}
the Positivity Problem for simple LRS of
order~$10$~\cite[Theorem~3.2.6]{Nieuwveld-2025}.
\end{theorem}

An earlier reduction used order~$14$
in place of order~$10$~\cite{OuaknineWorrell-2014a}. By the analysis of
Section~\ref{ch3:sec:skolem:lowdegree}, the outstanding case of
the Skolem Problem at order~$5$ concerns simple integer LRS of the
form $u_n = w_n + b\, r^n$, where the dominant part $w_n$
comprises the contributions of two complex-conjugate pairs of
roots of common modulus $\rho$, and $r$ is real with
$|r| < \rho$.
In this configuration, $r$ is an integer and $b$ is rational
(see the proof of Theorem~3.2.6 in~\cite{Nieuwveld-2025}); hence
$\bm{w}$ is a rational LRS\@. The auxiliary sequences below are
therefore rational too, so that the order-$10$ oracle applies.
If $u_n=0$, then $w_n^2=b^2r^{2n}$. We can rule out such a
cancellation as soon as we can prove that $w_n^2$ is larger.
Choose a rational $s$ with $r^2<s<\rho^2$. The growth theorem
in the preceding subsection tells us that $w_n^2\geq s^n$ for
all sufficiently large $n$. We need to know when.

Here the Positivity oracle helps. Ask it whether $w_n^2-s^n$
is non-negative for every $n\geq j$, trying $j=0,1,2,\ldots$
in turn. To count the roots, note that the four roots contributing to $w_n$
give at most ten pairwise products when we allow repetition.
Two of these coincide, since each conjugate pair has product
$\rho^2$. The new term $-s^n$ adds just one root. Thus each
question concerns a suffix of a simple LRS of order at most~$10$. The growth theorem guarantees that eventually the
answer will be yes. We can also compute when $s^n>b^2r^{2n}$,
since $r^2/s<1$. Beyond both bounds we have
$w_n^2\geq s^n>b^2r^{2n}$, which rules out $u_n=0$. It remains
to test the earlier terms.

The same trick makes the growth theorem of
Section~\ref{ch3:sec:positivity:simple} effective for non-zero, simple,
non-degenerate LRS if we have a Positivity oracle. Even for real
algebraic inputs, an oracle for simple integer LRS suffices, by
Theorem~\ref{ch3:thm:algebraic-positivity}. The proof of that theorem
uses only the fact that the growth bound eventually holds. Knowing
\emph{when} it holds also helps us answer model-checking questions
(Section~\ref{ch3:sec:related})~\cite{KarimovKelmendiNieuwveldOuaknineWorrell-2023}.

\section{Worked Examples}
\label{ch3:sec:examples}

We begin with the Fibonacci sequence, which illustrates both
separation bounds and algebraic invariants. We then give several
proofs of zero-freeness for an LRS of order~$3$. We end with three
instances of the Positivity Problem, two of order~$6$ and one of
order~$10$. We can settle only the first of the three.

\subsection{Fibonacci, Revisited}
\label{ch3:sec:examples:fibonacci}

Recall the closed form of the Fibonacci sequence\index{Fibonacci sequence}, with
$\varphi = (1+\sqrt{5})/2$ and
$\tilde{\varphi} = (1-\sqrt{5})/2$:
\[
f_n \;=\; \frac{1}{\sqrt{5}} \varphi^n
       \,-\, \frac{1}{\sqrt{5}} \tilde{\varphi}^{\,n}.
\]
The Fibonacci sequence is non-degenerate---the quotient
$\varphi / \tilde{\varphi} = -\varphi^2$ has modulus greater
than~$1$, and is therefore not a root of unity---and admits the
unique zero $f_0 = 0$. The Skolem
Problem for $\bm{f}$ is therefore settled by inspection.

An Archimedean separation bound follows directly: since
$\varphi^n > 1 > |\tilde{\varphi}|^{\,n}$ for all $n \geq 1$, we
have
\[
|f_n| \;\geq\; \frac{\varphi^n - |\tilde{\varphi}|^{\,n}}{\sqrt{5}}
\;>\; 0 \qquad (n \geq 1),
\]
which is a separation-bound certificate of zero-freeness
on the tail $\{1, 2, 3, \ldots\}$. 

The bi-infinite completion of $\bm{f}$,
\[
\langle \ldots, 5, -3, 2, -1, 1, 0, 1, 1, 2, 3, 5, \ldots \rangle,
\]
has just one zero, at $n=0$. Now start one place later,
with $1,1,2,3,5,\ldots$. Can we prove that this sequence is
zero-free by working modulo some $m$?

Consider the pair $(f_{n+1},f_n)$. Each step takes $(x,y)$ to
$(x+y,x)$, and we can undo it by taking $(s,t)$ to $(t,s-t)$.
Modulo $m$ there are only $m^2$ pairs, so we must eventually
return to $(1,0)$. If this first happens after $P$ steps, then
$f_P,f_{2P},f_{3P},\ldots$ are all divisible by $m$. Even in the
shifted sequence, every modulus sees the ghost of $f_0=0$.

\paragraph{The Fibonacci dynamical system and an algebraic invariant.} In
the matrix formulation of Section~\ref{ch3:sec:lrs:matrix}, with the two coordinates in reverse order, the
Fibonacci sequence arises by iterating the companion matrix
$A := \begin{pmatrix} 1 & 1 \\ 1 & 0 \end{pmatrix}$ on the
initial vector $\bm{v}_0 = (1, 0)^{\top}$: the resulting orbit
consists of the pairs $(f_{n+1}, f_n)$ of consecutive Fibonacci
numbers. Now consider the plane algebraic curve
\[
I \;:\; (x^2 - xy - y^2 - 1)(x^2 - xy - y^2 + 1) \;=\; 0,
\]
the union of the two hyperbolas $x^2-xy-y^2=\pm1$ in
Figure~\ref{ch3:fig:invariant}. Put
$Q(x,y)=x^2-xy-y^2$. One step of the recurrence gives
\[
  Q(x+y,x)=(x+y)^2-(x+y)x-x^2=-Q(x,y).
\]
Since $Q(1,0)=1$, the orbit alternates between the two
hyperbolas. The formula $Q(f_{n+1},f_n)=(-1)^n$ is
Cassini's identity\index{Cassini's identity}\index{algebraic invariant!Fibonacci sequence}. Here we found an algebraic invariant by hand.
Section~\ref{ch3:sec:certificates:semialgebraic} explains how
to compute the strongest one in general~\cite{HrushovskiOuakninePoulyWorrell-2023}.

For instance, could the orbit ever reach the origin? We can
answer immediately. The origin lies on neither hyperbola.
The same reasoning works for any target $T$ disjoint from $I$.
If $T$ is given by polynomial equations and inequalities, we
can test disjointness by quantifier elimination over the reals.
If $T$ meets $I$, we learn nothing from this test alone.

To see the link with Skolem, suppose $T$ is defined
by polynomial equations $P_1=\cdots=P_k=0$ with rational coefficients. The orbit hits $T$
exactly when the sequence
\[
  P_1(f_{n+1},f_n)^2+\cdots+P_k(f_{n+1},f_n)^2
\]
has a zero. This is an LRS by closure under sums and
products~\cite{LucaOuaknineWorrell-2022b}. If we also allow
inequalities, the target may be any semialgebraic set. Since
our matrix $A$ is diagonalizable, we can then reduce the question
of avoiding $T$ to finitely many instances of
Positivity~\cite{KarimovKelmendiNieuwveldOuaknineWorrell-2023}.
We return to such questions in Section~\ref{ch3:sec:related}.

\begin{figure}
\centering
\begin{tikzpicture}[scale=0.5]
  \draw[->] (-5,0) -- (14.5,0);
  \draw[->] (0,-5) -- (0,9.5);
  \draw[red, thick, smooth, domain=-5:8.6, samples=140]
    plot ({(\x + sqrt(5*\x*\x + 4))/2}, {\x});
  \draw[red, thick, smooth, domain=-3:8, samples=120]
    plot ({(\x - sqrt(5*\x*\x + 4))/2}, {\x});
  \draw[red, thick, smooth, domain=-5:14, samples=160]
    plot ({\x}, {(-\x + sqrt(5*\x*\x + 4))/2});
  \draw[red, thick, smooth, domain=-5:3, samples=100]
    plot ({\x}, {(-\x - sqrt(5*\x*\x + 4))/2});
  \foreach \px/\py in {1/0, 1/1, 2/1, 3/2, 5/3, 8/5, 13/8}
    \fill[blue] (\px,\py) circle (4.5pt);
  \node[red, anchor=west] at (12.2,9.0) {$I$};
\end{tikzpicture}
\caption{The orbit of $(1,0)$ under the Fibonacci companion
matrix $A$ (blue points: pairs of consecutive Fibonacci numbers)
remains on the algebraic invariant $I$, the union of two
hyperbolas that $A$ maps onto one another.}
\label{ch3:fig:invariant}
\end{figure}

\subsection{An Order-3 Example: Baker at Work}
\label{ch3:sec:examples:order3}

For our second example, let $\bm{u}$ be the LRS defined by the exponential-polynomial formula
\[
    u_n = 25 (4+3i)^n+25(4-3i)^n - 24 \cdot 3^n.
\]
The three characteristic roots $4+3i$, $4-3i$, and $3$ are
distinct, so $\bm{u}$ is simple; it is also non-degenerate.
The initial terms of $\bm{u}$ are $(u_0,u_1,u_2) = (26, 128, 134)$, and $\bm{u}$ obeys the linear recurrence
\[
    u_{n+3} = 11u_{n+2} -49u_{n+1} + 75u_n.
\]

\paragraph{Using Baker's Theorem.} The roots\index{Baker's Theorem!worked example} $4+3i$ and $4-3i$ have modulus~$5$, so they dominate
the third root~$3$.

The first three terms are non-zero. Suppose $u_n=0$ for some
$n\geq3$. Then $25(4+3i)^n+25(4-3i)^n=24\cdot3^n$.
Dividing by $25(4-3i)^n$ and taking absolute values gives
\begin{equation}\label{ch3:eq:order3-baker}
    \left|-\left(\frac{4+3i}{4-3i}\right)^n-1\right| = \frac{24}{25} \left(\frac{3}{5}\right)^n,
\end{equation}
where the left-hand side is the distance from $\lambda^n$ to
$-1$ in the complex plane, with $\lambda=(4+3i)/(4-3i)$.
Since $|\lambda|=1$, we can estimate this distance by comparing
angles. Choose the odd multiple $(2k+1)\pi$ nearest to
$n\arg\lambda$. The two angles differ by at most $\pi$.
Also $|\arg\lambda|\leq\pi$, so $|2k+1|\leq n+1$.
To apply Theorem~\ref{ch3:thm:baker}, multiply the difference
of the angles by $i$ and write it as
\[
    \Lambda \;:=\; n \log \lambda \,-\, (2k+1) \log(-1),
\]
where $\log$ denotes the principal branch, so that
$\log \lambda = i \arg \lambda$ and $\log(-1) = i\pi$. Since
$\lambda$ is not a root of unity we have $\lambda^n \neq -1$, hence
$\Lambda \neq 0$, and Theorem~\ref{ch3:thm:baker}---applied to the
two logarithms $\log \lambda$ and $\log(-1)$ with integer
coefficients $n$ and $-(2k+1)$---yields
$|\Lambda| \geq (n+1)^{-C}$ for an effectively computable
constant $C>0$. On the other hand, the elementary inequality
$|e^{iy} - 1| = 2\,|\sin(y/2)| \geq 2|y|/\pi$, valid for
$|y| \leq \pi$, gives
\[
    \left| -\left(\frac{4+3i}{4-3i}\right)^n - 1 \right|
    \;=\; \bigl| e^{\Lambda} - 1 \bigr|
    \;\geq\; \frac{2}{\pi}\, |\Lambda|.
\]
Combining the above with~\eqref{ch3:eq:order3-baker}, we see that $u_n = 0$ implies
\[
   \frac{24}{25} \left(\frac{3}{5}\right)^n \geq \frac{2}{\pi} (n+1)^{-C}.
\]
This inequality holds only for $n$ below an effectively computable
threshold; testing whether $u_n = 0$ for each $n$ below that
threshold then decides the Skolem Problem for $\bm{u}$.

\paragraph{Using $p$-adic Baker.}
The choice of prime ideal\index{Baker's Theorem!p-adic version@$p$-adic version} in $\mathbb Z[i]$ matters. At $(7)$, for example, all three roots have absolute value~$1$, so there
is no smaller term to put on the right-hand side. The same
happens at $(4+i)$ and at every prime ideal that does not
divide the product $75$ of the three roots.

Try $\mathfrak p=(3)$. Both $4+3i$ and $4-3i$ are units
at $\mathfrak p$, whereas $3^n$ tends to zero in the $3$-adic
absolute value. If $u_n=0$, the first two terms must therefore
cancel to high precision. More precisely, we must have
\[
    v_3\big(25 (4+3i)^n+25(4-3i)^n \big) = v_3(24 \cdot 3^n) = 1 + n.
\]
Dividing once more by $-25(4-3i)^n$, which has $3$-valuation
$0$,\footnote{Here the valuation function $v_3$ is considered
  over the domain $\mathbb{Q}(i)$.}
we obtain $v_3(-\lambda^n-1)=1+n$ for the same $\lambda$
as before. But the valuation can grow at most logarithmically. Since
$\lambda$ is not a root of unity, $-\lambda^n-1\ne0$.
We can therefore apply Theorem~\ref{ch3:thm:baker-padic}
to $-1$ and $\lambda$ with exponents $1$ and $n$. It gives a
computable constant $C>0$ such that, for $n\geq3$,
\[
    v_3\bigl(-\lambda^n - 1\bigr) \;<\; C\log n.
\]
Hence, $u_n = 0$ would imply that $1 + n < C\log n$, which again effectively bounds $n$. Thus, with this method we can also decide the Skolem Problem for $\bm{u}$.

\paragraph{Using modular arguments.}
In this example we can do much better. Since
$4\pm3i\equiv1\pmod3$, we get $u_n\equiv 25+25\equiv2\pmod3$\index{modular invariant!example}
for every $n\geq0$. Modulo~$5$ the first two terms disappear,
leaving $u_n\equiv-24\cdot3^n\not\equiv0\pmod5$. Either
calculation proves that the sequence is zero-free on $\mathbb N$.

Why do no other primes work? Running the recurrence backwards
one step gives $u_{-1}=0$. For any prime $p$ other than $3$
and $5$, the coefficient $75$ is invertible modulo $p$.
The recurrence is therefore periodic in both directions
modulo $p$, and the zero at $-1$ reappears infinitely often
at positive indices. At $3$ and $5$ we cannot even take the
next step backwards modulo the prime, since $u_{-2}=-158/75$.
For many other LRS, Baker's Theorem applies even though no
such short modular proof is available.

The modular proofs leave open what happens at negative
indices. We can settle those too by $2$-adic leapfrogging\index{p-adic leapfrogging@$p$-adic leapfrogging!examples}
(Section~\ref{ch3:sec:skolem:leapfrogging}) from the zero
at $-1$. Put $A=(4+3i)^4=-527+336i$. Then
\[
  u_{4n-1}=(4-3i)A^n+(4+3i)\overline A^{\,n}-8\cdot81^n.
\]
The three bases are all $1$ modulo $16$. For $n\ne0$ and
$X$ any of these bases, we have
\[
 X^n\equiv1+n(X-1)\pmod{2^{v_2(n)+7}}.
\]
Indeed, in the binomial series the term of degree $j\geq2$
contains $\binom nj=(n/j)\binom{n-1}{j-1}$ and $(X-1)^j$.
The term is therefore divisible by $2^{v_2(n)+4j-v_2(j)}$,
and $4j-v_2(j)\geq7$. This also works for
negative $n$, since the series then converges $2$-adically.

The constant terms cancel and the linear terms sum to
$-2848n=-89\cdot 2^5n$. The omitted terms each contain at least two more factors of $2$, so $v_2(u_{4n-1})=v_2(n)+5$.
Also $u_{4n}\equiv2\pmod4$. Finally, modulo $13$ the recurrence
repeats after twelve steps, with residues
\[
  0,11,4,12,7,10,4,1,6,5,5,0.
\]
No zero occurs at indices congruent to $1$ or $2$
modulo $4$. This leaves $-1$ as the only integer zero.

\paragraph{Positivity.}
Writing $4+3i = 5e^{i\theta}$, with
$\theta/\pi$ irrational (a consequence of non-degeneracy), we obtain that
\[
    u_n = 50 \cdot 5^n \cos(n\theta) -24 \cdot 3^n.
\]
As $\theta / \pi$ is irrational, the set $\{\cos(\theta n) : n \in \mathbb{N}\}$ is dense in $[-1,1]$. Therefore, $u_n$ will be negative for infinitely many $n$.

More interesting is the LRS $\bm{w}$ defined by
$w_n = u_n + c\cdot 5^n$, where $c$ is rational.
First, if $c < 50$, then by the exact same argument, $w_n$ will be negative for infinitely many $n \in \mathbb{N}$.
If $c > 50$, we have that 
\[
    w_n = 25 (4+3i)^n + 25(4-3i)^n +c \cdot 5^n - 24 \cdot 3^n \geq (c - 50)5^n - 24 \cdot 3^n,
\]
and so one can easily find a bound $N$ such that $w_n \geq 0$ for all
$n \geq N$, leaving finitely many initial indices to check directly.

At $c=50$ the lower bound we just used is negative for every
$n$. The difficulty is that $1+\cos(n\theta)$ can come
arbitrarily close to zero. To show that the contribution
$50\cdot5^n(1+\cos(n\theta))$ eventually exceeds $24\cdot3^n$,
we turn the sum of three powers into the square of a sum of
two. Choosing conjugate square roots, so that their product
is $5$, we get
\[
    (4+3i)^n+(4-3i)^n +2\cdot 5^n = \big(\sqrt{4+3i}^{\,n} + \sqrt{4-3i}^{\,n}\big)^2.
\]

For $n\geq2$, Baker's Theorem gives a lower bound of
$n^{-C}(\sqrt{5})^n$ on the absolute value of the sum inside
the square, for some effectively computable $C>0$.
Squaring, we find that $25n^{-2C}5^n$ eventually exceeds $24 \cdot 3^n$, with an effectively computable threshold, and so we can decide Positivity for the LRS $\bm{w}$.

\subsection{Two Positivity Examples of Order 6}
\label{ch3:sec:examples:pos6}

How long might we have to wait for the first negative term of an
integer LRS of order~$6$? In an example due to Tyler Wildberger\index{Positivity Problem!order 06@order-6 examples}\index{Wildberger's sequence},
the \emph{index} of this term has $69$ decimal digits.

Put $\gamma=-7+24i$ and consider the two sequences
\begin{equation}
\label{ch3:eq:pos6}
  u_n^{(C)} = Cn\bigl(25^n-\operatorname{Re}(\gamma^n)\bigr)
                +\operatorname{Im}(\gamma^n),
  \qquad C\in\{25,10^{20}\}.
\end{equation}
The choice $C=25$ gives Wildberger's example. Both sequences have
characteristic polynomial $(X-25)^2(X^2+14X+625)^2$, since the coefficients
of $25^n$, $\gamma^n$, and $\overline{\gamma}^{\,n}$ are all of degree
one in~$n$. It is easy to locate all the zeros. We have
$u_0^{(C)}=0$ and, since $\gamma^2\equiv\gamma\pmod{5}$,
$u_n^{(C)}\equiv-1\pmod{5}$ for all $n\geq 1$.

To see where a negative term might occur, write
\[
  \alpha=\frac{\arg\gamma}{2\pi}
         =\frac14+\frac{1}{\pi}\arctan\frac17,
  \qquad \delta_n^+=\lceil n\alpha\rceil-n\alpha.
\]
We have $\alpha\in\mathcal{T}$ (Section~\ref{ch3:sec:positivity:hardness}),
so $\alpha$ is irrational and $0<\delta_n^+<1$ for $n\geq 1$.
Here we measure the distance from $n\alpha$ to the next integer
above it, even when the nearest integer lies below it. Now
\[
  \frac{u_n^{(C)}}{25^n}
  = 2\sin(\pi\delta_n^+)
      \bigl(Cn\sin(\pi\delta_n^+)-\cos(\pi\delta_n^+)\bigr),
\]
and hence
\begin{equation}
\label{ch3:eq:pos6-sign}
  u_n^{(C)}<0
  \quad\Longleftrightarrow\quad
  \delta_n^+<\frac{1}{\pi}\arctan\frac{1}{Cn}.
\end{equation}
Thus a negative term gives us a very good rational approximation
to $\alpha$ \emph{from above}, since
\[
  0<\frac{\lceil n\alpha\rceil}{n}-\alpha
    <\frac{1}{\pi Cn^2}<\frac{1}{2n^2}.
\]
Write $\alpha=[0;a_1,a_2,\ldots]$. Its \emph{convergents}\index{continued fraction}\index{convergent of a continued fraction}
$p_j/q_j$ are the successive truncations $[0;a_1,\ldots,a_j]$,
starting with $p_0/q_0=0/1$. They lie alternately below and
above $\alpha$. By Legendre's Theorem\index{Legendre's Theorem}, the approximation we
have just found must, in lowest terms, be one of these
convergents. Since it lies above $\alpha$, its index $j$ is odd.

There is a small catch. The fraction $\lceil n\alpha\rceil/n$
need not be in lowest terms, so we know only that $n=kq_j$
and $\lceil n\alpha\rceil=kp_j$ for some integer $k\geq1$.
But then $0<p_j-q_j\alpha=\delta_n^+/k<1$, so
$\delta_{q_j}^+=\delta_n^+/k$. On replacing $n$ by $q_j$ in
\eqref{ch3:eq:pos6-sign}, the left-hand side can only decrease
and the right-hand side can only increase. Thus $u_{q_j}^{(C)}$
is negative too. To find the \emph{first} negative term, it
suffices to check the odd-indexed convergents.

For odd $j$ we measure the error in units of $1/q_j^2$ and
take its reciprocal. The larger the resulting number $M_j$,
the better the approximation. The standard continued-fraction identity
\[
  M_j := \frac{1}{q_j(p_j-q_j\alpha)}
       = [a_{j+1};a_{j+2},\ldots]+\frac{q_{j-1}}{q_j}
\]
gives $a_{j+1}<M_j<a_{j+1}+2$. By~\eqref{ch3:eq:pos6-sign},
\[
  u_{q_j}^{(C)}<0
  \quad\Longleftrightarrow\quad
  M_j>\frac{\pi}{q_j\arctan(1/(Cq_j))}.
\]
The threshold on the right decreases to $\pi C$ as $j$ increases.

\paragraph{The case $C=25$.}
Since $x-x^3/3<\arctan x<x$ for $x>0$, the threshold lies
between $25\pi$ and $78.6$. For odd $j<149$, the
largest value of $a_{j+1}$ is $a_{90}=55$. But $a_{150}=99$.
Thus the first negative term occurs at\index{Wildberger's sequence}
\[
  \thinmuskip=2mu
  q_{149}=927\,749\,601\,576\,164\,113\,377\,579\,318\,566\,021\,038\,628\,282\,292\,796\,874\,793\,041\,785\,596\,155\,201.
\]
Wildberger identified this index and supplied a
\href{https://github.com/TWildberger/skolem-spec-bridge}{Lean certificate}
for the sign of the term.

The next partial quotient\index{continued fraction} alone can be misleading. For instance,
$(a_{3241},a_{3242},a_{3243})=(5,78,1)$. Although $78<25\pi$,
we have $M_{3241}>78+\tfrac12+\tfrac16$, enough to make
$u_{q_{3241}}^{(25)}$ negative.

\paragraph{The case $C=10^{20}$.}
There are just
$9\,701$ convergents from above with denominator at most
$10^{10000}$, the last being $p_{19401}/q_{19401}$. Among these,\index{Positivity Problem!order 06@order-6 examples}
the largest value of $a_{j+1}$ is $a_{4726}=58\,439$.%
\footnote{To reproduce these calculations, use
$\pi=16\arctan(1/5)-4\arctan(1/239)$ and take the first $15\,000$
terms of each of the three arctangent series in the formula for
$\alpha$, truncating each term to $20\,100$ decimal places. An
error allowance of $15\,001\cdot 10^{-20100}$ per series covers
both the truncations and the alternating-series remainder. The
two rational endpoints of the resulting interval for $\alpha$
give identical partial quotients through $a_{19403}$.}
Thus $M_j<58\,441$ throughout, a long way short of $\pi C$.
We have proved that
\[
  u_n^{(10^{20})}>0 \qquad\text{for all } 1\leq n\leq 10^{10000}.
\]
Does this sequence ever have a negative term? We do not know.

Ultimate Positivity remains open even for Wildberger's sequence.\index{Wildberger's sequence}
Each convergent accounts for only finitely many negative terms,
since $\delta_n^+=k\delta_{q_j}^+<1$ bounds~$k$. So the question is
whether $M_j$ exceeds the threshold for infinitely many odd~$j$.

\subsection{An Order-10 Sequence at the Positivity Frontier}
\label{ch3:sec:examples:order10}

At the end of Section~\ref{ch3:sec:examples:order3} we used
Baker's Theorem to bound a sum of two exponentials away from zero
before squaring it. What happens if we start with four? Consider
the simple order-$10$ integer LRS\index{Positivity Problem!order 10@order-10 example}
\begin{equation}
\label{ch3:eq:order10-final}
u_n \;:=\; w_n^2 - 2^n,
\end{equation}
where
\[
w_n \;:=\; \bigl((1+2i)(2+3i)\bigr)^n + \bigl((1-2i)(2-3i)\bigr)^n
       \,+\, 2 \bigl((1-2i)(2+3i)\bigr)^n
       \,+\, 2 \bigl((1+2i)(2-3i)\bigr)^n.
\]
Equivalently, $\bm{u}$ satisfies the order-$10$ recurrence
\[
\begin{aligned}
u_{n+10} \;=\;{} & -u_{n+9} - 378 u_{n+8} + 749576 u_{n+7}
                  - 2333386 u_{n+6} + 55996590 u_{n+5} \\
              & - 205750047100 u_{n+4} + 856834394000 u_{n+3}
                + 13815580471875 u_{n+2} \\
              & + 20682499470546875 u_{n+1}
                - 41423825675781250 u_n,
\end{aligned}
\]
with initial values $u_0, u_1, \ldots, u_9$ given by 35, 574,
34592, 8999992, 115734548, 5682747424, 1837938758372,
13061285121472, 397924220049188, 290333397927490624.

\paragraph{The construction.} The building blocks are the four
Gaussian primes $1 \pm 2i$ and $2 \pm 3i$. Setting
$\lambda_1 := (1+2i)(2+3i) = -4+7i$ and
$\lambda_2 := (1+2i)(2-3i) = 8+i$, the four products of one prime
from each conjugate pair are $\lambda_1, \overline{\lambda_1},
\lambda_2, \overline{\lambda_2}$, all of modulus $\sqrt{65}$.
Squaring $w_n$ produces a simple LRS of order at most
$\binom{4+1}{2} = 10$, by the Hadamard-square\index{Hadamard square}\index{Positivity Problem!order 10@order-10 example} analysis of
Section~\ref{ch3:sec:lrs:closure}: its characteristic roots are
the pairwise products of the roots of $\bm{w}$, namely the eight
non-real Gaussian integers
\[
\lambda_1^2 = -33 - 56i, \quad \lambda_2^2 = 63 + 16i, \quad
\lambda_1 \lambda_2 = -39 + 52i, \quad
\lambda_1 \overline{\lambda_2} = -25 + 60i
\]
and their conjugates, together with
$\lambda_1 \overline{\lambda_1} = \lambda_2 \overline{\lambda_2}
= 65$: nine distinct roots, all of modulus $65$. The subtracted
exponential $2^n$ contributes the tenth root $2$; and as all ten
coefficients of the resulting exponential-polynomial
representation are non-zero, $\bm{u}$ is simple of order
exactly~$10$, with nine dominant roots and the single
non-dominant root~$2$. One checks as usual that $\bm{u}$ is
non-degenerate.

We can vary the example quite freely. Choose two Gaussian
primes $p_1,p_2$ of distinct odd norms, neither real nor purely
imaginary. Put $\lambda_1=p_1p_2$ and
$\lambda_2=p_1\overline{p_2}$. These have the same modulus.
Choose non-zero Gaussian integers $a_1,a_2$ of different moduli
and pair each term with its conjugate, giving
\[
  w_n=2\operatorname{Re}(a_1\lambda_1^n+a_2\lambda_2^n).
\]
Finally put $u_n=w_n^2+a\,r^n$, with non-zero integers $a,r$
such that $2\leq |r|<|\lambda_1|^2$. We want the last term
to be negative at least some of the time, so we take $a<0$
or $r<0$.

For~\eqref{ch3:eq:order10-final} we chose $p_1=1+2i$,
$p_2=2+3i$, $(a_1,a_2)=(1,2)$, and $(a,r)=(-1,2)$.
For a related construction see~\cite[Example~3.2.5]{Nieuwveld-2025}.

\paragraph{Ultimately positive; Positivity open.} All four roots of $\bm w$ have modulus $\sqrt{65}$.
Since $\bm w$ is simple and non-degenerate, the growth theorem\index{growth theorem for simple LRS}
of Section~\ref{ch3:sec:positivity:simple} gives
$|w_n|>(\sqrt{2})^n$ for all sufficiently large
$n$~\cite{Evertse-1984,vanderPoortenSchlickewei-1991}.
Squaring gives $u_n=w_n^2-2^n>0$. The same argument works
for the whole family. Choose $b$ with
$\sqrt{|r|}<b<|\lambda_1|$. Eventually
$w_n^2>b^{2n}>|a|\,|r|^n$.

How far do we have to go before this happens? The known proofs
of the growth theorem use the Subspace Theorem and give us no
way of computing such an index. Our example has precisely the
form $w_n^2-s^n$ used in the proof of
Theorem~\ref{ch3:thm:simple-pos-10-skolem-5}, with $s=2$.
A method for finding such indices for all the sequences in
that proof would settle Skolem at order~$5$. Conversely, if
we could decide Positivity for simple LRS, we could test
successive tails until we found one with no negative
terms~\cite{KarimovKelmendiNieuwveldOuaknineWorrell-2023}.

Direct computation confirms that
$u_n \geq 0$ for all $0 \leq n \leq 10^6$. 
If there is a negative term, there must be a last one.
We have no upper bound on its index, so we cannot tell how
much further to search.

\paragraph{Separation bounds and invariants.} Neither of the certificate methods available for Positivity
settles sequence~\eqref{ch3:eq:order10-final}.

\emph{Separation bounds.} To see why the coefficients matter,
suppose for a moment that all four exponentials in $w_n$ had
coefficient~$1$. Their sum would factor as
\[
\bigl((1+2i)^n + (1-2i)^n\bigr)
\bigl((2+3i)^n + (2-3i)^n\bigr).
\]
Each factor is a sum of just two exponentials, as in
Section~\ref{ch3:sec:examples:order3}. In each case the quotient
of the two bases is not a root of unity, so Baker's Theorem gives
a lower bound of $n^{-C}\sqrt{65}^{\,n}$ on the absolute value of
the product for $n \geq 2$, with $C>0$ effectively computable.
With coefficients $1,1,2,2$ we lose this factorization. We do not
know how to compute an index beyond which $|w_n| \geq \sqrt{2}^{\,n}$.

\emph{Semialgebraic invariants.} Could we prove non-negativity by finding a semialgebraic set\index{semialgebraic invariant!order-10 example}
that contains the initial point, is preserved by the recurrence,
and stays out of the half-space where the first coordinate is
negative? Applying the algorithm of~\cite{AlmagorChistikovOuaknineWorrell-2022}
(Theorem~\ref{ch3:thm:semialg-invariants}) gives a negative
answer. This rules out this particular kind of proof. It does
not give us a negative term.


\section{Related Problems and Frontiers}
\label{ch3:sec:related}

What changes if time runs continuously, or if we round the
result of each step? We first look at variants of this kind.
We then see how Skolem and Positivity arise in other areas of
computer science, and close with some open problems.

\subsection{The Skolem Problem in Other Settings}
\label{ch3:sec:related:other-settings}

So far we have considered LRS over fields of characteristic~$0$.
We now turn to other settings.

\paragraph{Positive characteristic.} In characteristic $p$, the zeros can
occur precisely at $1,p,p^2,\ldots$, as we saw in
Section~\ref{ch3:sec:lrs:nondeg}. These indices are easy to
recognize if we write them in base~$p$. Each consists of a
single $1$ followed by zero or more zeros.

H.~Derksen~\cite{Derksen-2007} proved that in characteristic $p$\index{Skolem Problem!positive characteristic}\index{zero set!positive characteristic}
a finite automaton can always recognize the base-$p$ expansions
of the zero indices of an LRS\@. Such a set is called
\emph{$p$-automatic}\index{p-automatic set@$p$-automatic set}. Derksen also gave a more precise description
of the possible zero sets, showing that they are \emph{$p$-normal}\index{p-normal set@$p$-normal set}.
For an LRS over $\overline{\mathbb F_p}(t)$ we can construct
the automaton. To decide Skolem we need only check whether an
accepting state can be reached from the initial state. Subsequent work of H.~Derksen and
D.~Masser~\cite{DerksenMasser-2015} extends the analysis to
multivariate exponential-polynomial equations over fields of
positive characteristic, giving an effective description of the solution set: in particular, given LRS
$u_1, \ldots, u_m$ over such a field, the set of tuples
$(k_1, \ldots, k_m)$ with $u_1(k_1) + \cdots + u_m(k_m) = 0$ is
effectively computable. The same paper shows, by way of contrast,
that in characteristic $0$ the existence of such a tuple is
\emph{undecidable} for LRS over the algebraic
numbers,\footnote{Derksen and Masser's undecidability proof makes use of
$m=557844$ distinct LRS, although that number could no doubt be drastically reduced.}
confirming a conjecture of L.~Cerlienco, M.~Mignotte, and
F.~Piras. Most recently, R.~Dong and
D.~Shafrir~\cite{DongShafrir-2026} have established the decidability
of the Skolem Problem over arbitrary finitely generated commutative
rings of positive characteristic, building on Derksen's framework
together with a recent result on solving linear equations over
powers of multiplicatively independent numbers.

\paragraph{Continuous-time analogues.} The sequence $(2n-1)^2$ has no zero at
an integer index. Let time vary continuously, though, and the
function $f(t)=(2t-1)^2$ vanishes at $t=1/2$.

In continuous time, a homogeneous linear differential equation
with constant coefficients takes the place of the recurrence.
We take the coefficients and initial data to be real algebraic
numbers.
In our example $f'''=0$. In general the solutions are exponential
polynomials. For a real-valued solution $f$, Continuous Skolem\index{Continuous Skolem Problem} asks
whether $f(t)=0$ for some real $t\geq0$, and Continuous Positivity\index{Continuous Positivity Problem}
asks whether $f(t)\geq0$ for every such $t$. The techniques
change too. The $p$-adic arguments we used for integer indices
give way to methods from real analysis and model theory,
including o-minimality.
Decidability and hardness results in the continuous setting appear
in~\cite{BellDelvenneJungersBlondel-2010,ChonevOuaknineWorrell-2016b,
  ChonevOuaknineWorrell-2016c,ChonevOuaknineWorrell-2023},
among others. Let us finally
mention~\cite{MajumdarOuakninePoulyWorrell-2020}, in which the authors
extend the algorithm synthesizing strongest algebraic invariants
of~\cite{HrushovskiOuakninePoulyWorrell-2018} to
the class of \emph{linear hybrid automata}\index{linear hybrid automaton}, which comprise both
discrete and continuous components.

\paragraph{Robust and pseudo-variants.} An error in the starting point and a small error at each step
have quite different effects.

In the first case, fix the recurrence and vary the initial values.
For example, does every starting point in a given ball yield
a non-negative sequence? We allow real algebraic numbers
for the coordinates of the center and for the radius. The radius matters. Asking whether
\emph{some} positive radius works is decidable. When the ball
is part of the input, even robust Positivity\index{Positivity Problem!robust variant} can lead to hard
questions in Diophantine approximation~\cite{AkshayBazilleGenestVahanwala-2024}.

In the second case, allow an error of size at most $\varepsilon$
at each step. Can we reach a given hyperplane this way, however
small we choose $\varepsilon>0$? This is the Pseudo-Skolem\index{Pseudo-Skolem Problem}
Problem, and it is decidable~\cite{DCostaKarimovMajumdarOuaknineSalamatiSoudjaniWorrell-2021}.
For a semialgebraic target, the corresponding Pseudo-Reachability\index{Pseudo-Reachability Problem}
Problem is decidable for diagonalizable
systems~\cite{DCostaKarimovMajumdarOuaknineSalamatiWorrell-2022}.

\paragraph{Rounding.} A different relaxation considers linear
dynamical systems in which the state is \emph{rounded} after each
application of the matrix, modeling finite-precision
implementations of linear loops. With rounding to a fixed
granularity, point-to-point reachability is\index{rounding!fixed granularity}
$\mathsf{PSPACE}$-complete for hyperbolic systems (those whose
matrix has no eigenvalue of modulus $1$)~\cite{BaierFunkeJantschKarimovLefaucheuxOuakninePoulyPurserWhiteland-2020}.
For several rounding rules, reachability is decidable
even with eigenvalues of modulus~$1$ if the matrix is already in
Jordan normal form. This qualification matters because a change of
basis can change the effect of rounding.

In floating-point arithmetic\index{rounding!floating-point arithmetic} a non-zero number is stored as a
string of significant digits (the mantissa) and an exponent.
For example, in $3.14\times10^5$ these are $3.14$ and $5$.
Here the mantissa has a fixed number of digits, but the exponent
can be arbitrarily large or small. Bounding both would leave only
finitely many states.

If both the matrix and the initial vector have non-negative entries, the mantissas eventually
repeat and the exponents change by fixed amounts over each
period~\cite{LefaucheuxOuakninePurserSharifi-2023}. This lets
us decide questions about the entire run, such as whether it
visits a given semialgebraic set infinitely often. More generally,
we can check $\omega$-regular properties of the sequence of
answers to such membership tests.

Without rounding, even non-negative matrices can encode Skolem
and Positivity. Allowing negative entries changes the picture
again. With floating-point rounding, point-to-point reachability becomes
undecidable. In exact arithmetic we can decide point-to-point
reachability in polynomial time~\cite{KannanLipton-1986}.

\subsection{Skolem and Positivity as Benchmarks}
\label{ch3:sec:related:benchmarks}

Many decision problems in theoretical computer science are
Skolem-hard or Positivity-hard. Here are some examples, expanding
on the connections mentioned in the introduction.

\paragraph{Reachability for linear dynamical systems.} Starting at $\bm x$, we visit
$\bm x,A\bm x,A^2\bm x,\ldots$ for a fixed rational matrix $A$.
Recall from Section~\ref{ch3:sec:lrs:matrix} that if $A$ is singular,
we check a finite initial segment separately before treating the
entries of $A^n$ as LRS\@.
The difficulty of deciding whether we reach a given target
depends on its shape. For a single point $\bm y$, this is the Orbit Problem\index{Orbit Problem}, decidable in
polynomial time~\cite{KannanLipton-1986}. Allowing parameters
already brings us up against difficulties familiar from
Skolem~\cite{BaierFunkeJantschKarimovLefaucheuxLucaOuakninePurserWhitelandWorrell-2021}.

Now take a subspace defined by equations $\bm w_i^\top\bm y=0$.
We need the sequences $\bm w_i^\top A^n\bm x$ to vanish
\emph{at the same index}. This is the Simultaneous Skolem\index{Subspace Orbit Problem}\index{Simultaneous Skolem Problem}
Problem of Section~\ref{ch3:sec:skolem:padic}. Reachability is
decidable for targets of dimension at most~$3$~\cite{ChonevOuaknineWorrell-2016}.
A more recent result allows the target dimension to grow
logarithmically with a suitable measure of the dimension of
the orbit. Allowing linear growth makes the problem
Skolem-hard~\cite{BacikVaronka-2026}.
The Polyhedron-Hitting Problem\index{Polyhedron-Hitting Problem}---does the orbit of $\bm{x}$ ever enter
a given polyhedron?---is decidable in restricted dimensions but
Skolem-hard in general~\cite{ChonevOuaknineWorrell-2015}. The
algebraic and semialgebraic model-checking frameworks\index{model checking}
of~\cite{LucaOuaknineWorrell-2022b,KarimovKelmendiNieuwveldOuaknineWorrell-2023}
cast a broad family of such reachability questions (and beyond) in a
unified setting and locate each relative to Skolem and Positivity
hardness. For a comprehensive treatment of the
model-checking problem for linear dynamical systems, we refer the
reader to the doctoral thesis of T.~Karimov~\cite{Karimov-2024}; see also~\cite{KarimovKelmendiOuaknineWorrell-2022}.

\paragraph{Loop termination and invariant synthesis.} Consider a loop\index{loop termination} that repeatedly
sets $\bm x$ to $A\bm x$ while $\bm w^\top\bm x\ne0$.
Starting from $\bm x_0$, the loop stops exactly when
$\bm w^\top A^n\bm x_0=0$ for some $n$. This is one way
Skolem arises in the study of termination~\cite{OuaknineWorrell-2015,KarimovLefaucheuxOuakninePurserVaronkaWhitelandWorrell-2022}.
For a linear loop we can compute the strongest algebraic
invariant (Section~\ref{ch3:sec:certificates:semialgebraic}).
For single-path polynomial programs the same task is
Skolem-hard~\cite{MullnerMoosbruggerKovacs-2024}.

\paragraph{Markov chains and probabilistic systems.} Suppose a Markov chain\index{Markov chain} starts in
state $i$. The probability of being in state $j$ after exactly
$n$ steps is the $(i,j)$ entry of the $n$-th power of its
transition matrix. Does this probability ever equal, say,
$1/2$? Subtracting $1/2$ gives an instance of Skolem. Conversely,
one can encode Skolem in reachability questions of this
kind~\cite{AkshayAntonopoulosOuaknineWorrell-2015,Vahanwala-2024}.

Skolem and Positivity also arise in model checking\index{model checking} the
sequence of probability distributions of a Markov
chain~\cite{AghamovBaierKarimovNieuwveldOuakninePiribauerVahanwala-2024}
and in stochastic shortest-path and threshold problems for
Markov decision processes\index{Markov decision process}~\cite{PiribauerBaier-2020,PiribauerBaier-2024}.

\paragraph{Petri nets and semi-Markov chains.}
Termination questions for certain classes of Petri nets\index{Petri net} are
Positivity-hard~\cite{AkshayChakrabortyDasJagannathSandeep-2017},
as is the `faster than' problem for one-action semi-Markov
chains~\cite{PedersenFijalkowBacciLarsenMardare-2018}.\index{semi-Markov chain}

\paragraph{Probabilistic program equivalence.} The universal
equivalence of probabilistic programs\index{probabilistic program equivalence} over finite fields, with
applications to differential privacy, has been shown by G.~Barthe,
C.~Jacomme, and S.~Kremer~\cite{BartheJacommeKremer-2022} to be
decidable in important fragments and undecidable in others, with
Positivity-style questions arising at the boundary.

\paragraph{Sequential decomposition.} Suppose we want to split a task into two stages, using the
output of the first as the input to the second. This leads to the \emph{sequential decomposition problem}\index{sequential decomposition problem} for
input/output relations~\cite{FriedLegayOuaknineVardi-2018,FriedLegayOuaknineVardi-2022}.
For relations given by finite automata the problem is
conjectured to be undecidable.
Consider the simpler task of encoding each word of a regular
language $L$ by a binary word of the same length and then recovering
the original word. If we drop the requirement that the encoder
and decoder be finite automata, we need only count. There are
$2^n$ possible codes of length $n$, so the task is possible exactly
when $L$ contains at most $2^n$ words of length $n$ for every $n$.

Take a deterministic automaton for $L$ and let $A_{ij}$ count
the letters taking state $i$ to state $j$. The entries of
$A^n$ count words of length $n$ taking one state to another.
In the row for the initial state, summing the entries
in the columns for accepting states gives
the number $c_n$ of words of length $n$ in $L$. We are asking
about Positivity of $2^n-c_n$. The converse reduction also
holds~\cite{FriedLegayOuaknineVardi-2022}.

\paragraph{Control theory and matrix semigroups.}
In sliding mode control\index{control theory} one asks whether a trajectory ever
reaches a given hyperplane~\cite{BlondelTsitsiklis-2000}.
For a discrete-time linear system this is a Skolem question.
Now suppose we can add a control vector at each step. Can we
steer the system from one given point to another? The problem
is Skolem-hard if the allowed controls form an affine subspace
together with the origin, and Positivity-hard if they form a
convex polytope~\cite{FijalkowOuakninePoulySousaPintoWorrell-2019}.

In the theory of matrix semigroups\index{matrix semigroup}, the following problem is
Turing-equivalent to Skolem~\cite{BellPotapovSemukhin-2021}.
Given three square integer matrices $A$, $B$, and $C$ of the
same size, do any non-negative integers $i$, $j$, and $k$
satisfy $A^iB^jC^k=0$?

\subsection{Open Problems}
\label{ch3:sec:related:open}

\paragraph{Skolem at order 5.} At order~$5$ one case remains. The\index{Skolem Problem!order 5}
sequence is simple and has four dominant roots, forming two
complex-conjugate pairs of the same modulus
(Section~\ref{ch3:sec:skolem:lowdegree}). Can we decide
Skolem in this case without assuming any conjectures?

The Exponential Local-Global Principle alone would suffice
at order~$5$~\cite{LiptonLucaNieuwveldOuakninePurserWorrell-2022}.
If we also assume the weak $p$-adic Schanuel Conjecture,
we can handle simple LRS of \emph{every} order
(Theorem~\ref{ch3:thm:simple-conditional}). A different
conjecture, the strengthened Cram\'er--Granville Conjecture
of Section~\ref{ch3:sec:skolem:large-zeros}, would settle
Skolem even for LRS with repeated roots. Proving any of
these conjectures would be a major advance in number theory.
In our view an unconditional solution at order~$5$ is the
most immediate challenge.

\paragraph{Positivity for simple LRS at order 10.} Decide
Positivity for simple LRS of order~$10$---for example, for the
concrete sequence~\eqref{ch3:eq:order10-final} of
Section~\ref{ch3:sec:examples:order10}. By
Theorem~\ref{ch3:thm:simple-pos-10-skolem-5}, decidability at
order~$10$ would also resolve the Skolem Problem at order~$5$.

\paragraph{Positivity at order 6.} Does the sequence
in~\eqref{ch3:eq:pos6} with $C=10^{20}$ have a negative term?
Does the one with $C=25$ have infinitely many?
For general LRS, decidability
of Positivity at order~$6$ would, by
Theorem~\ref{ch3:thm:positivity-hardness}, yield the
computability of Diophantine-approximation constants that have
resisted all attempts to date, and is accordingly not expected in
the near term. By contrast, no such barrier is known for simple
LRS at order~$10$, which is why the preceding challenge appears
more tractable.

\paragraph{Universal Skolem Sets.} A set of density one can still omit every square, for example.
The Universal Skolem Set of
Section~\ref{ch3:sec:skolem:large-zeros} has density one
unconditionally. The set $\mathcal S_1$ of
Section~\ref{ch3:sec:skolem:univ} would also have density one
under Martin's uniform Bateman--Horn conjecture.
Can we find a Universal Skolem Set whose missing indices are
both sparse and easy to describe? If we could dispense with
the exceptions altogether, we would have decided Skolem.

\paragraph{Complexity at low orders.} The Skolem Problem for LRS
of order at most~$4$ lies in $\co\RP$
(Theorem~\ref{ch3:thm:bow-corp}); whether the randomness can be
eliminated is open. (The known $\NP$-hardness applies only to LRS
of unbounded order, and so does not stand in the way.)

\medskip

\section{An Update from December 2026}
\label{ch3:sec:december}

On 7 December 2026, L.~Alp\"oge, an anonymous collaborator, and
Anthropic's Claude announced results that settle several of the
questions in Section~\ref{ch3:sec:related:open}. Their proofs are written in
Lean~\cite{AlpogeAnonymousClaude-2026-Skolem}.
A.~V.~Sutherland~\cite{Sutherland-2026} describes how he
independently checked the formal proofs.

\subsection{Which questions have been answered?}

\paragraph{Skolem.}
Given an integer LRS of \emph{any} order, we can now compute
its entire zero set\index{Skolem--Mahler--Lech Theorem!effective form}\index{Skolem Problem!decidability}\index{zero set!computation}. Recall what the Skolem--Mahler--Lech
Theorem (Theorem~\ref{ch3:thm:sml}) tells us. The zeros form
a finite union of arithmetic progressions and individual indices.
What was missing was a way to find them. We can now write down the
starting point and step of each progression and list all the
remaining indices, even when the characteristic polynomial has
repeated roots.

Clearing denominators as in Section~\ref{ch3:sec:intro} gives the
same result for rational LRS\@. Looking for zeros in $\langle u_n\rangle_{n\geq 0}$
and in $\langle u_{-n}\rangle_{n\geq 0}$ settles Bi-Skolem\index{Bi-Skolem Problem}. The norm construction of
Proposition~\ref{ch3:prop:algebraic-skolem} gives us all the zeros
of an algebraic LRS as well. And in the terminology of
Section~\ref{ch3:sec:skolem:univ}, $\mathbb N$ itself is a
Universal Skolem Set.\index{Universal Skolem Set}

\paragraph{The \texorpdfstring{$p$}{p}-adic Skolem Problem.}
On 11 December, OpenAI~\cite{OpenAI-padic-2026} announced a proof
of the full $p$-adic Schanuel Conjecture\index{p-adic Schanuel Conjecture@$p$-adic Schanuel Conjecture}
(Conjecture~\ref{ch3:conj:padic-schanuel}). Sutherland~\cite{Sutherland-padic-2026}
independently checked the formal proof. The algorithm of
Theorem~\ref{ch3:thm:padic-skolem} for finding all the $p$-adic
zeros\index{p-adic Skolem Problem@$p$-adic Skolem Problem} is therefore unconditional, as is the reduction of Skolem
to Bi-Skolem in Theorem~\ref{ch3:thm:schanuel-reduction}.
The Exponential Local-Global Principle remains open.

\paragraph{Twisted rational zeros.}
We can now find all the twisted rational zeros\index{twisted rational zero!computation} of a non-zero,
non-degenerate algebraic LRS\@. To see why, write such a zero
as $c/b$ in lowest terms, with $b>0$. Split the terms of the
twisted sum into groups, each with sum zero. Keep splitting
until no proper non-empty subsum within a group vanishes.
A term that vanishes on its own gives the polynomial equation
$Q_j(c/b)=0$. In each larger group, divide through by one of
the twists. Bilu et al.~\cite[Proposition~4.5 and Corollary~4.6]{BiluLucaNieuwveldOuaknineWorrell-2025}
give effective bounds on $b$ and on the orders of the remaining twists.

For each possible $b$, choose a $b$-th root $\mu_j$ of each
$\lambda_j$. We may take $\lambda_j^{c/b}=\mu_j^c$, since a
different choice merely changes the twist by a $b$-th root of
unity. Once we fix the twists, each group sum is an algebraic
LRBS in~$c$. We can now find all the integers $c$ coprime to $b$
at which every group sum vanishes. Trying the finitely many possible
groupings, denominators, and twists gives the full list of twisted
rational zeros.

This also answers a question from
Section~\ref{ch3:sec:skolem:padic}. Given an isolated zero $x$ of
$f_r$, how can we tell whether it is rational?\index{p-adic zero@$p$-adic zero!rationality} If it is, then
$a=Lx+r$ is on our list. For each candidate $a$, check whether
$(a-r)/L$ lies in the isolating disc and, if so, use the exact
test of Section~\ref{ch3:sec:skolem:leapfrogging} to see whether
$f_r$ vanishes there.

\paragraph{Positivity.}
For a simple LRS of any order\index{Positivity Problem!simple sequences} we can now decide whether
\emph{every} term is non-negative. Recall the gap in the argument
of Section~\ref{ch3:sec:positivity:simple}. We could already
tell whether a simple LRS had only finitely many negative terms.
If it did, how far would we have to look to find all of them?

Take a simple integer recurrence of order~$d$ with $a_0\ne 0$,
and let $H$ be the largest absolute value among its coefficients
and initial terms. Write $E_j(x)$ for the result of starting
with $x$ and applying $y\mapsto 2^y$ a total of $j$ times.
For example, $E_2(x)=2^{2^x}$. An explicit answer
in~\cite{AlpogeAnonymousClaude-2026-Skolem} is
\[
  N=E_7(d!+H+490).
\]
If the sequence is ultimately positive, then $u_n\geq 0$ for
every $n\geq N$\index{Positivity Problem!bound on the last negative term}. There is also a direct test for Positivity,
even if we know nothing about the eventual signs. If
$u_0,\ldots,u_N$ are all non-negative, so is every subsequent
term. Clearing denominators preserves signs and simplicity, so the
decision procedure also works for rational LRS\@.
By Theorem~\ref{ch3:thm:algebraic-positivity}, we can also decide
Positivity for simple LRS over the real algebraic numbers.

Consider our order-$10$ example~\eqref{ch3:eq:order10-final}.\index{Positivity Problem!order 10@order-10 example}
We know that $w_n^2$ eventually exceeds $2^n$. We can now give
an index beyond which $w_n^2\geq 2^n$, but even \emph{writing
down} the bound above in binary would take more than
$E_6(490)$ bits. We still do not know whether $w_n^2<2^n$ for
any~$n$. K.~He and W.~Jian~\cite[Section~1.2]{HeJian-2026}
also take up this example. They give a way to compute a threshold
beyond which $|w_n|>(\sqrt{65}/5)^n$. Since $65/25>2$, this too
would suffice if we could carry out the finite calculation.

\paragraph{What remains open?}
For LRS with repeated roots, both Positivity and Ultimate
Positivity remain open in general, already at order~$6$.\index{Positivity Problem!repeated roots}\index{Ultimate Positivity Problem!repeated roots}
In our two examples in Section~\ref{ch3:sec:examples:pos6}
all three characteristic roots are double. Does the sequence
with $C=10^{20}$ ever have a negative term? Does Wildberger's
sequence with $C=25$ have infinitely many?

\paragraph{Other proofs.}
He and Jian's argument for Positivity draws on OpenAI's work on
Vojta's conjecture~\cite{OpenAI-Vojta-2026}. So do the proofs
of both decidability results in~\cite{AstraBaccetti-2026} and
A.~Kravatskiy's proof for Skolem~\cite{Kravatskiy-2026}.
For a different approach to Skolem see~\cite{JianHe-2026}.

\subsection{How hard is it to find all the zeros?}
\label{ch3:sec:december:complexity}

How far do we have to search for the \emph{first} zero, assuming
one exists? For integer LRS, the bound
in~\cite{AlpogeAnonymousClaude-2026-Skolem} is a polynomial in~$H$
once the order is fixed. Its value can be exponential in the input
size, but we can compute it in binary in polynomial time.
Using it as the endpoint in the randomized algorithm for
Bounded Skolem (Theorem~\ref{ch3:thm:bow-corp}) puts Skolem in
$\co\RP$ at every fixed order~\cite{BacikKarimovMajumdarOuaknineWorrell-2026}.

Can we dispense with randomness? Work in progress by P.~Bacik,
T.~Karimov, R.~Majumdar, J.~Ouaknine, and
J.~Worrell~\cite{BacikKarimovMajumdarOuaknineWorrell-2026}
gives the following stronger result.

\begin{theorem}
\label{ch3:thm:december-fixed}\index{Skolem Problem!fixed order}\index{zero set!computation}
For each fixed $d$, there is a deterministic polynomial-time
algorithm which, given an integer recurrence of order at most~$d$
and its initial terms, computes the entire zero set as a disjoint
union of individual indices and infinite arithmetic progressions.
\end{theorem}

In particular we can read off the first zero, if there is one,
and compare it with any given bound. This answers the question
about Bounded Skolem\index{Bounded Skolem Problem} at the end of
Section~\ref{ch3:sec:skolem:complexity}. The same conclusions
hold for rational input, since clearing denominators takes
polynomial time.

\paragraph{How can a short search find a very late zero?}
Let $J>4$ be even and put
\[
  u_n=(n-J)(1+(-1)^n)(2^n-16).
\]
The odd indices are all zeros. At even indices we have
$u_n=2(n-J)(2^n-16)$, so there are just two more zeros, at
$4$ and at~$J$. The recurrence has characteristic polynomial
$(X^2-1)^2(X^2-4)^2$. Its coefficients are independent of~$J$,
and its eight initial terms take only $O(\log J)$ bits to write
down. A search all the way to~$J$ could thus take exponential
time.

Look more closely at the two even zeros. At $n=4$ the two
quantities
\[
     2(n-J)2^n \qquad\text{and}\qquad -32(n-J)
\]
are non-zero and cancel. At $n=J$ they vanish separately.
To find the second zero we need only solve $n-J=0$.

\paragraph{Two ways to get a zero.}
Group the roots in the closed form~\eqref{ch3:eq:expoly-thm}
as in Section~\ref{ch3:sec:lrs:nondeg}. Two roots belong to the
same group if their quotient is a root of unity\index{characteristic root!grouping by roots of unity}\index{root of unity}. In our example
the groups are $\{2,-2\}$ and $\{1,-1\}$. Write
\[
 z_C(n)=\sum_{\lambda_j\in C} Q_j(n)\lambda_j^n,
 \qquad u_n=\sum_C z_C(n).
\]
Call a zero \emph{simultaneous}\index{simultaneous zero} if every $z_C(n)$ vanishes,
and \emph{exceptional}\index{exceptional zero} otherwise. In the example the odd indices
and $J$ are simultaneous zeros. Only $4$ is exceptional, even though $J$
is just as isolated.

\paragraph{Finding the simultaneous zeros.}
Take $P$ to be the least common multiple of the orders of the\index{simultaneous zero}
root-of-unity quotients, with $P=1$ in the non-degenerate case.
Fix a remainder $0\leq a<P$, write $n=a+Pt$, and
choose a root $\lambda$ in a group~$C$. Then
\[
 z_C(a+Pt)=\lambda^{a+Pt}
 \sum_{\lambda_j\in C}(\lambda_j/\lambda)^a Q_j(a+Pt).
\]
The sum on the right is a polynomial in~$t$. Indeed, the missing
factor $(\lambda_j/\lambda)^{Pt}$ is always~$1$. The factor
outside the sum never vanishes. We therefore seek the common
non-negative integer roots of one polynomial per group. If all
these polynomials vanish identically, we get the whole progression
$a+P\mathbb N$. Otherwise we get finitely many indices.
Both the number of remainders and the degrees of the polynomials
are bounded in terms of~$d$ alone. Thus, for fixed~$d$, a bounded
number of polynomial equations suffices, however late the last
isolated zero may be.

\paragraph{Bounding the exceptional zeros.}
Let $s$ be the bit length of the integer input. Write $d$ for
the order of the recurrence \emph{as given}, which need not be
minimal. We group all the roots of its characteristic
polynomial, even if some $Q_j$ are identically zero. If there
are $k$ groups,
the key estimate of~\cite{BacikKarimovMajumdarOuaknineWorrell-2026}
says that every exceptional zero\index{exceptional zero!bound} satisfies
\[
    n\leq F(k)\,d^4 s
\]
for a computable function $F$. Thus at fixed order we need
only inspect linearly many terms to find \emph{all} exceptional
zeros. For a non-zero, simple, non-degenerate LRS this gives
every zero. In its minimal closed form each group contributes
a non-zero constant times a power, which never vanishes.

To see why such a bound might hold, suppose that
$A(n)2^n+B(n)3^n=0$, where $A$ and $B$ are integer polynomials
of fixed degree and neither value is zero. Then $3^n$ divides
$A(n)$. If the coefficients take $O(s)$ bits, $A(n)$ takes
only $O(s+\log(n+1))$ bits, whereas a non-zero multiple of $3^n$
needs at least $n$ bits. Since $\log(n+1)$ grows more slowly
than $n$, this gives $n=O(s)$.

What if several contributions cancel but no two of them do?
Choose a smallest collection of non-zero $z_C(n)$ whose sum is
zero. The difficult step is to bound the height of the ratio of
any two of them by $O(s+\log(n+1))$ at fixed order. The proof
in~\cite{BacikKarimovMajumdarOuaknineWorrell-2026} uses a form
of the $abc$ inequality\index{abc inequality@$abc$ inequality} for several summands, derived from an
intermediate step in the proof of the effective Subspace
Theorem\index{Subspace Theorem!effective form}~\cite{AlpogeAnonymousClaude-2026-Subspace}. What makes
this inequality useful is that it counts each prime ideal only
once. Raising a number to a high power introduces no new prime
divisors.

To see how the height bound gives a bound on~$n$, choose roots
$\lambda$ and $\mu$ from the two groups. As we saw above, on
each residue class the ratio of the two contributions is
$(\lambda/\mu)^n$ times a quotient of polynomial values. The
latter has height $O(s+\log(n+1))$ at fixed order. Hence
\[
  n\,h(\lambda/\mu)=h\bigl((\lambda/\mu)^n\bigr)
       =O(s+\log(n+1)).
\]
Now $\lambda/\mu$ is not a root of unity, so its height is
positive. In fact it is bounded away from zero in terms of $d$
alone. The degree is at most $d^2$, and there are only finitely
many algebraic numbers of bounded degree and height
(Section~\ref{ch3:sec:prelim:numfields}). Thus once again $n=O(s)$.

\subsection{What if the order varies?}

Let $m$ count the distinct roots of the characteristic polynomial
supplied as input, irrespective of their multiplicities. Recall
that $k$ counts the groups. For example, $(X^a-1)^b$ has degree
$ab$, but $m=a$ and $k=1$.

The algorithm of~\cite{BacikKarimovMajumdarOuaknineWorrell-2026}
computes the full list of zeros in deterministic time\index{Skolem Problem!variable order}
\[
  E_2\bigl(O(m\log(m+1))\bigr)\,s^{O(1)}.
\]
Thus fixing the number of distinct roots suffices for polynomial
time, even if their multiplicities grow without bound. The
dependence on $m$ is doubly exponential, so a polynomial bound
at fixed order can still be far too large to use in practice.

For a \emph{single} index $n$ given in binary it suffices to
fix~$k$. Beyond the bound for exceptional zeros, the algorithm
tests for a simultaneous zero using an auxiliary integer LRS
whose roots are all roots of unity. On each residue class its terms are
values of a polynomial. This keeps the integers small enough to
evaluate a single term by repeated squaring of the companion
matrix, without going through all the residue classes. The time bound is
\[
 E_2\bigl(O(k\log(k+1))\bigr)\,(s+\log(n+2))^{O(1)}.
\]
Finding out whether \emph{some} index works is already $\NP$-hard
when $k=1$. Indeed the hardness result
of~\cite{AkshayBalajiVyas-2017} applies when all roots are roots
of unity.
In fact, for every fixed $K\geq1$, Skolem restricted to
$k\leq K$ is $\NP$-complete\index{Skolem Problem!NP-completeness@$\NP$-completeness}. The key to the upper bound is that
if a zero exists, some zero has an index with only polynomially
many bits~\cite{BacikKarimovMajumdarOuaknineWorrell-2026}.
We can guess this index and check it in polynomial time as above.

With no restriction on the order, $m\leq s$ gives a doubly
exponential time bound for the full list. The decision problem
lies in $\mathsf{2\text{-}EXPTIME}$ and in $\mathsf{EXPSPACE}$.

A randomized algorithm computes the \emph{entire zero set}\index{zero set!randomized computation}
in time $2^{O(s\log(s+2))}$~\cite[Theorem~5]{BacikKarimovMajumdarOuaknineWorrell-2026}.
It returns a disjoint union of individual indices and infinite
arithmetic progressions. It never misses a zero, and the probability
that it reports even one spurious index is at most~$1/e$.

How can a bounded search find infinitely many zeros? On each
residue class the auxiliary sequence above is given by a polynomial.
If the polynomial is non-zero, we can bound the indices at which
it vanishes. Combining these bounds with the one for exceptional
zeros gives a doubly exponential threshold~$U$. Every zero
beyond~$U$ lies in a residue class consisting entirely of zeros.

The $p$-adic search of Section~\ref{ch3:sec:skolem:complexity}
splits the LRS into subsequences of step~$L$. We record those
that vanish identically as infinite progressions. Each remaining
subsequence has at most $d-1$ zeros. None can have a zero $n>U$.
Indeed, if $n$ lies on a progression of zeros of step~$h$, then
$n,n+Lh,n+2Lh,\ldots$ are all zeros in that same subsequence.
So we search only up to~$U$. We choose several random moduli and
keep a candidate $n$ if $u_n$ vanishes modulo each of them.

The search has only $O(\log U)$ levels, and we can take $L\leq p^d$.
Indeed, by Cayley--Hamilton the powers of the companion matrix $A$
modulo~$p$ lie in the span of $I,A,\ldots,A^{d-1}$. There are at
most $p^d$ possibilities, and since $A$ is invertible modulo~$p$,
we return to $I$ within $p^d$ steps. As $d\leq s$ and we can
choose $p=O(s^2)$, we get $L\leq 2^{O(s\log(s+2))}$.

How close can we get to the
$\NP$-hardness lower bound of Section~\ref{ch3:sec:skolem:statement}?
For instance, does the Skolem Problem belong to $\NP$?

\section*{Acknowledgements}

We dedicate this survey to the memory of our co-author Florian Luca, who passed away in July
2026.

P. Bacik and J. Worrell are supported by EPSRC grant
EP/X033813/1. P. Bacik and J. Ouaknine are supported by ERC grant DynAMiCs (101167561)
and DFG grant 389792660 as part of
\href{https://www.perspicuous-computing.science/}{TRR 248}.
F. Luca was also supported by ERC grant DynAMiCs (101167561).
J. Nieuwveld is supported by the Glasstone
Benefaction, University of Oxford [Violette and Samuel Glasstone Research Fellowships in Science
2025]. J. Ouaknine is also affiliated with Keble College, Oxford as
\href{https://emmy.network/}{emmy.network} Fellow.

\bibliographystyle{plain}
\bibliography{bib_chap_3}

@article{Vahanwala-2024,
  author       = {M. Vahanwala},
  title        = {{S}kolem and positivity completeness of ergodic {M}arkov chains},
  journal      = {Information Processing Letters},
  volume       = {186},
  pages        = {106481},
  year         = {2024}
}

@inproceedings{BacikVaronka-2026,
  author       = {P. Bacik and
                  A. Varonka},
  title        = {On the Subspace Orbit Problem and the Simultaneous {S}kolem Problem},
  booktitle = {Proceedings of the 41st Annual Symposium on Logic
               in Computer Science ({LICS})},
  series       = {{LIPIcs}},
  volume       = {380},
  pages        = {8:1--8:27},
  publisher    = {Schloss Dagstuhl},
  year         = {2026}
}

@article{FriedLegayOuaknineVardi-2022,
  author       = {D. Fried and
                  A. Legay and
                  J. Ouaknine and
                  M. Y. Vardi},
  title        = {Sequential Relational Decomposition},
  journal      = {Logical Methods in Computer Science},
  volume       = {18},
  number       = {1},
  pages        = {37:1--37:29},
  year         = {2022}
}

@inproceedings{FriedLegayOuaknineVardi-2018,
  author       = {D. Fried and
                  A. Legay and
                  J. Ouaknine and
                  M. Y. Vardi},
  title        = {Sequential Relational Decomposition},
  booktitle = {Proceedings of the 33rd Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages        = {432--441},
  publisher    = {{ACM}},
  year         = {2018}
}

@book{BasuPollackRoy-2006,
  title={Algorithms in real algebraic geometry},
  author={Basu, S. and Pollack, R. and Roy, M.-F.},
  year={2006},
  publisher={Springer}
}

@article{MullnerMoosbruggerKovacs-2024,
  author       = {J. M{\"{u}}llner and
                  M. Moosbrugger and
                  L. Kov{\'{a}}cs},
  title        = {Strong Invariants Are Hard: On the Hardness of Strongest Polynomial
                  Invariants for (Probabilistic) Programs},
  journal      = {Proceedings of the {ACM} on Programming Languages},
  volume       = {8},
  number       = {{POPL}},
  pages        = {882--910},
  year         = {2024}
}

@article{Yu-1999,
title = {$p$-adic logarithmic forms and group varieties {II}},
author = {Yu, K.},
journal = {Acta Arithmetica},
volume = {89},
number = {4},
pages = {337--378},
year = {1999}
}

@inproceedings{Schonhage-1979,
  author       = {A. Sch{\"{o}}nhage},
  title        = {On the Power of Random Access Machines},
  booktitle = {Proceedings of the 6th International Colloquium on Automata,
               Languages, and Programming ({ICALP})},
  series       = {Lecture Notes in Computer Science},
  volume       = {71},
  pages        = {520--529},
  publisher    = {Springer},
  year         = {1979}
}

@phdthesis{Nieuwveld-2025,
  author      = {Nieuwveld, J.},
  title       = {Algorithmic Problems for Linear Recurrence Sequences},
  school      = {Saarland University},
  year        = {2025},
  note        = {Work carried out at the Max Planck Institute for Software Systems (MPI-SWS), Germany}
}

@article{KarimovLefaucheuxOuakninePurserVaronkaWhitelandWorrell-2022,
  author       = {T. Karimov and
                  E. Lefaucheux and
                  J. Ouaknine and
                  D. Purser and
                  A. Varonka and
                  M. A. Whiteland and
                  J. Worrell},
  title        = {What's decidable about linear loops?},
  journal      = {Proceedings of the {ACM} on Programming Languages},
  volume       = {6},
  number       = {{POPL}},
  pages        = {1--25},
  year         = {2022},
}

@inproceedings{KarimovKelmendiOuaknineWorrell-2022,
  author       = {T. Karimov and
                  E. Kelmendi and
                  J. Ouaknine and
                  J. Worrell},
  title        = {What's Decidable About Discrete Linear Dynamical Systems?},
  booktitle    = {Principles of Systems Design},
  series       = {Lecture Notes in Computer Science},
  volume       = {13660},
  pages        = {21--38},
  publisher    = {Springer},
  year         = {2022}
}

@inproceedings{Skolem-1934,
  author    = {T. Skolem},
  title     = {Ein {V}erfahren zur {B}ehandlung gewisser exponentialer
               {G}leichungen und diophantischer {G}leichungen},
  booktitle = {Comptes Rendus du Huiti{\`e}me Congr{\`e}s des
               Math{\'e}maticiens Scandinaves},
  pages     = {163--188},
  year      = {1934}
}

@article{Mahler-1935,
  author  = {K. Mahler},
  title   = {Eine arithmetische {E}igenschaft der {T}aylor-{K}oeffizienten
             rationaler {F}unktionen},
  journal = {Proceedings of the Akademie van Wetenschappen, Amsterdam},
  volume  = {38},
  pages   = {50--60},
  year    = {1935}
}

@article{Lech-1953,
  author  = {C. Lech},
  title   = {A note on recurring series},
  journal = {Arkiv f{\"o}r Matematik},
  volume  = {2},
  pages   = {417--421},
  year    = {1953}
}

@book{Tao-2008,
  author    = {T. Tao},
  title     = {Structure and Randomness: Pages from Year One of a
               Mathematical Blog},
  publisher = {American Mathematical Society},
  year      = {2008}
}

@article{MignotteShoreyTijdeman-1984,
  author  = {M. Mignotte and T. N. Shorey and R. Tijdeman},
  title   = {The distance between terms of an algebraic recurrence sequence},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume  = {349},
  pages   = {63--76},
  year    = {1984}
}

@article{Vereshchagin-1985,
  author  = {N. K. Vereshchagin},
  title   = {Occurrence of zero in a linear recursive sequence},
  journal = {Mathematical Notes of the Academy of Sciences of the USSR},
  volume  = {38},
  number  = {2},
  pages   = {609--615},
  year    = {1985}
}

@book{Baker-1975,
  author    = {A. Baker},
  title     = {Transcendental Number Theory},
  publisher = {Cambridge University Press},
  year      = {1975}
}

@inproceedings{OuaknineWorrell-2014b,
  author    = {J. Ouaknine and J. Worrell},
  title     = {Positivity Problems for Low-Order Linear Recurrence Sequences},
  booktitle = {Proceedings of the 25th Annual {ACM-SIAM} Symposium on Discrete
               Algorithms ({SODA})},
  pages     = {366--379},
  publisher = {{SIAM}},
  year      = {2014}
}

@article{Bacik-2025,
  author  = {P. Bacik},
  title   = {Completing the Picture for the {S}kolem Problem on Order-4
             Linear Recurrence Sequences},
  journal = {{TheoretiCS}},
  volume  = {4},
  number  = {28},
  year    = {2025}
}

@misc{Bacik-TRZ-2026,
  author = {P. Bacik},
  title  = {Twisted Rational Zeros and Local-Global Principles for Linear
            Recurrence Sequences},
  year   = {2026},
  note   = {arXiv:2609.16392}
}

@misc{Bilu-2025,
  author = {Y. Bilu},
  title  = {Skolem Problem for Linear Recurrence Sequences with 4 Dominant
            Roots (after {M}ignotte, {S}horey, {T}ijdeman, {V}ereshchagin
            and {B}acik)},
  year   = {2025},
  note   = {arXiv:2501.16290}
}

@article{SchlickeweiSchmidt-2000,
  author  = {H. P. Schlickewei and W. M. Schmidt},
  title   = {The Number of Solutions of Polynomial-Exponential Equations},
  journal = {Compositio Mathematica},
  volume  = {120},
  number  = {2},
  pages   = {193--225},
  year    = {2000},
  doi     = {10.1023/A:1001719425893}
}

@article{Beukers-1991,
  author  = {F. Beukers},
  title   = {The zero-multiplicity of ternary recurrences},
  journal = {Compositio Mathematica},
  volume  = {77},
  number  = {2},
  pages   = {165--177},
  year    = {1991}
}

@article{BeukersTijdeman-1984,
  author  = {F. Beukers and R. Tijdeman},
  title   = {On the multiplicities of binary complex recurrences},
  journal = {Compositio Mathematica},
  volume  = {51},
  number  = {2},
  pages   = {193--213},
  year    = {1984}
}

@inproceedings{BacikOuaknineWorrell-2026,
  author    = {P. Bacik and J. Ouaknine and J. Worrell},
  title     = {On the Complexity of the {S}kolem Problem at Low Orders},
  booktitle = {Proceedings of the 37th Annual {ACM-SIAM} Symposium on Discrete
               Algorithms ({SODA})},
  pages     = {5255--5269},
  publisher = {{SIAM}},
  year      = {2026},
  note      = {For a correction to Lemma~3.2, see
               \href{https://arxiv.org/abs/2507.11234v3}{arXiv:2507.11234v3}}
}

@inproceedings{BacikOuakninePurserWorrell-2026,
  author    = {P. Bacik and J. Ouaknine and D. Purser and J. Worrell},
  title     = {On the $p$-adic {S}kolem Problem},
  booktitle = {Proceedings of the 43rd International Symposium on Theoretical
               Aspects of Computer Science ({STACS})},
  series    = {{LIPIcs}},
  volume    = {364},
  pages     = {8:1--8:20},
  publisher = {Schloss Dagstuhl},
  year      = {2026},
  note      = {Extended version, correcting a technical lemma, at
               arXiv:2504.14413}
}

@inproceedings{LucaOuaknineWorrell-2021,
  author    = {F. Luca and J. Ouaknine and J. Worrell},
  title     = {Universal {S}kolem Sets},
  booktitle = {Proceedings of the 36th Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages     = {1--6},
  publisher = {{IEEE}},
  year      = {2021}
}

@inproceedings{LucaOuaknineWorrell-2022,
  author    = {F. Luca and J. Ouaknine and J. Worrell},
  title     = {A Universal {S}kolem Set of Positive Lower Density},
  booktitle = {Proceedings of the 47th International Symposium on Mathematical
               Foundations of Computer Science ({MFCS})},
  series    = {{LIPIcs}},
  volume    = {241},
  pages     = {73:1--73:12},
  publisher = {Schloss Dagstuhl},
  year      = {2022}
}

@article{LucaMaynardNoubissieOuaknineWorrell-2023,
  author  = {F. Luca and J. Maynard and A. Noubissie and J. Ouaknine
             and J. Worrell},
  title   = {{S}kolem Meets {B}ateman--{H}orn},
  journal = {{TheoretiCS}},
  year    = {to appear}
}

@article{LucaOuaknineWorrell-2026,
  author  = {F. Luca and J. Ouaknine and J. Worrell},
  title   = {Conjectural Decidability of the {S}kolem Problem},
  journal = {Computing Research Repository ({CoRR})},
  volume  = {abs/2607.15510},
  year    = {2026}
}

@inproceedings{LucaOuaknineWorrell-2025,
  author    = {F. Luca and J. Ouaknine and J. Worrell},
  title     = {On Large Zeros of Linear Recurrence Sequences},
  booktitle = {Proceedings of the 50th International Symposium on Mathematical
               Foundations of Computer Science ({MFCS})},
  series    = {{LIPIcs}},
  volume    = {345},
  pages     = {71:1--71:11},
  publisher = {Schloss Dagstuhl},
  year      = {2025}
}

@inproceedings{LiptonLucaNieuwveldOuakninePurserWorrell-2022,
  author    = {R. J. Lipton and F. Luca and J. Nieuwveld and J. Ouaknine
               and D. Purser and J. Worrell},
  title     = {On the {S}kolem Problem and the {S}kolem Conjecture},
  booktitle = {Proceedings of the 37th Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages     = {5:1--5:9},
  publisher = {{ACM}},
  year      = {2022}
}

@inproceedings{BiluLucaNieuwveldOuakninePurserWorrell-2022,
  author    = {Y. Bilu and F. Luca and J. Nieuwveld and J. Ouaknine
               and D. Purser and J. Worrell},
  title     = {{S}kolem Meets {S}chanuel},
  booktitle = {Proceedings of the 47th International Symposium on Mathematical
               Foundations of Computer Science ({MFCS})},
  series    = {{LIPIcs}},
  volume    = {241},
  pages     = {20:1--20:15},
  publisher = {Schloss Dagstuhl},
  year      = {2022}
}

@article{OuaknineWorrell-2015,
  author  = {J. Ouaknine and J. Worrell},
  title   = {On Linear Recurrence Sequences and Loop Termination},
  journal = {{ACM} {SIGLOG} News},
  volume  = {2},
  number  = {2},
  pages   = {4--13},
  year    = {2015}
}

@article{Derksen-2007,
  author  = {H. Derksen},
  title   = {A {S}kolem--{M}ahler--{L}ech theorem in positive characteristic
             and finite automata},
  journal = {Inventiones Mathematicae},
  volume  = {168},
  number  = {1},
  pages   = {175--224},
  year    = {2007}
}

@phdthesis{Karimov-2024,
  author = {T. Karimov},
  title  = {Algorithmic Verification of Linear Dynamical Systems},
  school = {Saarland University},
  year   = {2023}
}

@book{KauersPaule-2011,
  author    = {M. Kauers and P. Paule},
  title     = {The Concrete Tetrahedron: Symbolic Sums, Recurrence Equations,
               Generating Functions, Asymptotic Estimates},
  series    = {Texts and Monographs in Symbolic Computation},
  publisher = {Springer},
  year      = {2011}
}

@inproceedings{Ouaknine-2020,
  author    = {J. Ouaknine},
  title     = {Holonomic Techniques, Periods, and Decision Problems
               (Invited Talk)},
  booktitle = {Proceedings of the 40th {IARCS} Annual Conference on Foundations
               of Software Technology and Theoretical Computer Science
               ({FSTTCS})},
  series    = {{LIPIcs}},
  volume    = {182},
  pages     = {4:1--4:3},
  publisher = {Schloss Dagstuhl},
  year      = {2020}
}

@book{BerstelReutenauer-2010,
  author    = {J. Berstel and C. Reutenauer},
  title     = {Noncommutative Rational Series with Applications},
  publisher = {Cambridge University Press},
  year      = {2010}
}

@book{RozenbergSalomaa-1994,
  author    = {G. Rozenberg and A. Salomaa},
  title     = {Cornerstones of Undecidability},
  publisher = {Prentice Hall},
  year      = {1994}
}

@book{SalomaaSoittola-1978,
  author    = {A. Salomaa and M. Soittola},
  title     = {Automata-theoretic Aspects of Formal Power Series},
  series    = {Texts and Monographs in Computer Science},
  publisher = {Springer},
  year      = {1978}
}

@inproceedings{OuaknineSousaPintoWorrell-2015,
  author    = {J. Ouaknine and J. Sousa Pinto and J. Worrell},
  title     = {On Termination of Integer Linear Loops},
  booktitle = {Proceedings of the 26th Annual {ACM-SIAM} Symposium on Discrete
               Algorithms ({SODA})},
  pages     = {957--969},
  publisher = {{SIAM}},
  year      = {2015}
}

@article{KannanLipton-1986,
  author  = {R. Kannan and R. J. Lipton},
  title   = {Polynomial-time algorithm for the orbit problem},
  journal = {Journal of the {ACM}},
  volume  = {33},
  number  = {4},
  pages   = {808--821},
  year    = {1986}
}

@inproceedings{ChonevOuaknineWorrell-2015,
  author    = {V. Chonev and J. Ouaknine and J. Worrell},
  title     = {The Polyhedron-Hitting Problem},
  booktitle = {Proceedings of the 26th Annual {ACM-SIAM} Symposium on Discrete
               Algorithms ({SODA})},
  pages     = {940--956},
  publisher = {{SIAM}},
  year      = {2015}
}

@inproceedings{BaierFunkeJantschKarimovLefaucheuxLucaOuakninePurserWhitelandWorrell-2021,
  author    = {C. Baier and F. Funke and S. Jantsch and T. Karimov and
               E. Lefaucheux and F. Luca and J. Ouaknine and D. Purser and
               M. A. Whiteland and J. Worrell},
  title     = {The Orbit Problem for parametric linear dynamical systems},
  booktitle = {Proceedings of the 32nd International Conference on Concurrency
               Theory ({CONCUR})},
  series    = {{LIPIcs}},
  volume    = {203},
  pages     = {28:1--28:17},
  publisher = {Schloss Dagstuhl},
  year      = {2021}
}

@inproceedings{FijalkowOuakninePoulySousaPintoWorrell-2019,
  author    = {N. Fijalkow and J. Ouaknine and A. Pouly and J. Sousa Pinto
               and J. Worrell},
  title     = {On the Decidability of Reachability in Linear
               Time-Invariant Systems},
  booktitle = {Proceedings of the 22nd {ACM} International Conference on
               Hybrid Systems: Computation and Control ({HSCC})},
  pages     = {77--86},
  publisher = {{ACM}},
  year      = {2019}
}

@article{AkshayAntonopoulosOuaknineWorrell-2015,
  author  = {S. Akshay and T. Antonopoulos and J. Ouaknine and J. Worrell},
  title   = {Reachability Problems for {M}arkov Chains},
  journal = {Information Processing Letters},
  volume  = {115},
  number  = {2},
  pages   = {155--158},
  year    = {2015}
}

@inproceedings{AghamovBaierKarimovNieuwveldOuakninePiribauerVahanwala-2024,
  author       = {R. Aghamov and
                  C. Baier and
                  T. Karimov and
                  J. Nieuwveld and
                  J. Ouaknine and
                  J. Piribauer and
                  M. Vahanwala},
  title        = {Model Checking {M}arkov Chains as Distribution Transformers},
  booktitle    = {Principles of Verification {(2)}},
  series       = {Lecture Notes in Computer Science},
  volume       = {15261},
  pages        = {293--313},
  publisher    = {Springer},
  year         = {2024}
}

@article{BartheJacommeKremer-2022,
  author  = {G. Barthe and C. Jacomme and S. Kremer},
  title   = {Universal Equivalence and Majority of Probabilistic Programs
             over Finite Fields},
  journal = {{ACM} Transactions on Computational Logic},
  volume  = {23},
  number  = {1},
  pages   = {5:1--5:42},
  year    = {2022}
}

@inproceedings{PiribauerBaier-2020,
  author    = {J. Piribauer and C. Baier},
  title     = {On {S}kolem-Hardness and Saturation Points in {M}arkov
               Decision Processes},
  booktitle = {Proceedings of the 47th International Colloquium on Automata,
               Languages, and Programming ({ICALP})},
  series    = {{LIPIcs}},
  volume    = {168},
  pages     = {138:1--138:17},
  publisher = {Schloss Dagstuhl},
  year      = {2020}
}

@article{PiribauerBaier-2024,
  author       = {J. Piribauer and
                  C. Baier},
  title        = {Positivity-hardness results on {M}arkov decision processes},
  journal      = {{TheoretiCS}},
  volume       = {3},
  number       = {9},
  year         = {2024}
}

@inproceedings{PedersenFijalkowBacciLarsenMardare-2018,
  author       = {M. R. Pedersen and
                  N. Fijalkow and
                  G. Bacci and
                  K. G. Larsen and
                  R. Mardare},
  title        = {Timed Comparisons of Semi-{M}arkov Processes},
  booktitle    = {Proceedings of the 12th International Conference on Language
               and Automata Theory and Applications ({LATA})},
  series       = {Lecture Notes in Computer Science},
  volume       = {10792},
  pages        = {271--283},
  publisher    = {Springer},
  year         = {2018}
}

@article{BlondelTsitsiklis-2000,
  author  = {V. D. Blondel and J. N. Tsitsiklis},
  title   = {A survey of computational complexity results in systems and
             control},
  journal = {Automatica},
  volume  = {36},
  number  = {9},
  pages   = {1249--1274},
  year    = {2000}
}

@article{BellPotapovSemukhin-2021,
  author  = {P. C. Bell and I. Potapov and P. Semukhin},
  title   = {On the mortality problem: From multiplicative matrix
             equations to linear recurrence sequences and beyond},
  journal = {Information and Computation},
  volume  = {281},
  pages   = {104736},
  year    = {2021}
}

@article{CaiLiptonZalcstein-2000,
  author  = {J.-Y. Cai and R. J. Lipton and Y. Zalcstein},
  title   = {The Complexity of the {ABC} Problem},
  journal = {{SIAM} Journal on Computing},
  volume  = {29},
  number  = {6},
  pages   = {1878--1888},
  year    = {2000}
}

@book{LindenmayerRozenberg-1976,
  editor    = {A. Lindenmayer and G. Rozenberg},
  title     = {Automata, Languages, Development},
  publisher = {North-Holland},
  year      = {1976}
}

@techreport{HalavaHarjuHirvensaloKarhumaki-2005,
  author      = {V. Halava and T. Harju and M. Hirvensalo and J. Karhum{\"a}ki},
  title       = {{S}kolem's Problem --- on the Border Between Decidability
                 and Undecidability},
  institution = {Turku Centre for Computer Science},
  number      = {683},
  year        = {2005}
}

@misc{Lipton-2009,
  author       = {R. J. Lipton},
  title        = {Mathematical embarrassments},
  howpublished = {\href{https://rjlipton.com/2009/12/26/mathematical-embarrassments/}{G{\"o}del's Lost Letter and {P=NP}}},
  month        = {December 26},
  year         = {2009}
}

@incollection{Soittola-1976,
  author    = {M. Soittola},
  title     = {On {D0L} synthesis problem},
  editor    = {A. Lindenmayer and G. Rozenberg},
  booktitle = {Automata, Languages, Development},
  publisher = {North-Holland},
  year      = {1976}
}

@article{BerstelMignotte-1976,
  author  = {J. Berstel and M. Mignotte},
  title   = {Deux propri{\'e}t{\'e}s d{\'e}cidables des suites
             r{\'e}currentes lin{\'e}aires},
  journal = {Bulletin de la Soci{\'e}t{\'e} Math{\'e}matique de France},
  volume  = {104},
  pages   = {175--184},
  year    = {1976}
}

@article{HalavaHarjuHirvensalo-2006,
  author  = {V. Halava and T. Harju and M. Hirvensalo},
  title   = {Positivity of second order linear recurrent sequences},
  journal = {Discrete Applied Mathematics},
  volume  = {154},
  number  = {3},
  pages   = {447--451},
  year    = {2006}
}

@article{BurkeWebb-1981,
  author  = {J. R. Burke and W. A. Webb},
  title   = {Asymptotic behavior of linear recurrences},
  journal = {Fibonacci Quarterly},
  volume  = {19},
  number  = {4},
  pages   = {318--321},
  year    = {1981}
}

@article{NagasakaShiue-1990,
  author  = {K. Nagasaka and J.-S. Shiue},
  title   = {Asymptotic positiveness of linear recurrence sequences},
  journal = {Fibonacci Quarterly},
  volume  = {28},
  number  = {4},
  pages   = {340--346},
  year    = {1990}
}

@article{LagariasShallit-1997,
  author  = {J. C. Lagarias and J. O. Shallit},
  title   = {Linear fractional transformations of continued fractions
             with bounded partial quotients},
  journal = {Journal de Th\'eorie des Nombres de Bordeaux},
  volume  = {9},
  number  = {2},
  pages   = {267--279},
  year    = {1997},
  note    = {Corrigendum in Journal de Th\'eorie des Nombres de Bordeaux,
             15(3):741--743, 2003}
}

@article{Renegar-1992,
  author  = {J. Renegar},
  title   = {On the computational complexity and geometry of the
             first-order theory of the reals. {P}art {I}},
  journal = {Journal of Symbolic Computation},
  volume  = {13},
  number  = {3},
  pages   = {255--299},
  year    = {1992}
}

@article{BellGerhold-2007,
  author  = {J. P. Bell and S. Gerhold},
  title   = {On the positivity set of a linear recurrence sequence},
  journal = {Israel Journal of Mathematics},
  volume  = {157},
  pages   = {333--345},
  year    = {2007}
}

@article{Boyd-1994,
  author  = {D. W. Boyd},
  title   = {Irreducible polynomials with many roots of maximal modulus},
  journal = {Acta Arithmetica},
  volume  = {68},
  number  = {1},
  pages   = {85--88},
  year    = {1994},
  doi     = {10.4064/aa-68-1-85-88}
}

@article{LaohakosolTangsupphathawat-2009,
  author  = {V. Laohakosol and P. Tangsupphathawat},
  title   = {Positivity of third order linear recurrence sequences},
  journal = {Discrete Applied Mathematics},
  volume  = {157},
  number  = {15},
  pages   = {3239--3248},
  year    = {2009}
}

@inproceedings{TarasovVyalyi-2011,
  author    = {S. P. Tarasov and M. N. Vyalyi},
  title     = {Orbits of linear maps and regular languages},
  booktitle = {Computer Science --- Theory and Applications: Proceedings of the
               6th International Computer Science Symposium in Russia ({CSR})},
  series    = {Lecture Notes in Computer Science},
  volume    = {6651},
  pages     = {305--316},
  publisher = {Springer},
  year      = {2011}
}

@inproceedings{Kelmendi-2022,
  author    = {E. Kelmendi},
  title     = {Computing the Density of the Positivity Set for Linear
               Recurrence Sequences},
  booktitle = {Proceedings of the 37th Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages     = {3:1--3:12},
  publisher = {{ACM}},
  year      = {2022}
}

@book{Lang-1994,
  author    = {S. Lang},
  title     = {Algebraic Number Theory},
  edition   = {2nd},
  series    = {Graduate Texts in Mathematics},
  volume    = {110},
  publisher = {Springer},
  year      = {1994}
}

@book{Neukirch-1999,
  author    = {J. Neukirch},
  title     = {Algebraic Number Theory},
  series    = {Grundlehren der mathematischen Wissenschaften},
  volume    = {322},
  publisher = {Springer},
  year      = {1999}
}

@book{BakerWustholz-2007,
  author    = {A. Baker and G. W{\"u}stholz},
  title     = {Logarithmic Forms and Diophantine Geometry},
  series    = {New Mathematical Monographs},
  publisher = {Cambridge University Press},
  year      = {2007}
}

@book{Koblitz-1984,
  author    = {N. Koblitz},
  title     = {$p$-adic Numbers, $p$-adic Analysis, and Zeta-Functions},
  edition   = {2nd},
  series    = {Graduate Texts in Mathematics},
  volume    = {58},
  publisher = {Springer},
  year      = {1984}
}

@book{Cassels-1986,
  author    = {J. W. S. Cassels},
  title     = {Local Fields},
  series    = {London Mathematical Society Student Texts},
  volume    = {3},
  publisher = {Cambridge University Press},
  year      = {1986}
}

@book{Robert-2000,
  author    = {A. M. Robert},
  title     = {A Course in $p$-adic Analysis},
  series    = {Graduate Texts in Mathematics},
  volume    = {198},
  publisher = {Springer},
  year      = {2000}
}

@book{Cohen-1993,
  author    = {H. Cohen},
  title     = {A Course in Computational Algebraic Number Theory},
  series    = {Graduate Texts in Mathematics},
  volume    = {138},
  publisher = {Springer},
  year      = {1993}
}

@book{Waldschmidt-2000,
  author    = {M. Waldschmidt},
  title     = {Diophantine Approximation on Linear Algebraic Groups:
               Transcendence Properties of the Exponential Function in
               Several Variables},
  series    = {Grundlehren der mathematischen Wissenschaften},
  volume    = {326},
  publisher = {Springer},
  year      = {2000}
}

@article{Matveev-2000,
  author  = {E. M. Matveev},
  title   = {An explicit lower bound for a homogeneous rational linear
             form in logarithms of algebraic numbers, {II}},
  journal = {Izvestiya: Mathematics},
  volume  = {64},
  number  = {6},
  pages   = {1217--1269},
  year    = {2000}
}

@incollection{Masser-1988,
  author    = {D. W. Masser},
  title     = {Linear relations on algebraic groups},
  booktitle = {New Advances in Transcendence Theory},
  editor    = {A. Baker},
  pages     = {248--262},
  publisher = {Cambridge University Press},
  year      = {1988}
}

@article{CalegariMazur-2009,
  author  = {F. Calegari and B. Mazur},
  title   = {Nearly ordinary {G}alois deformations over arbitrary number
             fields},
  journal = {Journal of the Institute of Mathematics of Jussieu},
  volume  = {8},
  number  = {1},
  pages   = {99--177},
  year    = {2009}
}

@misc{Mariaule-2014,
  author = {N. Mariaule},
  title  = {$p$-adic exponential ring, $p$-adic {S}chanuel's conjecture
            and decidability},
  year   = {2014},
  note   = {\href{https://arxiv.org/abs/1408.0900}{arXiv:1408.0900}}
}

@article{Brumer-1967,
  author  = {A. Brumer},
  title   = {On the units of algebraic number fields},
  journal = {Mathematika},
  volume  = {14},
  pages   = {121--124},
  year    = {1967}
}

@article{AllenderBurgisserKjeldgaardPedersenMiltersen-2009,
  author  = {E. Allender and P. B{\"u}rgisser and J. Kjeldgaard-Pedersen
             and P. B. Miltersen},
  title   = {On the Complexity of Numerical Analysis},
  journal = {{SIAM} Journal on Computing},
  volume  = {38},
  number  = {5},
  pages   = {1987--2006},
  year    = {2009}
}

@book{EverestvanderPoortenShparlinskiWard-2003,
  author    = {G. Everest and A. van der Poorten and I. Shparlinski
               and T. Ward},
  title     = {Recurrence Sequences},
  series    = {Mathematical Surveys and Monographs},
  volume    = {104},
  publisher = {American Mathematical Society},
  year      = {2003}
}

@book{Stanley-2012,
  author    = {R. P. Stanley},
  title     = {Enumerative Combinatorics, Volume 1},
  edition   = {2nd},
  series    = {Cambridge Studies in Advanced Mathematics},
  volume    = {49},
  publisher = {Cambridge University Press},
  year      = {2012}
}

@article{Schinzel-1977,
  author  = {A. Schinzel},
  title   = {Abelian binomials, power residues and exponential congruences},
  journal = {Acta Arithmetica},
  volume  = {32},
  number  = {3},
  pages   = {245--274},
  year    = {1977}
}

@article{Schinzel-2003,
  author  = {A. Schinzel},
  title   = {On the congruence $u_n \equiv c \pmod{p}$, where $u_n$ is a
             recurring sequence of the second order},
  journal = {Acta Academiae Paedagogicae Agriensis, Sectio Mathematicae},
  volume  = {30},
  pages   = {147--165},
  year    = {2003}
}

@incollection{Schinzel-2008,
  author    = {A. Schinzel},
  title     = {Around {P\'olya}'s theorem on the set of prime divisors of a linear recurrence},
  editor    = {N. Saradha},
  booktitle = {Diophantine Equations},
  publisher = {Narosa Publishing House},
  address   = {New Delhi},
  pages     = {225--233},
  year      = {2008}
}

@article{Schmidt-1999,
  author  = {W. M. Schmidt},
  title   = {The zero multiplicity of linear recurrence sequences},
  journal = {Acta Mathematica},
  volume  = {182},
  number  = {2},
  pages   = {243--282},
  year    = {1999}
}

@article{Allen-2007,
  author  = {P. B. Allen},
  title   = {On the multiplicity of linear recurrence sequences},
  journal = {Journal of Number Theory},
  volume  = {126},
  pages   = {212--216},
  year    = {2007}
}

@article{MarquesLengyel-2014,
  author  = {D. Marques and T. Lengyel},
  title   = {The $2$-adic Order of the {T}ribonacci Numbers and the
             Equation {$T_n = m!$}},
  journal = {Journal of Integer Sequences},
  volume  = {17},
  year    = {2014},
  note    = {Article~14.10.1}
}

@article{AmorosoViada-2011,
  author  = {F. Amoroso and E. Viada},
  title   = {On the zeros of linear recurrence sequences},
  journal = {Acta Arithmetica},
  volume  = {147},
  pages   = {387--396},
  year    = {2011}
}

@inproceedings{KenisonNieuwveldOuaknineWorrell-2023,
  author    = {G. Kenison and J. Nieuwveld and J. Ouaknine and J. Worrell},
  title     = {Positivity Problems for Reversible Linear Recurrence
               Sequences},
  booktitle = {Proceedings of the 50th International Colloquium on Automata,
               Languages, and Programming ({ICALP})},
  series    = {{LIPIcs}},
  volume    = {261},
  pages     = {130:1--130:17},
  publisher = {Schloss Dagstuhl},
  year      = {2023}
}

@article{Schutzenberger-1961,
  author  = {M. P. Sch{\"u}tzenberger},
  title   = {On the Definition of a Family of Automata},
  journal = {Information and Control},
  volume  = {4},
  number  = {2--3},
  pages   = {245--270},
  year    = {1961}
}

@article{BlondelPortier-2002,
  author  = {V. D. Blondel and N. Portier},
  title   = {The presence of a zero in an integer linear recurrent
             sequence is {NP}-hard to decide},
  journal = {Linear Algebra and its Applications},
  volume  = {351--352},
  pages   = {91--98},
  year    = {2002}
}

@article{Mignotte-1977,
  author  = {M. Mignotte},
  title   = {Calculs sur des suites r{\'e}currentes lin{\'e}aires},
  journal = {M{\'e}moires de la S.~M.~F.},
  volume  = {49--50},
  pages   = {137--140},
  year    = {1977}
}

@article{DerksenMasser-2015,
  author  = {H. Derksen and D. Masser},
  title   = {Linear equations over multiplicative groups, recurrences,
             and mixing {II}},
  journal = {Indagationes Mathematicae},
  volume  = {26},
  number  = {1},
  pages   = {113--136},
  year    = {2015}
}

@inproceedings{DongShafrir-2026,
  author    = {R. Dong and D. Shafrir},
  title     = {The {S}kolem Problem in Rings of Positive Characteristic},
  booktitle = {Proceedings of the 58th Annual {ACM} Symposium on Theory of Computing
               ({STOC})},
  pages     = {323--329},
  publisher = {{ACM}},
  year      = {2026}
}

@inproceedings{AkshayBalajiMurhekarVarmaVyas-2020,
  author    = {S. Akshay and N. Balaji and A. Murhekar and R. Varma
               and N. Vyas},
  title     = {Near-Optimal Complexity Bounds for Fragments of the
               {S}kolem Problem},
  booktitle = {Proceedings of the 37th International Symposium on Theoretical
               Aspects of Computer Science ({STACS})},
  series    = {{LIPIcs}},
  volume    = {154},
  pages     = {37:1--37:18},
  publisher = {Schloss Dagstuhl},
  year      = {2020}
}

@inproceedings{AkshayBalajiVyas-2017,
  author       = {S. Akshay and
                  N. Balaji and
                  N. Vyas},
  title        = {Complexity of Restricted Variants of {S}kolem and Related Problems},
  booktitle = {Proceedings of the 42nd International Symposium on Mathematical
               Foundations of Computer Science ({MFCS})},
  series       = {{LIPIcs}},
  volume       = {83},
  pages        = {78:1--78:14},
  publisher    = {Schloss Dagstuhl},
  year         = {2017}
}

@article{ChonevOuaknineWorrell-2016,
  author  = {V. Chonev and J. Ouaknine and J. Worrell},
  title   = {On the Complexity of the Orbit Problem},
  journal = {Journal of the {ACM}},
  volume  = {63},
  number  = {3},
  pages   = {23:1--23:18},
  year    = {2016}
}

@inproceedings{StockmeyerMeyer-1973,
  author    = {L. J. Stockmeyer and A. R. Meyer},
  title     = {Word problems requiring exponential time
               (preliminary report)},
  booktitle = {Proceedings of the 5th Annual {ACM} Symposium on Theory of Computing
               ({STOC})},
  pages     = {1--9},
  publisher = {{ACM}},
  year      = {1973}
}

@inproceedings{Skolem-1937,
  author    = {T. Skolem},
  title     = {Anwendung exponentieller {K}ongruenzen zum {B}eweis der
               {U}nl{\"o}sbarkeit gewisser diophantischer {G}leichungen},
  booktitle = {Avhandlinger Norske Videnskaps-Akademi i Oslo I,
               No.~12},
  pages     = {1--16},
  year      = {1937}
}

@article{BartolomeBiluLuca-2013,
  author  = {B. Bartolom{\'e} and Y. Bilu and F. Luca},
  title   = {On the exponential local-global principle},
  journal = {Acta Arithmetica},
  volume  = {159},
  number  = {2},
  pages   = {101--111},
  year    = {2013}
}

@article{BertokHajdu-2016,
  author  = {C. Bert{\'o}k and L. Hajdu},
  title   = {A {H}asse-type principle for exponential {D}iophantine
             equations and its applications},
  journal = {Mathematics of Computation},
  volume  = {85},
  number  = {298},
  pages   = {849--860},
  year    = {2016}
}

@article{BertokHajdu-2018,
  author  = {C. Bert{\'o}k and L. Hajdu},
  title   = {A {H}asse-type principle for exponential {D}iophantine
             equations over number fields and its applications},
  journal = {Monatshefte f{\"u}r Mathematik},
  volume  = {187},
  number  = {3},
  pages   = {425--436},
  year    = {2018}
}

@article{Evertse-1984,
  author  = {J.-H. Evertse},
  title   = {On sums of {$S$}-units and linear recurrences},
  journal = {Compositio Mathematica},
  volume  = {53},
  number  = {2},
  pages   = {225--244},
  year    = {1984}
}

@article{BiluLucaNieuwveldOuaknineWorrell-2025,
  author  = {Y. Bilu and F. Luca and J. Nieuwveld and J. Ouaknine
             and J. Worrell},
  title   = {Twisted rational zeros of linear recurrence sequences},
  journal = {Journal of the London Mathematical Society},
  volume  = {111},
  number  = {3},
  pages   = {e70126},
  year    = {2025},
  note    = {arXiv:2401.06537}
}

@article{BiluLucaNieuwveldOuaknineWorrell-2023,
  author  = {Y. Bilu and F. Luca and J. Nieuwveld and J. Ouaknine
             and J. Worrell},
  title   = {On the $p$-adic zeros of the {T}ribonacci sequence},
  journal = {Mathematics of Computation},
  volume  = {93},
  number  = {347},
  pages   = {1333--1353},
  year    = {2024}
}

@inproceedings{OuaknineWorrell-2014a,
  author    = {J. Ouaknine and J. Worrell},
  title     = {On the Positivity Problem for Simple Linear Recurrence
               Sequences},
  booktitle = {Proceedings of the 41st International Colloquium on Automata,
               Languages, and Programming ({ICALP})},
  series    = {Lecture Notes in Computer Science},
  volume    = {8573},
  pages     = {318--329},
  publisher = {Springer},
  year      = {2014}
}

@inproceedings{OuaknineWorrell-2014c,
  author    = {J. Ouaknine and J. Worrell},
  title     = {Ultimate Positivity is Decidable for Simple Linear
               Recurrence Sequences},
  booktitle = {Proceedings of the 41st International Colloquium on Automata,
               Languages, and Programming ({ICALP})},
  series    = {Lecture Notes in Computer Science},
  volume    = {8573},
  pages     = {330--341},
  publisher = {Springer},
  year      = {2014}
}

@article{vanderPoortenSchlickewei-1991,
  author  = {A. J. van der Poorten and H. P. Schlickewei},
  title   = {Additive relations in fields},
  journal = {Journal of the Australian Mathematical Society},
  volume  = {51},
  number  = {1},
  pages   = {154--170},
  year    = {1991}
}

@article{vanderPoortenSchlickewei-1991b,
  author  = {A. J. van der Poorten and H. P. Schlickewei},
  title   = {Zeros of recurrence sequences},
  journal = {Bulletin of the Australian Mathematical Society},
  volume  = {44},
  number  = {2},
  pages   = {215--223},
  year    = {1991}
}

@inproceedings{KarimovKelmendiNieuwveldOuaknineWorrell-2023,
  author    = {T. Karimov and E. Kelmendi and J. Nieuwveld and
               J. Ouaknine and J. Worrell},
  title     = {The Power of Positivity},
  booktitle = {Proceedings of the 38th Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages     = {1--11},
  publisher = {{IEEE}},
  year      = {2023}
}

@article{HrushovskiOuakninePoulyWorrell-2023,
  author  = {E. Hrushovski and J. Ouaknine and A. Pouly and J. Worrell},
  title   = {On Strongest Algebraic Program Invariants},
  journal = {Journal of the {ACM}},
  volume  = {70},
  number  = {5},
  pages   = {29:1--29:22},
  year    = {2023}
}

@inproceedings{HrushovskiOuakninePoulyWorrell-2018,
  author    = {E. Hrushovski and J. Ouaknine and A. Pouly and J. Worrell},
  title     = {Polynomial Invariants for Affine Programs},
  booktitle = {Proceedings of the 33rd Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages     = {530--539},
  publisher = {{ACM}},
  year      = {2018}
}

@article{AlmagorChistikovOuaknineWorrell-2022,
  author  = {S. Almagor and D. Chistikov and J. Ouaknine and J. Worrell},
  title   = {O-Minimal Invariants for Discrete-Time Dynamical Systems},
  journal = {{ACM} Transactions on Computational Logic},
  volume  = {23},
  number  = {2},
  pages   = {9:1--9:20},
  year    = {2022}
}

@article{BellDelvenneJungersBlondel-2010,
  author  = {P. C. Bell and J.-C. Delvenne and R. M. Jungers and
             V. D. Blondel},
  title   = {The Continuous {S}kolem-{P}isot Problem},
  journal = {Theoretical Computer Science},
  volume  = {411},
  number  = {40--42},
  pages   = {3625--3634},
  year    = {2010}
}

@article{ChonevOuaknineWorrell-2023,
  author       = {V. Chonev and
                  J. Ouaknine and
                  J. Worrell},
  title        = {On the Zeros of Exponential Polynomials},
  journal      = {Journal of the {ACM}},
  volume       = {70},
  number       = {4},
  pages        = {26:1--26:26},
  year         = {2023}
}

@inproceedings{MajumdarOuakninePoulyWorrell-2020,
  author       = {R. Majumdar and
                  J. Ouaknine and
                  A. Pouly and
                  J. Worrell},
  title        = {Algebraic Invariants for Linear Hybrid Automata},
  booktitle = {Proceedings of the 31st International Conference on Concurrency
               Theory ({CONCUR})},
  series       = {{LIPIcs}},
  volume       = {171},
  pages        = {32:1--32:17},
  publisher    = {Schloss Dagstuhl},
  year         = {2020}
}

@inproceedings{ChonevOuaknineWorrell-2016b,
  author       = {V. Chonev and
                  J. Ouaknine and
                  J. Worrell},
  title        = {On the {S}kolem Problem for Continuous Linear Dynamical Systems},
  booktitle = {Proceedings of the 43rd International Colloquium on Automata,
               Languages, and Programming ({ICALP})},
  series       = {{LIPIcs}},
  volume       = {55},
  pages        = {100:1--100:13},
  publisher    = {Schloss Dagstuhl},
  year         = {2016}
}

@inproceedings{ChonevOuaknineWorrell-2016c,
  author       = {V. Chonev and
                  J. Ouaknine and
                  J. Worrell},
  title        = {On Recurrent Reachability for Continuous Linear Dynamical Systems},
  booktitle = {Proceedings of the 31st Annual {ACM/IEEE} Symposium on Logic
               in Computer Science ({LICS})},
  pages        = {515--524},
  publisher    = {{ACM}},
  year         = {2016}
}

@inproceedings{DCostaKarimovMajumdarOuaknineSalamatiSoudjaniWorrell-2021,
  author    = {J. D'Costa and T. Karimov and R. Majumdar and J. Ouaknine
               and M. Salamati and S. Soudjani and J. Worrell},
  title     = {The Pseudo-{S}kolem Problem is Decidable},
  booktitle = {Proceedings of the 46th International Symposium on Mathematical
               Foundations of Computer Science ({MFCS})},
  series    = {{LIPIcs}},
  volume    = {202},
  pages     = {34:1--34:21},
  publisher = {Schloss Dagstuhl},
  year      = {2021}
}

@inproceedings{DCostaKarimovMajumdarOuaknineSalamatiWorrell-2022,
  author    = {J. D'Costa and T. Karimov and R. Majumdar and J. Ouaknine
               and M. Salamati and J. Worrell},
  title     = {The Pseudo-Reachability Problem for Diagonalisable Linear
               Dynamical Systems},
  booktitle = {Proceedings of the 47th International Symposium on Mathematical
               Foundations of Computer Science ({MFCS})},
  series    = {{LIPIcs}},
  volume    = {241},
  pages     = {40:1--40:13},
  publisher = {Schloss Dagstuhl},
  year      = {2022}
}

@article{AkshayBazilleGenestVahanwala-2024,
  author  = {S. Akshay and H. Bazille and B. Genest and M. Vahanwala},
  title   = {On Robustness for the {S}kolem, Positivity and Ultimate
             Positivity Problems},
  journal = {Logical Methods in Computer Science},
  volume  = {20},
  number  = {2},
  year    = {2024},
  note    = {Article~11}
}

@inproceedings{LucaOuaknineWorrell-2022b,
  author       = {F. Luca and
                  J. Ouaknine and
                  J. Worrell},
  title        = {Algebraic Model Checking for Discrete Linear Dynamical Systems},
  booktitle    = {Proceedings of the 20th International Conference on Formal
               Modeling and Analysis of Timed Systems ({FORMATS})},
  series       = {Lecture Notes in Computer Science},
  volume       = {13465},
  pages        = {3--15},
  publisher    = {Springer},
  year         = {2022}
}

@inproceedings{AkshayChakrabortyDasJagannathSandeep-2017,
  author       = {S. Akshay and
                  S. Chakraborty and
                  A. Das and
                  V. Jagannath and
                  S. Sandeep},
  title        = {On {P}etri Nets with Hierarchical Special Arcs},
  booktitle = {Proceedings of the 28th International Conference on Concurrency
               Theory ({CONCUR})},
  series       = {{LIPIcs}},
  volume       = {85},
  pages        = {40:1--40:17},
  publisher    = {Schloss Dagstuhl},
  year         = {2017}
}

@inproceedings{BaierFunkeJantschKarimovLefaucheuxOuakninePoulyPurserWhiteland-2020,
  author    = {C. Baier and F. Funke and S. Jantsch and T. Karimov and
               E. Lefaucheux and J. Ouaknine and A. Pouly and D. Purser
               and M. A. Whiteland},
  title     = {Reachability in Dynamical Systems with Rounding},
  booktitle = {Proceedings of the 40th {IARCS} Annual Conference on Foundations
               of Software Technology and Theoretical Computer Science
               ({FSTTCS})},
  series    = {{LIPIcs}},
  volume    = {182},
  pages     = {36:1--36:17},
  publisher = {Schloss Dagstuhl},
  year      = {2020}
}

@inproceedings{LefaucheuxOuakninePurserSharifi-2023,
  author    = {E. Lefaucheux and J. Ouaknine and D. Purser and M. Sharifi},
  title     = {Model Checking Linear Dynamical Systems under Floating-point
               Rounding},
  booktitle = {Proceedings of the 29th International Conference on Tools and
               Algorithms for the Construction and Analysis of Systems
               ({TACAS})},
  series    = {Lecture Notes in Computer Science},
  volume    = {13993},
  pages     = {47--65},
  publisher = {Springer},
  year      = {2023}
}

@misc{AlpogeAnonymousClaude-2026-Skolem,
  author       = {L. Alp{\"o}ge and {Anonymous} and {Claude}},
  title        = {The {Skolem} problem and positivity for linear recurrences},
  howpublished = {{Lean} proofs, \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/03-effective-mordell-skolem-ridout/index.html}{Project~3}},
  year         = {2026},
  note         = {See \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/main/statements/SkolemProblem.lean}{\texttt{SkolemProblem.lean}} for the explicit bounds}
}

@misc{AlpogeAnonymousClaude-2026-Subspace,
  author       = {L. Alp{\"o}ge and {Anonymous} and {Claude}},
  title        = {Effective {Subspace Theorem}},
  howpublished = {{Lean} proof, \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/11-abc-roth-subspace-class-groups/index.html}{Project~11}},
  year         = {2026}
}

@misc{Sutherland-2026,
  author       = {A. V. Sutherland},
  title        = {\href{https://math.mit.edu/~drew/alpoge-anon-claude/}{Verification of the {Alp{\"o}ge--Anonymous--Claude Lean} proofs}},
  howpublished = {Massachusetts Institute of Technology},
  year         = {2026}
}

@misc{Sutherland-padic-2026,
  author       = {A. V. Sutherland},
  title        = {\href{https://math.mit.edu/~drew/leopoldt/}{$p$-adic {Schanuel}, {Leopoldt}, zeta values and periods: verification status}},
  howpublished = {Massachusetts Institute of Technology},
  year         = {2026}
}

@unpublished{BacikKarimovMajumdarOuaknineWorrell-2026,
  author = {P. Bacik and T. Karimov and R. Majumdar and J. Ouaknine and J. Worrell},
  title  = {On the complexity of the {Skolem} problem},
  note   = {In preparation},
  year   = {2026}
}

@misc{OpenAI-padic-2026,
  author       = {{OpenAI}},
  title        = {The $p$-adic {Schanuel} conjecture},
  howpublished = {\href{https://github.com/openai/math/blob/main/preprints/The-p-adic-Schanuel-conjecture-December-11-2026/paper.pdf}{{OpenAI} Math Release preprint}},
  month        = {December 11},
  year         = {2026}
}

@misc{OpenAI-Vojta-2026,
  author       = {{OpenAI}},
  title        = {{Vojta}'s conjecture and strong {Bombieri--Lang}},
  howpublished = {\href{https://github.com/openai/math/blob/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{{OpenAI} Math Release preprint}},
  year         = {2026}
}

@misc{AstraBaccetti-2026,
  author       = {{GPT-6.3 Astra}},
  title        = {The {Skolem} problem in arbitrary order and positivity for simple recurrences},
  howpublished = {Piloted by F. Baccetti, \href{https://github.com/fcescob/skolem/tree/2427e330}{revision 2427e33}},
  year         = {2026}
}

@misc{HeJian-2026,
  author = {K. He and W. Jian},
  title  = {Effective noncancellation and positivity for simple linear recurrences},
  year   = {2026},
  note   = {\href{https://arxiv.org/abs/2612.20630}{arXiv:2612.20630}}
}

@misc{JianHe-2026,
  author = {W. Jian and K. He},
  title  = {Decidability of the {Skolem} problem for integer linear recurrence sequences},
  year   = {2026},
  note   = {\href{https://arxiv.org/abs/2612.20482}{arXiv:2612.20482}}
}

@misc{Kravatskiy-2026,
  author = {A. Kravatskiy},
  title  = {Decidability of the {Skolem} problem from {Vojta}'s conjecture},
  year   = {2026},
  note   = {\href{https://arxiv.org/abs/2612.25347}{arXiv:2612.25347}}
}

\begingroup
\footnotesize
\renewcommand{\indexspace}{\par\vspace{5pt plus 1pt minus 1pt}}
\AddToHookNext{cmd/theindex/after}{\pdfbookmark[1]{Index}{ch3:index}}
\printindex
\endgroup

\end{document}